\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=25mm,top=25mm,bottom=24mm,headheight=15pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,xcolor}
\usepackage[unicode,bookmarksopen,bookmarksopenlevel=1,bookmarksnumbered]{hyperref}
\definecolor{linkink}{RGB}{0,74,94}
\hypersetup{colorlinks=true,linkcolor=linkink,citecolor=linkink,urlcolor=linkink,
 pdftitle={Sharp thresholds for coordinate readout of noisy q-ary sources},
 pdfauthor={},pdfsubject={Quantization under independent symmetric substitution noise},
 pdfkeywords={mutual information, source quantization, symmetric channels, Hamming balls, stability}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Ql}{[q]}
\newcommand{\kl}{D_{\mathrm{KL}}}
\newcommand{\cut}{\mathcal K}
\newcommand{\W}{\mathsf W}
\newcommand{\1}{\mathbf 1}
\newcommand{\ent}{\operatorname{Ent}}
\newcommand{\vv}{\boldsymbol n}
\newcommand{\ct}{\mathcal C}
\newcommand{\ph}{\varphi}
\newcommand{\dd}{\mathrm d}
\newcommand{\Rr}{\mathcal R}
\newcommand{\at}{\operatorname{atanh}}
\newcommand{\St}{\mathcal S}
\newcommand{\opt}{\mathcal I}
\newcommand{\Bal}{\mathrm{bal}}
\makeatletter
\def\ps@paper{%
 \def\@oddhead{\vbox{\hbox to\textwidth{\small\scshape Coordinate readout of noisy sources\hfil\normalfont\small\thepage}\kern4pt\hrule height.3pt}}%
 \let\@evenhead\@oddhead
 \let\@evenfoot\@empty\let\@oddfoot\@empty}
\renewcommand{\maketitle}{%
 \thispagestyle{plain}
 \begin{center}
  {\LARGE\bfseries\@title\par}
  \ifx\@author\@empty\else\vspace{3mm}{\large\@author\par}\fi
  \vspace{2mm}{\small\@date\par}
 \end{center}\vspace{1mm}}
\makeatother
\title{Sharp thresholds for coordinate readout\\[3pt]of noisy \(q\)-ary sources}
\author{}
\date{16 December 2026}
\begin{document}
\maketitle

\begin{abstract}
Let \(X\) consist of \(N\) independent uniform symbols from an alphabet of size \(q\). Each symbol is observed through an independent symmetric substitution channel. A quantizer of \(X\) has room for \(N-d\) symbols. We determine the largest \(d\) for which recording the \(N-d\) most informative coordinates maximizes mutual information with the entire noisy observation, for every blocklength and every choice of substitution probabilities. This threshold is three for \(q=2\), two for \(q=3,4\), and one for \(q\ge5\). Requiring equiprobable labels changes exactly one entry, raising the threshold at \(q=5\) from one to two. We explain the distinction by an exact reduction to the information cost of one cell or a mixture of two cell sizes. A twelve-symbol construction exhibits the five-state separation. We characterize all deterministic optimizers throughout the universal range and bound the probability of a noncoordinate cell in terms of the information deficit, uniformly in the blocklength.
\end{abstract}

\section{Introduction}\label{intro}
Five independent fair spins will each flip with probability \(p\). Before the flips we may store two bits. Is there any advantage to computing a collective function of the spins instead of simply recording two of them? The answer is no, at every \(p\). The optimum in bits is \(2[1-h_2(p)]\), where \(h_2\) is binary entropy. With fifteen spins and eleven bits of memory, the answer can be yes. This second example is due to Chandar and Tchamkerten~\cite{ct}. The difference between the two memory budgets suggests fixing the number of symbols \emph{omitted}.

We study this question for every finite alphabet. A stored symbol has \(q\) states and represents \(\log_2 q\) bits of storage. Two aspects of the answer are especially sensitive to the formulation. First, the number of omissions for which coordinate readout is always optimal decreases as the alphabet grows. Second, at exactly one alphabet size the answer depends on whether the memory labels must occur with equal probabilities.

\subsection{Model}
Write \(\Ql=\{0,\ldots,q-1\}\), \(q\ge2\), and let \(X\) be uniform on \(\Ql^N\). Conditional on \(X\), the variables \(Y_i\) are independent. At site \(i\) the symbol is replaced by a uniformly chosen different symbol with probability \(p_i\). Thus
\begin{equation}\label{model}
 \W_{r_i}(y\mid x)=\frac{1-r_i}{q}+r_i\1_{\{y=x\}},\qquad
 r_i=1-\frac{q}{q-1}p_i,\qquad 0\le p_i\le1 .
\end{equation}
The full range includes compulsory substitution at \(p_i=1\). At \(p_i=1-1/q\) the observation contains no information. Unless bits are specified we use natural logarithms and \(0\ln0=0\). The mutual information at one site is
\begin{equation}\label{capacity}
 C_i=\ct_q(r_i)=\ln q+a_i\ln a_i+(q-1)b_i\ln b_i,\qquad
 a_i=1-p_i,\quad b_i=p_i/(q-1).
\end{equation}
Write \(C_{(1)}\ge\cdots\ge C_{(N)}\) for the ordered values.

Given \(0\le d<N\), put \(k=N-d\). A record is a deterministic map \(M=f(X)\) with at most \(q^k\) labels. The observer has access to all of \(Y=(Y_1,\ldots,Y_N)\). We maximize \(I(M;Y)\).

The nonempty fibers \(A=f^{-1}(z)\) are called cells. In the \emph{balanced} class all \(q^k\) labels have probability \(q^{-k}\), so every cell has size \(q^d\). In the unrestricted class even the number of nonempty cells can vary. The best fixed choice of \(k\) coordinates gives
\[
 R_k=\sum_{i=1}^k C_{(i)} .
\]

\subsection{Sharp thresholds}
Let \(D_q\) be the largest number \(d\) for which the unrestricted optimum equals \(R_k\) for every \(N>d\) and every vector of probabilities in~\eqref{model}. Let \(D_q^{\Bal}\) denote the balanced analogue. These are thresholds because a counterexample remains one on appending ignored independent symbols of capacity at most \(C_{(k)}\). This operation also preserves balance.

\begin{theorem}[Universal thresholds]\label{main}
The omission thresholds for~\eqref{model} are
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Alphabet size \(q\)& \(2\)&\(3,4\)&\(5\)&\(q\ge6\)\\
\midrule
Unrestricted \(D_q\)&3&2&1&1\\
Balanced \(D_q^{\Bal}\)&3&2&2&1\\
\bottomrule
\end{tabular}
\end{center}
In either class and throughout its stated range,
\begin{equation}\label{value}
 \max_f I(f(X);Y)=R_k .
\end{equation}
The thresholds are unchanged if the channels are required to have a common substitution probability \(0\le p\le1-1/q\).
\end{theorem}

The quantifier over all blocklengths matters. Beyond a threshold, at least one blocklength and noise level admit an improvement. The theorem makes no assertion of strict improvement at every longer length with the same number of stored symbols. For example it settles binary \(5\to2\), but its positive part does not cover binary \(6\to2\).

A \emph{coordinate \(d\)-face} fixes \(k=N-d\) coordinates and lets the remaining \(d\) range freely. The fixed set of indices may depend on the cell. For instance, with five bits one can store the first bit, then store the second bit if the first is zero and the third otherwise. At common noise this also attains the optimum.

\begin{theorem}[All deterministic optimizers]\label{equality}
Suppose \(1\le d<N\) is in the universal range for the class under consideration.
\begin{enumerate}
\item If \(C_{(k)}>0\) and \(C_{(k+1)}<\ln q\), equality in~\eqref{value} holds exactly when every cell is a coordinate \(d\)-face whose fixed coordinates have total capacity \(R_k\). In particular a strict gap \(C_{(k)}>C_{(k+1)}\) forces readout of the same \(k\) coordinates throughout, up to a permutation of the labels.
\item If \(C_{(k)}=0\), optimality is equivalent to determining every input coordinate of positive capacity from the record.
\item If \(C_{(k+1)}=\ln q\), optimality is equivalent to being a balanced function of the coordinates of capacity \(\ln q\).
\end{enumerate}
\end{theorem}

In particular, for a common channel of capacity strictly between zero and \(\ln q\), all optimal deterministic records are balanced in the universal range. At \(d=0\) the optimum follows immediately by recording all the input. We henceforth take \(d\ge1\).

\subsection{Relation to prior work}
Courtade and Kumar~\cite{ck} asked for the most informative one-bit function of a binary product source. Recent preprints~\cite{chen,ky,mb,kramer} report proofs of the one-bit conjecture. Chandar and Tchamkerten~\cite{ct} formulated the multibit question and used a binary Hamming code to show that coordinate projections can be suboptimal. Huleihel and Ordentlich~\cite{ho} proved the complementary one-omission theorem for binary inputs at common noise. Their reduction to information within a cell and their compression argument are important starting points here.

When the output length \(k\) is fixed, Moazzeni~\cite{mo} derived the second and fourth high-noise coefficients, proved the sharp second-order bound for \(k=2\), and evaluated partitions into binary subcubes. Mahdavifar and Beirami~\cite{mb} give a shortened-code construction at \(k=8\). Dasari~\cite{dasari} reports binary \(14\to7\) counterexamples, including a balanced one. Yonezu~\cite{yo} gives a computer-assisted proof for the binary \(4\to2\) problem with an equality classification.

For fixed output size, Mergen~\cite{high} reports optimality for two and three stored bits in dimension-independent high-noise intervals. A separate preprint~\cite{inverse} treats one stored \(q\)-ary symbol for \(0<r\le2^{-17}/q\). For related small instances see~\cite{qary}. These questions intersect the present classification at particular lengths. Here we fix \(d\) and allow \(k=N-d\) to grow without bound. None of the recent one-bit proofs is used below.

An earlier manuscript from this project~\cite{prior} gave the three-omission binary threshold with computer-assisted estimates. Appendix~\ref{binary} gives a direct supporting-line proof for all cell sizes. We include the argument in full, both for completeness and to obtain quantitative stability.

\subsection{How the classification works}
At fixed \(d\), every balanced cell has size \(Q=q^d\). For unrestricted records, \(Q\) is only the mean size when all labels are used. Section~\ref{criterion} shows why the first problem requires a bound at \(Q\), while the second requires a supporting line through that point. The distinction becomes strict at \(q=5,d=2\), where cells of size \(25\) satisfy the desired inequality but a mixture of sizes \(20\) and \(49\) improves on readout.

Section~\ref{positive} states the cell estimates and deduces the positive part of the classification. Section~\ref{rates} treats unequal rates and equality. Section~\ref{negative} gives the counterexamples, and Section~\ref{stability} treats near-optimal records. The appendices prove the cell estimates. The common ingredient is the information that other output coordinates retain about the choice of a section, even after the output on the slicing coordinate has been observed.

\section{The cost of a cell}\label{criterion}
We first allow any common memoryless channel \(\W\) with uniform input on \(\Ql\) and a finite output alphabet. Write \(c=I(X_1;Y_1)\) and \(Q=q^d\). For a nonempty finite set \(A\subseteq\Ql^n\), let \(U_A\) be a random word uniform on \(A\) and by \(Y_A\) the noisy observation of \(U_A\). Set
\[
 J(A)=I(U_A;Y_A),\qquad
 F_m=\min_{n,\,|A|=m}mJ(A) .
\]
This minimum is attained. To separate \(m>1\) words, start with no coordinates and add one that separates a still indistinguishable pair. At most \(m-1\) coordinates suffice, since each step increases the number of distinct prefixes. The projection is then one-to-one on the set. Keeping just the corresponding outputs cannot increase mutual information. Also \(F_1=0\).

For a deterministic record with cells \(A_j\), the loss relative to storing the full input is
\begin{equation}\label{loss}
 Nc-I(M;Y)=I(X;Y\mid M)=q^{-N}\sum_j |A_j|J(A_j).
\end{equation}
A coordinate \(d\)-face loses exactly \(dc\). Write \(\underline F(x)\) for the infimum of \(\sum_m w_m F_m\) over all finitely supported probability weights on the positive integers with mean \(x\). This is the lower convex envelope of the size profile.

\begin{theorem}[One cell or two sizes]\label{envelope}
Let \(\opt_{N,k}\) and \(\opt^\Bal_{N,k}\) denote the two optima. At fixed \(d\ge1\),
\begin{align}
 \lim_{N\to\infty}(Nc-\opt_{N,N-d})&=\underline F(Q)/Q,\label{env1}\\
 \lim_{N\to\infty}(Nc-\opt^\Bal_{N,N-d})&=F_Q/Q .\label{env2}
\end{align}
For the balanced problem coordinate readout is optimal at every length exactly when \(F_Q=dQc\). For the unrestricted problem it is optimal at every length exactly when some \(\lambda\in\mathbb R\) satisfies
\begin{equation}\label{line}
 mJ(A)\ \ge\ dQc+\lambda(m-Q)
 \qquad\text{for every nonempty finite cell of size }m.
\end{equation}
A strict improvement in the convex envelope can be witnessed by a finite encoder using at most two exceptional cell sizes in addition to \(Q\).
\end{theorem}
\begin{proof}
Splitting cells until all \(q^{N-d}\) labels are used can only increase mutual information. The arithmetic mean of the cell sizes is then \(Q\). Equation~\eqref{loss} gives the lower bounds for both losses.

On any finite list of sizes an optimal mixture has at most two positive weights. Indeed, three positive weights admit a nonzero simultaneous perturbation preserving their sum and first moment. Choose the sign that does not increase cost and continue until a weight vanishes. For two sizes \(a<Q<b\) use \(b-Q\) copies of a minimizing \(a\)-cell and \(Q-a\) copies of a minimizing \(b\)-cell. Alternatively take one \(Q\)-cell. Fixed coordinates and distinct fixed prefixes embed all copies disjointly in some \(\Ql^n\) without changing their individual costs.

The padding may be chosen with \(q^n>LQ\), where \(L\) is the number of copies. Let \(\delta=LQ/q^n\) be their total probability and \(B=(LQ)^{-1}\sum_A |A|J(A)\) the mean cost per word within this family. Take \(t\) blocks of length \(n\) and \(d\) additional independent symbols. Find the first block lying in the family. On a hit, specify its position, its cell, all other blocks and all additional symbols. If there is no hit, store the blocks and omit the additional symbols. With \(u_0=q^n-LQ\), the number of records is
\[
 u_0^t+\sum_{j=1}^t u_0^{j-1}LQ\,q^{n(t-j)}=q^{nt}.
\]
On a hit the ambiguous block is uniform on the specified cell. The other blocks have all been fixed. The loss is consequently
\(
 [1-(1-\delta)^t]B+(1-\delta)^t dc .
\)
The construction with a \(Q\)-cell is balanced. Recording one new symbol when increasing the length by one makes the optimal loss nonincreasing. This proves the limits, including when the infimum over finite mixtures is approached but not attained.

The point \((Q,dQc)\) is feasible using a face. Equality with the convex envelope is equivalent to the existence of a supporting line there, since \(\underline F\) is finite and convex on \((1,\infty)\). Together with the monotonicity of the losses this proves the criteria. If \(B<dc\), taking \(t=1\) already gives strict improvement.
\end{proof}

\begin{remark}[Private randomization]
For any product of the channels, allowing the encoder to use private randomness leaves both optimal values unchanged. Without a balance constraint one may reveal the seed and average the deterministic performances. With exact balance, the encoder matrix has row sums one and column sums \(Q\). A cycle in the bipartite graph of its positive entries permits alternating perturbations, so every extreme point has acyclic support. Successive removal of leaves and integrality of the margins force all entries to be integers. Mutual information is convex in the conditional law of the record given \(Y\), which is linear in the encoder, so a deterministic extreme point attains the maximum.
\end{remark}

\section{Cell inequalities for symmetric substitutions}\label{positive}
For now suppose \(0<r<1\) is common to all sites. Put \(c=\ct_q(r)\) and
\[
 u=\frac{qr}{1-r},\quad D=q+u,\qquad
 \W_r(y\mid x)=\frac{1+u\1_{\{x=y\}}}{D}.
\]
For \(0<z\le1\) define
\begin{align}
 g(z)&=(1+u)\ln(1+u)-(z^{-1}+u)\ln(1+uz)
       =\int_0^u\ln\frac{1+t}{1+tz}\,\dd t,\label{g}\\
 C&=g(1/q)=Dc,\qquad B=u-q\ln(1+u/q)>0.\label{CB}
\end{align}
In the nonbinary cell proofs we scale by \(D\), writing \(F(A)=DmJ(A)\). The symbol \(F_m\), with a subscript, will always denote the unscaled minimum from Section~\ref{criterion}.

\subsection{The single-coordinate bound}
For a one-coordinate input law \(\pi\), direct calculation gives \(D I_\pi(X;Y)=\sum_{\pi_j>0}\pi_jg(\pi_j)\). Furthermore \(g(x)+g(y)\ge g(xy)\) for \(0<x,y\le1\), strictly if both are below one. In the integral in~\eqref{g} the relevant product difference is
\[
 (1+t)(1+txy)-(1+tx)(1+ty)=t(1-x)(1-y).
\]
If \(Z\sim\mu\) is any input vector with observation \(\widehat Z\), write \(z_i^*=\Prob(Z_i=z_i\mid Z_{<i}=z_{<i})\) along a realized path \(z\). By the chain rule in the input and by keeping just output \(i\) in its \(i\)th summand,
\begin{equation}\label{chain}
 D I(Z;\widehat Z)\ge D\sum_i I(Z_i;\widehat Z_i\mid Z_{<i})
 =\E\sum_i g(z_i^*)\ge \E g(\mu(Z)).
\end{equation}
In particular \(F(A)\ge m g(1/m)\). This bound gives one omission for every \(q\). The function \(g\) is strictly decreasing and strictly convex, with tangent \(C+B(1-qz)\) at \(1/q\). Thus
\begin{equation}\label{one}
 F(A)\ge mC+(m-q)B
\end{equation}
with strict inequality for \(m\ne q\).

\subsection{Compression and equality}\label{compress}
For one coordinate, replace each parallel fiber in a cell by the initial segment of the same length. Condition on the other outputs. The input probability vector on this coordinate is a normalized weighted sum of indicators of the fibers, with strictly positive weights for nonempty fibers. The other output law is unchanged. Compression maximizes each sum of the largest \(j\) entries. Applying the channel scales by \(r>0\) and adds a uniform baseline, preserving this majorization. Concavity of entropy shows that \(J(A)\) cannot increase, as the entropy of all outputs given an input is constant.

Equality requires the vectors to agree up to permutation. Expanding the squared norm of the weighted sum then forces each pair of fibers to intersect in the smaller cardinality. They were nested, and one permutation of the coordinate realizes the compression on the entire cell. Iteration decreases the sum of all digits with each nontrivial move. The resulting \emph{down-set} is closed under coordinatewise decreases. We may delete constant coordinates.

If two coordinates of a down-set vary, order them first. The path through the origin then has both initial factors \(z_i^*\) strictly below one. Thus the last inequality in~\eqref{chain} is strict. It follows that equality in \(F(A)\ge m g(1/m)\) for \(m\le q\) holds precisely for subsets of a coordinate line. In particular the only equality cells in~\eqref{one} are coordinate lines.

\subsection{The two further cell estimates}
The next propositions are the main inequalities of the paper. They apply to a single set in any dimension, whether or not copies of that set tile the input space. The binary case requires an adjustment to the slope with the noise level. The nonbinary case controls a curved lower bound up to a plane and, for \(q=3,4\), a line thereafter.

\begin{proposition}[Binary supporting line]\label{binaryprop}
For \(q=2\), \(c=\ct_2(r)\), put \(\beta=c+\frac43(c-r^2/2)\). Then
\begin{equation}\label{bsupport}
 mJ(A)\ge 3mc+(m-8)\beta .
\end{equation}
Equality holds precisely on coordinate three-faces.
\end{proposition}

\begin{proposition}[Planes for three, four and five symbols]\label{cell}
For \(q=3,4,5\), put \(Q=q^2\). Then \(F(A)\ge G(m)\), where
\begin{equation}\label{G}
 G(m)=\begin{cases}
  m g(1/m),&1\le m\le q,\\
  m[C+g(q/m)],&q\le m\le Q,\\
  2mC+(m-Q)B,&m>Q,\quad q=3,4 .
 \end{cases}
\end{equation}
For \(q=5\) the assertion is restricted to \(m\le25\). At \(m=Q\) the equality cells are precisely coordinate planes. For \(q=3,4\) the inequality is strict when \(m>Q\).
\end{proposition}

Appendix~\ref{binary} proves Proposition~\ref{binaryprop}. Appendix~\ref{common} develops the common estimates for Proposition~\ref{cell}. Appendices~\ref{ternary} and~\ref{five} complete its proof for \(q=3,4\) and \(q=5\), respectively.

\paragraph{Deduction for a common positive parameter.}
For \(q=3,4\) the tangent in~\eqref{one} applied to \(g(q/m)\) gives \(G(m)\ge2mC+(m-Q)B\) on the middle branch, with strict inequality for \(q\le m<Q\). For \(m\le q\), the same conclusion follows from~\eqref{one} since \((q-1)B>C\) by the strict tangent inequality at \(z=1\). In the original units the slope correction is
\[
 B/D=r+(1-r)\ln(1-r).
\]
Thus for each unrestricted assertion we have a positive \(\lambda_0\) with
\begin{equation}\label{supportgeneric}
 mJ(A)\ge dmc+(m-q^d)\lambda_0 .
\end{equation}
For \(d=1\) use~\eqref{one}, for \(q=3,4\) and \(d=2\) use~\eqref{G}, and for \(q=2,d=3\) use~\eqref{bsupport}. In the remaining binary case \(d=2\), apply~\eqref{bsupport} to \(A\times[2]\) and divide by two. Each line has equality only at a coordinate \(d\)-face.

If there are \(L\le q^{N-d}\) nonempty cells, summing~\eqref{supportgeneric} in~\eqref{loss} gives a loss of at least \(dc+\lambda_0(1-Lq^d/q^N)\). Equality requires exactly \(q^{N-d}\) faces. For the additional balanced case \(q=5,d=2\), only \(G(25)\) is needed and the same equality statement follows. Conversely, every partition into coordinate \(d\)-faces attains \(kc\) at common noise.

\section{Different substitution probabilities}\label{rates}
We compare each encoder with the same encoder under common noise. This will also identify the equality cases. A substitution probability above \(1-1/q\) gives a negative parameter in~\eqref{model}. Such a channel need not be equivalent to a positive one at the same capacity.

\begin{lemma}[The two branches at fixed capacity]\label{lem:branch}
For \(0\le t\le 1/(q-1)\), choose \(s\in[0,1]\) so that
\(\ct_q(s)=\ct_q(-t)\). For any input law \(\pi\),
\begin{equation}\label{eq:mc}
 I_\pi(X;\W_{-t}(X))\ge I_\pi(X;\W_s(X)).
\end{equation}
For \emph{uniform} \(X\) and any auxiliary variable \(U\) satisfying \(U-X-Y\), the inequality for \(I(U;Y)\) is reversed.
\end{lemma}
\begin{proof}
For \(q=2\) an output relabeling suffices. Assume \(q>2\) and \(0<t<1/(q-1)\). Put \(z=q-1\) and \(R(v)=(1+v)\ln(1+v)-v\). Since
\[
 \ct_q''(r)=\frac{z}{(1-r)(1+zr)},\qquad \ct_q'(0)=\ct_q(0)=0,
\]
we have \(\ct_q(-t)>\ct_q(t)\), hence \(s>t\). With \(u_j=q\pi_j-1\) and \(g_0(u)=R(su)-R(-tu)\), the difference on the left of \eqref{eq:mc} minus the right is
\(q^{-1}\sum_j g_0(u_j)\). Here \(u_j\ge-1\) and \(\sum_j u_j=0\).

We classify a minimum on this simplex. The derivative \(g_0'\) is strictly concave, since
\[
 g_0'''(u)=-\frac{s^3}{(1+su)^2}-\frac{t^3}{(1-tu)^2}<0.
\]
If a lower bound \(-1\) is active and at least two coordinates are interior, their common derivative is \(\lambda\le g_0'(-1)\). Strict concavity gives \(g_0''(u)<0\) at both interior coordinates, contradicting minimality by a transfer between them. A boundary minimum is thus a vertex. In the interior the derivatives coincide, leaving at most two coordinate values. If there are two, the larger has negative second derivative and can occur only once. Besides the uniform point, it suffices to check the vectors \((zv,-v,\ldots,-v)\), \(0\le v\le1\), which include the vertices.

The objective there is \(G(v)=\ct_q(sv)-\ct_q(-tv)\), with
\(G(0)=G'(0)=G(1)=0\). The sign of \(G''(v)\) is the sign of
\[
 s^2-t^2-(q-2)st(s+t)v .
\]
It starts positive and can change sign only once. Therefore \(G\ge0\) on \([0,1]\). Continuity gives the endpoints in \(t\). For uniform \(X\), subtract \(I(X;Y\mid U)\) from the common capacity and apply \eqref{eq:mc} to the conditional input laws.
\end{proof}

\begin{lemma}[Comparison for a fixed record]\label{comparison}
Let \(s\in[0,1]\) satisfy \(C_{(k+1)}\le c_*=\ct_q(s)\le C_{(k)}\). Write \(Y^{(s)}\) for the observation with the same parameter \(s\) on every site. Then
\begin{equation}\label{compare}
 R_k-I(M;Y)\ \ge\ kc_*-I(M;Y^{(s)}).
\end{equation}
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:branch} to \(U=(M,Y_{-i})\). Since \(Y_i\) is independent of \(Y_{-i}\), replacing a negative channel by its nonnegative partner cannot decrease \(I(M;Y)\). The capacities are unchanged.

On the nonnegative branch channel composition multiplies the parameters and capacity is increasing. Strengthen the sites below \(c_*\) to capacity \(c_*\). Then degrade the sites above \(c_*\) to the same level. For one degradation \(Z^+\to Z^-\), with all other outputs denoted by \(R_0\), the decrease in information is
\[
 I(M;Z^+\mid Z^-,R_0)
 \le I(X_i;Z^+\mid Z^-,R_0)=C_i-c_* .
\]
Here the conditional data processing bound uses independence of the local randomizations from all other variables given \(X_i\). The equality uses independence of \(R_0\) and \((X_i,Z^+,Z^-)\). The sum of these costs is \(R_k-kc_*\), proving~\eqref{compare}.
\end{proof}

\begin{proof}[Proof of the positive part of Theorem~\ref{main} and of Theorem~\ref{equality}]
When \(C_{(k)}>0\) and \(C_{(k+1)}<\ln q\), take \(0<s<1\) in~\eqref{compare}. Section~\ref{positive} makes its right-hand side nonnegative. Equality forces every cell to be a coordinate \(d\)-face. On such a face with fixed index set \(S\), the conditional mutual information between input and observation is \(\sum_{i\notin S}C_i\). Thus \(I(M;Y)\) is the cell-probability weighted mean of \(\sum_{i\in S}C_i\). This equals \(R_k\) precisely when every \(S\) attains that sum. A strict gap makes the maximizing index set unique, and the faces with that fixed set are the fibers of its coordinate projection.

If \(C_{(k)}=0\), then \(R_k=I(X;Y)\), so equality means \(I(X;Y\mid M)=0\). Two words in one cell must induce identical output laws. On a positive-capacity site the rows of the channel are distinct, whereas on a zero-capacity site all rows coincide. This proves the second assertion.

Finally, if \(C_{(k+1)}=\ln q\), the upper bound \(I(M;Y)\le H(M)\le k\ln q\) is sharp exactly when \(M\) is balanced and is determined by \(Y\). At any site of capacity below \(\ln q\), every two rows have overlapping supports. This remains true under compulsory substitution for \(q>2\). Thus inputs agreeing on all perfect sites can produce a common output and must share a label. Conversely the perfect sites can be recovered from \(Y\), which proves the last assertion.
\end{proof}

\section{Counterexamples at the next omission}\label{negative}
Here all sites have common noise. We revert to unscaled information, writing \(c=\ct_q(r)\).
Let \(a=b+r,\ b=(1-r)/q\), \(0<r<1\), and \(Q=q^d\).
Write \(P_x\) for the output law of a word \(x\) and \(P_A\) for the mean output law on a cell. A star consists of \(0\) and words with exactly one nonzero entry. A full star on \(h\) axes is a radius-one Hamming ball of size \(m=1+h(q-1)\). Since a change in one site has divergence \(K=r\ln(a/b)\), inserting the mixture into the average divergence gives
\begin{equation}\label{eq:starid}
 mJ(A)=(m-1)K-m\kl(P_A\Vert P_0).
\end{equation}
For a ball of size \(Q\), the inequality \(J(A)<dc\) is already sufficient for a balanced counterexample by Theorem~\ref{envelope}.

\subsection{Equal-size obstructions}
\paragraph{Binary, \(d=4\).}
Take \(p=1/4\) and \(h=15\). Then \(4c-15K/16=(81\ln3-128\ln2)/32>0\). Indeed \(3^{81}>2^{128}\). The classical Hamming partition~\cite{ct} realizes the balls without auxiliary coordinates. Take a parity-check matrix whose columns are the fifteen nonzero four-bit vectors. Each syndrome identifies either no change or a unique single-site change, so the balls centered at the \(2^{11}\) codewords partition the cube.

\paragraph{Every \(q\ge3\), \(d=3\).}
Take \(p=1/3\) and \(h=(q^3-1)/(q-1)\). For \(t=q-1\ge2\), let \(V(t)=3c-K\). Substitution gives \(V(2)=0\) and
\[
 3t^2V'(t)=4t-8+\frac9{t+1}-\ln(2t)>0,
\]
where \(\ln(2t)\le t\) suffices. Hence \(3c-J(A)\ge K/q^3>0\).

\paragraph{Every \(q\ge6\), \(d=2\).}
Take \(r=1/2\), \(h=q+1\), \(m=q^2\). Under \(P_0\), the likelihood ratio \(L=P_A/P_0\) satisfies
\[
 L-1=\sum_{i=1}^{q+1}V_i,\qquad
 V_i=\begin{cases}
 -(q-1)/(q(q+1)),&\text{with probability }(q+1)/(2q),\\
 1/q,&\text{otherwise}.
 \end{cases}
\]
The terms are independent and centered. Their sum has second and third moments
\((q-1)/q^2\) and \(2(q-1)/[(q+1)q^3]\). The cubic Taylor polynomial of \(x\ln x\) at \(1\) is a global lower bound, because its fourth derivative is positive. Therefore
\begin{align}
 2c-J(A)&\ge B(q),\notag\\
 B(q)&=\tfrac12(1+1/q)^2\ln(q+1)-2\ln2+
       \frac{q-1}{2q^2}-\frac{q-1}{3(q+1)q^3}.
 \label{eq:Bq}
\end{align}
At \(q=6\), use \(\ln7=3\ln2-\ln(8/7)\), \(\ln2>2/3\), and \(\ln(8/7)<7/50\) to get \(B(6)>191/226800\). The logarithmic bounds follow from the series for \(\operatorname{atanh}\), or the first three terms of \(\ln(1+1/7)\) for the latter. The last term in \eqref{eq:Bq} increases for \(q\ge6\), so
\[
 2q^3B'(q)>(q+1)[q-2\ln(q+1)]+2-q>0.
\]
Indeed \(q-2\ln(q+1)\) increases for \(q\ge6\) and exceeds two at six. This argument works for composite alphabets. One ball and two auxiliary positions suffice.

\subsection{Five symbols with unequal label probabilities}\label{mixture}
Take \(q=5\), \(r=1/2\), hence \(p=2/5\), \(a=3/5,\ b=1/10\).
Consider a \(5\times4\) coordinate rectangle \(A\), and a full star \(B\) on \(t\) sites of size \(m=4t+1>25\). The rectangle has
\begin{equation}\label{eq:gamma}
 c=\tfrac35\ln6-\ln2,\qquad
 \gamma=2c-J(A)=\tfrac9{10}\ln(9/8)-\tfrac1{10}\ln2.
\end{equation}
Indeed the second coordinate has four output masses \(9/40\) and one mass \(1/10\). The gain, before division by the total number of input words, of one ball and \((m-25)/5\) rectangles is
\begin{equation}\label{eq:Gm}
 G_m=4(m-25)\gamma+m(2c-J(B)).
\end{equation}
Rational cell counts are understood by clearing denominators. Equation~\eqref{eq:starid} gives
\[
 G_m\ \ge\ m(2c+4\gamma-K)+K-100\gamma,\qquad
 10(2c+4\gamma-K)=79\ln3-125\ln2>0.
\]
Thus \(3^{79}>2^{125}\) alone guarantees a finite violation for sufficiently large balls. In terms of~\eqref{line}, a supporting slope \(\lambda\) would have to satisfy \(\lambda-2c\ge4\gamma\) by the rectangle, and \(\lambda-2c\le K-2c\) by taking arbitrarily large balls. The strict reverse inequality just proved explains why the one-size bound at \(25\) cannot extend to a supporting line. By Theorem~\ref{envelope} this proves the unrestricted obstruction at \(d=2\). Together with the preceding balls it completes the proof of Theorem~\ref{main}. In particular the threshold calculation does not require the finite packing below.

\subsection{A twelve-symbol separation}\label{witness}
The following explicit construction quantifies the gain at a small blocklength. It uses \(t=12\) and \(m=49\).
Under the central output law write \(L=1+m^{-1}\sum_{i=1}^t V_i\), where the independent \(V_i\) take values \(-10/3\) and \(5\) with probabilities \(3/5\) and \(2/5\), respectively. With \(S_t=\sum_i V_i\), set
\[
 T_j=\sum_{\ell=2}^j
 \frac{(-1)^\ell \E S_t^\ell}{\ell(\ell-1)m^{\ell-1}} .
\]
For \(j=5\), the next derivative of \(x\ln x\) is positive, so \(m\kl(P_B\Vert P_0)\ge T_j\). The second and third moments are \(t\E V_1^2,t\E V_1^3\). The fourth and fifth are
\[
 t\E V_1^4+3t(t-1)(\E V_1^2)^2,\qquad
 t\E V_1^5+10t(t-1)\E V_1^2\,\E V_1^3.
\]

Substituting \(t=12,m=49\) and using \(T_5\) in~\eqref{eq:starid} and~\eqref{eq:Gm} gives
\[
 G_{49}\ge \tfrac{1038}{5}\ln3-332\ln2+
                 \tfrac{12065400}{5764801}>0.
\]
The logarithmic terms together exceed \(-3\ln2\) since \(3^{1038}>2^{1645}\). The rational term exceeds \(3\ln2\), using \(\ln2\le 2(1/3+1/81+1/1080)\).

The gain at these two cell sizes can be realized within the twelve sites supporting the ball.

\paragraph{Two partitions of a six-symbol space.}
Work over \(\mathbb F_5\). We use a perfect code \(\mathcal H\subset\mathbb F_5^6\) and two partitions of its exterior \(E=\mathbb F_5^6\setminus\mathcal H\). The first partitions \(E\) into \(3750\) four-point subsets of coordinate lines, the second into \(3000\) full coordinate lines.

For the first partition, use the first two entries of the six columns \(g_i\) in the table as check columns for \(\mathcal H\). These represent the six projective directions in \(\mathbb F_5^2\). The kernel \(\mathcal H\) of the resulting two-row matrix has \(5^4\) words. Each exterior point has a unique nearest center. Fixing the center and the changed coordinate gives a four-point line. To obtain the second partition, use the full columns in \(Gx=\sum_i x_i g_i\). Each displayed pair \(uv\) represents \((u,v)\).
\begin{center}
\small
\begin{tabular}{@{}cc@{\qquad}cc@{}}
\toprule
\(i\)&\(g_i\)&transverse value \(1\)&transverse value \(2\)\\
\midrule
1&1000&00 01 20 22 44&04 20 30 32 33\\
2&0100&13 14 21 24 43&10 14 21 31 34\\
3&1110&13 30 32 42 43&21 23 31 42 43\\
4&1201&03 04 11 14 33&01 11 14 40 44\\
5&1341&10 12 34 40 41&00 10 12 13 34\\
6&1413&02 21 23 24 31&02 03 22 24 41\\
\bottomrule
\end{tabular}
\end{center}
For transverse value \(h\) put \(v_0=(0,h,u,v)\) except in row 2, where \(v_0=(h,0,u,v)\). For each listed pair take the two lines \(\pm v_0+\mathbb F_5 g_i\) in \(\mathbb F_5^4\). They partition the set of vectors whose first two entries are not both zero. Here is a small check of this finite assertion.

For each nonzero pair \(s\) of first entries, one direction \(i\) is parallel to \(s\) and contributes no line. For each of the other five directions, solve \(s=\epsilon (v_0)_{1:2}+z(g_i)_{1:2}\). This determines \(z\in\mathbb F_5\) and the nonzero value \(\epsilon h\), with \(h\in\{1,2\}\) and \(\epsilon=\pm1\). The five last pairs for this direction are \(\epsilon(u,v)+z(g_i)_{3:4}\). In the next table an entry in column \(a\) lists the five directions covering \((s,a,b)\) in order \(b=0,\ldots,4\). Negation supplies the other twelve values of \(s\).
\begin{center}\small
\begin{tabular}{@{}c*{5}{c}@{}}\toprule
 \(s\backslash a\)&0&1&2&3&4\\ \midrule
01 & 11644 & 54534 & 16166 & 36345 & 55331\\
02 & 54661 & 54554 & 13636 & 13115 & 46334\\
10 & 45355 & 64422 & 52332 & 36636 & 45426\\
11 & 11446 & 66522 & 12142 & 65655 & 45421\\
12 & 55331 & 66522 & 12632 & 15115 & 36326\\
13 & 41334 & 46422 & 12112 & 13634 & 63626\\
14 & 15451 & 41422 & 52332 & 15513 & 44323\\
20 & 44353 & 24642 & 52566 & 42332 & 65563\\
21 & 11646 & 24342 & 12166 & 62332 & 34431\\
22 & 64661 & 25442 & 12556 & 12112 & 64545\\
23 & 31344 & 25332 & 12114 & 12532 & 54545\\
24 & 13651 & 21332 & 52565 & 12512 & 63636\\
 \bottomrule\end{tabular}\end{center}

Reading across each row recovers every pair in each of the five translated lists exactly once. Thus all \(24\cdot25\) points are covered exactly once. Pulling back each listed line in direction \(g_i\) under \(G\) partitions its inverse image into complete coordinate lines parallel to axis \(i\), as required.

\paragraph{The record.}
The balls centered at \(\mathcal H\times\mathcal H\) are disjoint and leave exactly \(E\times E\). Indeed the distance to \(\mathcal H\times\mathcal H\) is the sum of the two distances to \(\mathcal H\), each zero or one. On \(500\) of the \(3000\) full lines in the second factor, use the four-point partition in the first. On the remaining \(2500\) lines, use the full-line partition in the first. This yields
\[
 5^8\ \text{balls},\qquad 500\cdot3750\ \text{rectangles},\qquad
 2500\cdot3000\ \text{faces},
\]
with a total of \(5^{10}\) labels. There are \(24/5\) rectangles per ball and \(5^{-4}\) balls per input word. The gain is therefore \(G_{49}/625\) nats. For a direct evaluation let \(Z\sim\operatorname{Binomial}(12,2/5)\). The likelihood ratio above gives
\[
 49\kl(P_B\Vert P_0)
 =\E\!\left[\left(9+\tfrac{25}3 Z\right)
       \ln\frac{9+\tfrac{25}3 Z}{49}\right].
\]
Substitution in~\eqref{eq:starid} and~\eqref{eq:Gm} gives a gain of about \(0.0001246\) bits per twelve-symbol word. The strict sign already follows from the fifth-order bound. By continuity the improvement persists on an open interval containing \(p=2/5\). Recording every additional site extends this example to all \(N\ge12\) at \(d=2\).

\section{Stability in the universal range}\label{stability}
The equality statement has a dimension-independent consequence. For a deterministic record let
\[
 b_f=\Prob\{f^{-1}(f(X))\text{ is not a coordinate }d\text{-face}\},\qquad
 \epsilon_f=R_k-I(f(X);Y).
\]
This probability weights a cell by the number of words it contains. A count of the exceptional labels would give different information when their masses are unequal.

\begin{theorem}[Stability]\label{uniformstability}
Fix \(q\) and a positive \(d\) in the universal range of the chosen class. If \(0<s<1\) and \(C_{(k+1)}\le\ct_q(s)\le C_{(k)}\), there is a constant \(\kappa=\kappa(q,d,s)>0\), independent of \(N\), such that
\begin{equation}\label{usbound}
 \epsilon_f\ge \kappa b_f .
\end{equation}
If in addition \(\gamma_*=C_{(k)}-C_{(k+1)}>0\), let \(S_*\) be the unique best set of \(k\) coordinates. There is a bijection \(\pi\) from \(\Ql^k\) to the label alphabet, enlarged to \(q^k\) labels if necessary, with
\begin{equation}\label{agree}
 \Prob\{f(X)\ne\pi(X_{S_*})\}
 \le b_f+\frac{\epsilon_f+d\ln(q)\, b_f}{\gamma_*}.
\end{equation}
\end{theorem}
\begin{proof}
By~\eqref{compare} it suffices for~\eqref{usbound} to consider the common parameter \(s\). Write \(c=\ct_q(s)\), \(Q=q^d\). Among \(Q\)-point cells that are not coordinate \(d\)-faces, \(J(A)-dc\) is strictly positive by Section~\ref{positive}. We show it is bounded away from zero. Project injectively onto at most \(Q-1\) coordinates as in Section~\ref{criterion}. If the image is a face, keep one further coordinate that varies on the original cell. Such a coordinate exists, since otherwise the original would also be a face. The enlarged projection varies in more than \(d\) coordinates and hence is not a face. Keeping just the projected outputs can only reduce \(J(A)\). Thus a positive lower bound \(\kappa_0\) is obtained by minimizing over nonfaces of size \(Q\) in at most \(Q\) dimensions. This proves the balanced assertion.

For the unrestricted class use~\eqref{supportgeneric} and set
\[
 h=\tfrac12\min\left\{\lambda_0,\,
 \min_{1\le m<Q}\frac{F_m-dmc-(m-Q)\lambda_0}{Q-m}\right\}>0.
\]
Strictness for \(m<Q\) and attainment of each \(F_m\) give positivity. Decreasing the slope correction from \(\lambda_0\) to \(\lambda_0-h\) leaves a surplus of at least \(h|m-Q|\) for \(m\ne Q\). This is at least \(hm/(Q+1)\). Sum the shifted line as in Section~\ref{positive}, using \(\kappa_0\) at \(m=Q\), to get~\eqref{usbound} with \(\kappa=\min\{\kappa_0,h/(Q+1)\}\).

For~\eqref{agree} return to the original channels. Put \(T=\sum_{i>k}C_{(i)}\), so the deficit is the mean conditional information cost of the cells minus \(T\). Every face costs at least \(T\), and a face fixing a set other than \(S_*\) costs at least \(T+\gamma_*\). All remaining cells cost at least zero. Thus the total probability of faces fixing a different set is at most \((\epsilon_f+Tb_f)/\gamma_*\). Each face fixing \(S_*\) assigns a distinct label to one entire fiber of \(X_{S_*}\). Complete this partial assignment to a bijection and use \(T\le d\ln q\).
\end{proof}

The constants can be made explicit in two of the cases requiring the longer cell estimates. With \(W=s^2(1-s^2)\), Theorem~\ref{a:stab} gives \(W/250\) for balanced binary records and \(\min\{s^4/4000,W/250\}\) for unrestricted binary records. Theorem~\ref{stab} gives \(W/2500\) for balanced five-symbol records with \(d\le2\).

\clearpage
\section{Scope and further questions}\label{discussion}
The classification fixes the number of omitted symbols and quantifies over all lengths. A different question fixes the length and asks for the entire set of noise levels at which a collective record improves on readout. Even when a single ball has low cost, the best packing of that cell at the prescribed length can matter. The construction in Section~\ref{witness} is one illustration. We do not claim a shortest example or a complete noise interval there.

The loss formula also separates two questions for nonsymmetric channels. The one-cell and two-size criteria in Theorem~\ref{envelope} still apply to a common channel with uniform input. The compression inequality and the comparison between branches used for symmetric substitutions would need new arguments. It would be useful to identify other channels for which a supporting line at \(q^d\) follows from a small collection of inequalities on sections.

\subsection*{Guide to the cell proofs}
The two propositions in Section~\ref{positive} contain all the estimates needed for the upper bounds. The appendices can be read by alphabet size.
\begin{center}
\begin{tabular}{@{}llp{88mm}@{}}
\toprule
Alphabet&Start on page&Main step\\
\midrule
\(q=2\)&\pageref{binary}&A noise-dependent supporting line at eight points. A bound using the first two moments of a likelihood ratio treats arbitrarily large stars.\\[3pt]
\(q=3,4,5\)&\pageref{common}&A comparison on a square and a lower bound on the information carried by the other coordinates about a row label.\\[3pt]
\(q=3,4\)&\pageref{ternary}&A derivative comparison for rows. Four of the difficult four-symbol cases reduce to one inequality.\\[3pt]
\(q=5\)&\pageref{five}&A variance correction for stars and a rule for choosing an axis or a pair of axes. Nine polynomial bounds complete the argument through size 25.\\
\bottomrule
\end{tabular}
\end{center}

The role of the row label can be seen in a small example. Suppose \(q=4\) and a nine-point set has nested rows of sizes \((5,2,1,1)\). Revealing the first symbol splits the input information into the cost of those rows, the information in the first output about the row, and a residual conditional information \(E\) from the other outputs. In the notation of~\eqref{cut} and~\eqref{exactDelta}, replacing each row cost by its inductive bound and discarding \(E\) leaves
\[
 \Delta=\cut(5,2,1,1)+G(5)+G(2)+2G(1)-G(9)
        =-\frac{2}{9}u^2+O(u^3).
\]
Indeed \(U=-28\) and \(V_*=4\), so the coefficient of \(u\) in \(\Delta'\) is \((-28+3\cdot4)/(4\cdot9)\). The resulting estimate is too small even at the first nonzero order. The two-point row lies on a line and is nested inside the five-point row. At least three of the five words use a letter absent from that two-point row in some coordinate. Observing those letters gives a positive contribution to \(E\). Lemma~\ref{extra} quantifies this contribution even when several rows contain copies of the same word.

\appendix

\clearpage
\section{The binary supporting line}\label{binary}
In this appendix \(q=2\), \(0<r<1\) and all costs are \emph{unscaled}. Write \(F(A)=mJ(A)\) and \(C=C(r)=\ct_2(r)\), where
\[
 C(r)=\tfrac12[(1+r)\ln(1+r)+(1-r)\ln(1-r)]
      =\sum_{n\ge1}\frac{r^{2n}}{2n(2n-1)} .
\]
We prove Proposition~\ref{binaryprop}, in the following notation.
\begin{equation}\label{support}
 \boxed{\ F(A)\ge T_m:=3mC+(m-8)B,\qquad
 B=C+\tfrac43(C-r^2/2).\ }
\end{equation}
Only coordinate three-faces attain equality. We first explain the slope, then handle sets consisting of single-coordinate changes. The remaining proof uses an induction in which a small extra term from a second coordinate is needed at sizes five and seven.

\subsection{Why the slope must vary}
In any bound \(F(A)\ge3mC+(m-8)\beta_* C\), a four-point face requires \(\beta_*\ge1\). For the star \(\St_m=\{0,e_1,\ldots,e_{m-1}\}\), the average output divergence from the all-zero input's output law is \((1-1/m)K\), where \(K=r\ln((1+r)/(1-r))\). This bounds the mutual information above. Letting \(m\to\infty\) gives
\[
 1\le\beta_*\le K/C-3=1+\tfrac23r^2+O(r^4)\quad(r\downarrow0).
\]
A seven-point set has information at most \(\ln7\), so \(\liminf_{r\uparrow1}\beta_*\ge7(3-\log_2 7)>1\). Our line has
\[
 \beta_*=B/C=1+\tfrac43 x,\qquad x=1-\frac{r^2}{2C},\qquad
 0<x<1-\frac1{2\ln2}<0.28 .
\]
Here \(C/r^2\) is increasing by its positive series.

\paragraph{Why the coefficient is \(4/3\).}
Consider the family \(B_\alpha=C+\alpha(C-r^2/2)\). At \(m=7,\ r\uparrow1\) any valid line must have
\(\alpha\ge(20\ln2-7\ln7)/(\ln2-1/2)>1.25\).
There is a second constraint if we want the two-moment star estimate \eqref{a:hermite} below to prove the line on its own. Set \(b=1-2/m\), \(\eta=1-b\), \(r=t\eta\) with \(t>0\) fixed. The difference between that estimate per point and the trial line per point is
\[
 H_\alpha=(1+b)C-b\ln(1+r)-\ln(1-br)-3C-(1-8/m)B_\alpha .
\]
Taylor expansion, using the coefficients \(\eta^2/2\) at order two and \(-b(1-b^2)/3\) at order three, gives
\[
 \lim_{m\to\infty}\frac{H_\alpha}{r^2\eta^2}
 =\frac12-\frac{2t}3+\frac{4-\alpha}{12}t^2.
\]
At \(t=3/2\) the limit is \((4-3\alpha)/16\). Thus \(4/3\) is the largest coefficient this estimate could certify in the family. This restriction concerns the estimate. We make no claim that it is necessary for the exact star cost.

\subsection{Splits that retain conditional information}
By Section~\ref{compress} we may assume that \(A\) is a down-set with all constant coordinates deleted. A compression giving equality can be undone by relabeling that coordinate.

Split on an active bit \(V\), writing \(A_1\subseteq A_0\) for the two sections, of sizes \(a\le b,\ a+b=m\). With \(Y_1\) its observation and \(Y'\) the other observations,
\begin{equation}\label{a:split}
 F(A)=F(A_1)+F(A_0)+m[C-C(zr)]+E,\quad
 z=(b-a)/m,\quad E=m I(V;Y'\mid Y_1).
\end{equation}
This is the chain rule with \(V\) first. The series yields \(C(zr)\le r^2C(z)\) and \(C(zr)\le z^2 C\).

Define \(W=r^2(1-r^2)\) and a family of lower bounds
\begin{equation}\label{a:profiles}
 \Rr_m(A_*,e)= A_* C+(m\ln m-A_*\ln 2)r^2+eW .
\end{equation}
It is decreasing in \(A_*\), since \(C<r^2\ln2\). If the two sections have bounds \(\Rr_a(A_1^*,e_1)\) and \(\Rr_b(A_0^*,e_0)\), then
\begin{equation}\label{a:add}
 F(A)\ge\Rr_m(A_1^*+A_0^*+m,e_1+e_0)+E.
\end{equation}
Indeed \(m C(z)=a\ln a+b\ln b+m\ln2-m\ln m\).

\begin{lemma}\label{a:extra}
If a second bit has probabilities of one differing by \(\delta\) between the two sections, then
\[
 E\ge \frac{2ab}{m}\delta^2\frac{W}{1-z^2r^2}
 \ge \frac{2ab}{m}\delta^2 W.
\]
\end{lemma}
\begin{proof}
Use just that second observation in \(Y'\). At a fixed value of \(Y_1\) its success probabilities differ by \(r\delta\), because the two noises are independent. Binary entropy in nats has second derivative at most \(-4\), so its conditional Jensen gap is at least \(2r^2\delta^2\operatorname{Var}(V\mid Y_1)\). Direct Bayes substitution gives
\(\E\operatorname{Var}(V\mid Y_1)=ab(1-r^2)/(m^2(1-z^2r^2))\).
\end{proof}

\subsection{Stars and an entropy interpolation}
A down-set with no word of weight two is \(\St_m\). The following estimates are used in the small cases and to close the induction.
\begin{lemma}\label{a:star}
For \(0<r<1\), the following are strict lower bounds on \(F(\St_m)\).
\begin{center}
\begin{tabular}{@{}ccccccc@{}}
\toprule
\(m\)&3&4&5&6&7&\(m\ge8\)\\
\midrule
Bound&\(\Rr_3(4,0)\)&\(\Rr_4(6,-1/8)\)&\(\Rr_5(29/3,0)\)&
\(\Rr_6(14,0)\)&\(\Rr_7(56/3,0)\)&\(T_m\)\\
\bottomrule
\end{tabular}
\end{center}
\end{lemma}
\begin{proof}
In this proof write \(b=1-2/m\). Under the zero-input output law \(P_0\) the mixture likelihood ratio \(L=P_{\St_m}/P_0\) satisfies
\[
 L=1+\frac1m\sum_{j=1}^{m-1}V_j,\qquad
 V_j=\begin{cases}
 2r/(1-r)&\text{with probability }(1-r)/2,\\
 -2r/(1+r)&\text{with probability }(1+r)/2.
 \end{cases}
\]
The terms are independent, \(\E_0 L=1\), and
\[
 L\ge l=\frac{1-br}{1+r},\qquad
 \operatorname{Var}_0 L=\frac{4r^2(m-1)}{m^2(1-r^2)}=(1-l)(v-1),
 \qquad v=\frac{1-br}{1-r}.
\]
For \(\ph(t)=t\ln t\) interpolate \(\ph(l),\ph(v),\ph'(v)\) by a quadratic. The remainder \(\ph'''(\xi)(t-l)(t-v)^2/6\le0\) for \(t\ge l\). The mean-one law on \(\{l,v\}\) matches both moments, with masses \(1/(ml)\) and \((m-1)/(mv)\). Consequently
\[
 \E_0\ph(L)\le \ln(1-br)-m^{-1}\ln(1+r)-(1-1/m)\ln(1-r).
\]
The divergence chain rule and \(C=(r-1)\at r+\ln(1+r)\) now give
\begin{equation}\label{a:hermite}
 F(\St_m)/m=(1-1/m)K-\E_0\ph(L)
 \ge (1+b)C+L_b(r),\qquad L_b(r)=-b\ln(1+r)-\ln(1-br).
\end{equation}

\paragraph{Three and four points.}
Put \(H(t)=L_b(\sqrt t)\). Then
\[
 H'(t)=\frac{b(1+b)}{2[1+(1-b)\sqrt t-bt]} .
\]
For \(b=1/3\) the denominator increases, hence \(H(t)>tH(1)\) for \(0<t<1\). For \(b=1/2\), \(H'\) is convex as the reciprocal of a positive concave function times a positive constant. Thus \(H(t)/t=\int_0^1 H'(ut)\,\dd u\) is convex. Its derivative at 1 is \(3/8-\frac12\ln2<1/32\). Its tangent gives \(H(t)>tH(1)-t(1-t)/32\). These are the first two entries, since \(L_b(1)=\ln m-(1+b)\ln2\).

\paragraph{Five through eight points.}
For \(m=5,6,7,8\), take \(A_*=29/3,14,56/3,24\), respectively. Put
\[
 w=A_*/m-1-b,\quad z=2(\ln m-A_*\ln2/m),\qquad
 G=L_b(r)-wC-zr^2/2 .
\]
We need \(G>0\). We have \(G(0)=G(1)=0\). On \(0<r\le1/2\), use
\(\at(r)/r\le1+r^2/[3(1-r^2)]\) in \(G'/r\). Multiplication by \((1-r^2)(1-br)>0\) gives the lower bound
\[
 P(r)=b(1+b)(1-r)-[w(1-2r^2/3)+z(1-r^2)](1-br).
\]
On \(1/2\le r<1\), the sign of \(G''\) is the sign of
\[
 Q(r)=b(1-r)(1-br)^2+b^2(1-r^2)(1+r)
       -[w+z(1-r^2)](1+r)(1-br)^2 .
\]
For transparency the short coefficient tests are shown here. In each row \(0\le z\le z_0\). Set \(z=z_0\) and read coefficients starting at degree zero.
\begin{center}\small
\begin{tabular}{@{}ccccc@{}}
\toprule
\(m\)&\(w\)&\(z_0\)&\((1+t)^3 P(\frac{t}{2(1+t)})\)&
\((1+t)^5 Q(\frac{1+2t}{2(1+t)})\)\\
\midrule
5&\(1/3\)&\(539/1000\)&\(++++\)&\(++++--\)\\
6&\(2/3\)&\(350/1000\)&\(++++\)&\(++++--\)\\
7&\(20/21\)&\(196/1000\)&\(++++\)&\(++++--\)\\
8&\(5/4\)&0&\(+0++\)&\(++++--\)\\
\bottomrule
\end{tabular}
\end{center}
These signs follow by multiplying at most five linear factors. For instance in the \(P\) column the transformed polynomial is
\[
 b(1+b)(1+t/2)(1+t)^2-
 [(w+z)(1+t)^2-(2w/3+z)t^2/4]\,[1+(1-b/2)t].
\]
Decreasing \(z\) adds nonnegative coefficients to both polynomials, leaving the leading coefficient of the second unchanged. Even if its degree-four coefficient changes sign, there is just one sign change. Thus \(G'>0\) up to \(1/2\), and \(G''\) thereafter changes sign exactly once from positive to negative by Descartes' rule. This proves strict positivity between the two zero endpoints.

\paragraph{Unbounded star sizes.}
For \(m\ge9\) write \(H=(1+b)C+L_b(r)-T_m/m\), so \(7/9\le b<1\). Expansion at zero gives
\begin{align}
 H&=a r^2-d r^3+A r^4-f r^5
        +\sum_{\substack{n\ge6\\n\ {\rm even}}}
           (A_n r^n-B_{n+1}r^{n+1}),\label{a:series}\\
 a&=(1-b)^2/2,\quad d=b(1-b^2)/3,\quad
 A=(5-16b/3+3b^4)/12,\quad f=b(1-b^4)/5,\notag\\
 A_n&=\frac{5+(n-28/3)b+(n-1)b^n}{n(n-1)},\qquad
 B_{n+1}=\frac{b-b^{n+1}}{n+1}.\notag
\end{align}
Replace \(r^{n+1}\) by \(r^n\) in the negative terms of the sum. The resulting paired coefficients \(L_n=A_n-B_{n+1}\) are summable. Their signs are the signs of
\[
 (n-1)b^n[(1+b)n+1]-[(22b/3-5)n+(28b/3-5)].
\]
The log of the ratio of these two positive expressions before subtraction is strictly concave in real \(n\ge6\). Indeed the second derivative of \(\ln(n-1)\) alone dominates in magnitude the positive contribution from the denominator. Since
\[
 L_6=\frac{18b^7+21b^6-32b+21}{126}>0
\]
(the expression increases from \(b=3/4\)), the paired sequence changes sign only from positive to negative. The tail from \(n=8\) is therefore at least \(r^6\min(0,\sum_{n\ge8}L_n)\), with even indices understood. To see this, bound each \(r^n\) by the power at the sign change, from below before it and from above after it. Hence
\begin{equation}\label{a:quartic}
 H/r^2\ \ge\ a-dr+Ar^2-fr^3+w_0r^4,\qquad
 w_0=\min(L_6,T),\qquad T=H(1)-a+d-A+f .
\end{equation}
Here \(H(1)=\ln m-(28b/3-4)\ln2+(2/3)(4b-3)\). Pairing is valid at the endpoint by summability of the paired series, or by taking the limit in \eqref{a:series} (the unpaired last term tends to zero at \(r=1\)).

For \(b\ge4/5\) we have \(T>L_6\). At \(4/5\) the difference exceeds \(0.002\), and
\[
 (T-L_6)'=\frac{b^7}{1-b}+\frac{1858}{315}-\frac{28}3\ln2>0 .
\]
For \(b=7/9\), both \(L_6,T\) exceed \(1/40\). For \(m=9,10,11\), use the following lower substitutes \(w'\) for \(w_0\) in the quartic \(Q_4\) of \eqref{a:quartic}. For a degree-four polynomial \(Q_4\), put
\(\mathcal B_{l,u}(Q_4)=(1+t)^4Q_4((l+ut)/(1+t))\).
The lower bounds on the smallest of the five coefficients follow by the binomial theorem.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
\(m\)&\(w'\)&\(\mathcal B_{0,1/2}\)&\(\mathcal B_{1/2,1}\)\\
\midrule
9&\(1/40\)&\(>3/1000\)&\(>3/1000\)\\
10&\(1/30\)&\(>3/1000\)&\(>3/1000\)\\
11&\(1/24\)&\(>2/1000\)&\(>4/1000\)\\
\bottomrule
\end{tabular}
\end{center}
Finally let \(b\ge5/6\), corresponding to \(m\ge12\). Complete a square in the first three terms and put
\[
 q_0=A-\frac{d^2}{4a}=\frac{(1-b)(15-b-3b^2-7b^3)}{36}>0 .
\]
We claim \(4q_0 L_6>f^2\), which gives positivity of the remaining quadratic \(q_0-fr+L_6r^2\). To check it, define
\begin{align*}
 P_0(b)&=\frac{4q_0 L_6-f^2}{1-b}\\
 &=\frac{(15-b-3b^2-7b^3)(18b^7+21b^6-32b+21)}{1134}
  -\frac{(1-b)b^2(1+b+b^2+b^3)^2}{25}.
\end{align*}
Expanding \(P_0(5/6+t)\) gives signs in ascending order
\((+,+,+,-,-,-,-,-,-,-,-)\). In particular \(P_0(5/6)=52841/90699264\), and \(P_0(1)=8/81\). Descartes' rule gives at most one positive zero in \(t\), counted with multiplicity, and the two endpoint values exclude it on \(0\le t\le1/6\). This proves the claim and finishes the lemma.
\end{proof}

\subsection{The small cells}\label{a:small}
We verify \eqref{support} through eight points. For \(m\le2\) the line is negative. A compressed triple is a star, hence has cost at least \(\Rr_3(4,0)>4C>T_3\). A four-set is a square of cost \(8C\), or the four-point star. In that star
\[
 \Rr_4(6,-1/8)-8C=2(r^2\ln2-C)-W/8>0,
\]
since \(r^2\ln2-C\ge(\ln2-1/2)W\) by the series. Also \(8C>T_4\).

A down-set of size at most eight containing a triple of ones is exactly a three-face. In every other case its nonzero words consist of \(h\) singletons and \(m-1-h\) pairs. Regard the pairs as edges on the \(h\) axes. The section \(V=1\) has size one plus the degree of its vertex. For a nonstar take a vertex of largest degree.

\paragraph{Five points.}
The nonstar has one edge on three axes. Use the \(2+3\) split. On the isolated axis the one-probabilities differ by \(1/3\). Equations \eqref{a:add} and Lemma~\ref{a:extra} give \(\Rr_5(11,4/15)\). For a star we have \(\Rr_5(29/3,0)\), so all five-sets admit \(\Rr_5(11,0)>11C\). To check \(T_5\) for the nonstar use
\[
 \frac{\Rr_5(11,4/15)-T_5}{r^2}
 \ge 3(1/2+r^2/12)+5\ln5-11\ln2-2+\tfrac4{15}(1-r^2)>0.
\]
For the star, \(\Rr_5(29/3,0)-T_5>0\) follows from \(C/r^2\ge1/2\).

\paragraph{Six points.}
Two edges on three axes give \(3+3\), hence \(\Rr_6(14,0)\). One edge on four axes gives \(2+4\), with a star of size four and a difference \(1/4\) on an isolated axis. Since \(1/6>1/8\), the extra term covers the negative coefficient in the star bound. All cases including the six-point star thus give \(\Rr_6(14,0)\), strictly for \(0<r<1\), and
\[
 [\Rr_6(14,0)-T_6]/r^2\ge 6\ln6-14\ln2-1>0 .
\]

\paragraph{Seven points.}
Write \(T_7=(56/3)C+(2/3)r^2\). The star bound is strictly larger since \(7\ln7-(56/3)\ln2>2/3\). With a single pair we cut \(2+5\), the latter a star. The parameters add to \(2+29/3+7=56/3\), as required.

For three edges on three axes or two adjacent edges on four axes we split \(3+4\). If the four-set is a square, some bit changes its frequency from \(1/3\) to \(1/2\). If it is a star, one of its three active bits is absent from the triple. Thus \(\delta\ge1/6\), giving \(\Rr_7(19,2/21)\).

For two disjoint edges, the two squares meet only at the origin. In a suitable ordering of the coordinates, the sections after cutting the first bit are
\[
 A_0=\{000,100,010,001,011\},\qquad A_1=\{000,100\}.
\]
The last bit is one on two words in \(A_0\) and none in \(A_1\).
The five-set is a nonstar and \(\delta=2/5\). The bound becomes \(\Rr_7(20,4/15+16/35)=\Rr_7(20,76/105)\).

For either remaining pair of parameters \((A_*,e)\) let \(t=r^2,\ U(t)=C(\sqrt t)/t\). The difference divided by \(r^2\) is
\[
 D(t)=(A_*-56/3)U(t)+7\ln7-A_*\ln2-2/3+e(1-t).
\]
It is convex by the power series. In each row the two endpoint values of the tangent at \(t_0=r_0^2\) have the following lower bounds.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
\(A_*\)&\(e\)&\(r_0\)&\(D(t_0)-t_0D'(t_0)\)&\(D(t_0)+(1-t_0)D'(t_0)\)\\
\midrule
19&\(2/21\)&\(11/12\)&\(>0.007\)&\(>0.006\)\\
20&\(76/105\)&\(49/50\)&\(>0.021\)&\(>0.004\)\\
\bottomrule
\end{tabular}
\end{center}
For direct evaluation use \(U'(t_0)=[r_0\at(r_0)/2-C(r_0)]/r_0^4\). These two tangents settle the full interval.

\paragraph{Eight points.}
For a nonstar other than the face the maximum degree gives one of \(4+4,3+5,2+6\). In the first case the sections are identical by nesting. Their cost is strictly above \(8C\) each unless the original set is a face. The next two cases give respectively \(\Rr_8(23,0)>24C\) and a strict bound above \(\Rr_8(24,0)=24C\), using the strict six-point estimate. The star is covered by Lemma~\ref{a:star}. This proves the equality assertion at the only possible size.

\subsection{Induction beyond eight points}
Suppose \(m\ge9\). A nonstar admits a split with \(2\le a\le m/2\), by slicing on an axis in a pair. Put \(j_m(a)=m[1-C(zr)/C]\) with \(z=1-2a/m\). At fixed \(a\) this increases with \(m\) by concavity of the binary input cost as a function of \(a/m\), which vanishes at zero. At fixed \(m\) it increases up to \(m/2\). We will use
\begin{equation}\label{a:cutJ}
 j_m(a)\ge m[1-2C(z)(1-x)],\qquad j_m(a)\ge4a(m-a)/m .
\end{equation}
Apply \(T_{m-a}\) to the larger section. For the other section use the lower bounds in the second column, in units of \(C\). The last column is exactly the additional cost needed to reach \(T_m/C\).
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Case&Smaller section&Lower bound on \(j_m(a)\)&Required\\
\midrule
\(a=2,\ m\ge9\)&2&\(6.05+2.95x\)&\(6+8x/3\)\\
\(a=3,\ m\ge10\)&\(14/3\)&\(8.35+1.65x\)&\(22/3+4x\)\\
\(a=4,\ m\ge10\)&8&\(9.6\)&\(8+16x/3\)\\
\(a=5,\ m\ge11\)&11&\(120/11\)&\(9+20x/3\)\\
\(a\ge6\)&\(T_a/C\)&12&\(8+32x/3\)\\
\bottomrule
\end{tabular}
\end{center}
For the first two rows use \(18C(5/9)<2.95,\ 20C(2/5)<1.65\). The triple bound also follows by a \(1+2\) split using \eqref{a:cutJ}. The other rows follow from the second inequality in \eqref{a:cutJ}. Each comparison is strict for \(0\le x\le0.28\).

The three remaining splits are \(3+6,4+5\) at \(m=9\) and \(5+5\) at \(m=10\). By \eqref{a:add} the respective bounds are \(\Rr_9(27,0),\Rr_9(28,0),\Rr_{10}(32,0)\). Subtract \(T_m\) and divide by \(r^2\). The coefficient of \(C/r^2\) is negative, so it suffices to check the noiseless endpoint. There the margin is
\[
 m\ln(m/8)-(m-8)\big[\ln2+\tfrac43(\ln2-1/2)\big]>0
 \qquad(m=9,10).
\]
All stars have been handled in Lemma~\ref{a:star}. This finishes the proof of \eqref{support}.

\subsection{Checking logarithmic constants}\label{a:logs}
In all the appendices, terminating decimals in inequalities are exact rationals. The logarithmic comparisons, including those for the tangents and for \(T-L_6\), can be made by bringing each positive argument to \(2^j v\) with \(1\le v\le2\). For \(s=(v-1)/(v+1)\) use
\[
 0\le\ln v-2\sum_{i=0}^{10}\frac{s^{2i+1}}{2i+1}
 \le\frac{2s^{23}}{23(1-s^2)}<1.1\cdot10^{-12}.
\]
This also bounds \(\ln2\). No subdivision of the noise parameter or external sign certificate is needed.

\subsection{Stability of near-optimal records}\label{a:stable}
The argument gives a quantitative consequence about the structure of a record. Let \(b_f\) be the probability that the cell containing a uniform input is \emph{not} a coordinate \(d\)-face. This is weighted by input mass. Each good cell may have its own set of free sites.

\begin{theorem}\label{a:stab}
Let \(1\le d\le3\), \(k=N-d\ge1\), \(W=r^2(1-r^2)\). At any common \(r\) the information deficit in nats satisfies
\[
 kC(r)-I(f(X);Y)\ge b_f\begin{cases}
 W/250,&\text{equiprobable labels},\\
 \min\{r^4/4000,W/250\},&\text{arbitrary label masses}.
 \end{cases}
\]
With different error rates the left side becomes \(\sum_{i\le k}C_{(i)}-I(f(X);Y)\). The same bound holds for every \(r\in[0,1]\) with \(C_{(k+1)}\le C(r)\le C_{(k)}\).
\end{theorem}
\begin{proof}
It is enough to take \(d=3\) and a common \(0<r<1\). Put \(\epsilon=r^4/250\). The estimates for small cells give
\begin{equation}\label{a:under}
 F(A)\ge T_m+\epsilon(8-m)\qquad (m<8).
\end{equation}
For \(m=1,2\) use \(B-C\ge r^4/9\), and the same bound suffices at \(m=3,4\), since the costs are at least \(4C,8C\). At \(m=5,6,7\) the lower bounds on \((F-T_m)/r^2\) in Section~\ref{a:small} exceed \(0.17,0.046,0.004\), respectively. For the five-point star the corresponding lower bound is \(5/6+5\ln5-(29/3)\ln2-2>0.17\).

Next we claim that every nonface of size eight satisfies
\begin{equation}\label{a:nonface}
 F(A)/8\ge 3C+ W/250 .
\end{equation}
For the down-set cases \(4+4\) and \(3+5\), the excess in \(F\) is at least \([4(\ln2-1/2)-1/4]W\) and \((\ln2-1/2)W\), respectively. For \(2+6\), the chosen vertex has maximum degree one. The larger section has an active bit absent from the two-point row, so \(\delta\ge1/6\) and Lemma~\ref{a:extra} gives \(E\ge W/12\). All three bounds exceed \(8W/250\).

For the eight-point star repeat the comparison in Lemma~\ref{a:star} for \(G-W/250\). At \(b=3/4,w=5/4,z=0\) replace the polynomials \(P,Q\) by
\begin{align*}
 P_*&=P-\tfrac1{125}(1-2r^2)(1-r^2)(1-br),\\
 Q_*&=Q-\tfrac1{125}(1-6r^2)(1-r^2)(1+r)(1-br)^2 .
\end{align*}
The same two substitutions, clearing degrees five and seven, give for the first array
\[
 (109/2000,11/125,8/375,1/1600,63/4000,1/300)
\]
and for the second the signs \((+,+,+,+,+,+,-,-)\). Thus the earlier derivative argument still applies, proving \eqref{a:nonface} for the star.

\paragraph{The cost of losing a face under reversal of compression.}
If the compressed set is a face but the original is not, consider the first compression that produced a face. Its axis must be fixed in the resulting face, since on a free axis all nonempty fibers would already have been full. Immediately before the move the set was the graph of a nonconstant bit \(g(T)\) above three independent fair bits \(T\), with all other sites fixed. Write \(Z\) for the noisy version of \(T\). The additional information from observing the graph bit is at least
\[
 2r^2\E\operatorname{Var}(g(T)\mid Z)
 \ge 2W\operatorname{Var}(g(T))\ge 7W/32 .
\]
The first step uses the binary entropy curvature as in Lemma~\ref{a:extra}. For the second, conditional expectation multiplies each nonconstant orthogonal product \(\prod_{j\in S}(-1)^{T_j}\) by \(r^{|S|}\), with \(Z\) replacing \(T\). Hence the variance of the conditional mean is at most \(r^2\) times the input variance. The last step uses the smallest nonzero variance of a bit on eight equiprobable inputs. Earlier compressions could only lower the cost. This proves \eqref{a:nonface}.

For arbitrary masses replace \(B\) by \(B'=B-9\epsilon/16>0\). At \(m<8\), \eqref{a:under} leaves a surplus of at least \(7\epsilon(8-m)/16\ge m\epsilon/16\) above the shifted line. At \(m>8\), \eqref{support} leaves at least \(9\epsilon(m-8)/16\ge m\epsilon/16\). Summing the shifted line and using \eqref{a:nonface} at size eight proves the claim. With equiprobable labels only \eqref{a:nonface} is needed.

Appending \(3-d\) ignored spins of the same capacity leaves the deficit and \(b_f\) unchanged. Finally, the comparison of Section~\ref{rates} gives
\[
 \sum_{i\le k}C_{(i)}-I(f(X);Y)\ge kC(r)-I(f(X);Y^{(r)})
\]
for the indicated common parameter and the same partition. This proves the heterogeneous version.
\end{proof}

\section{Common estimates for nonbinary cells}\label{common}
For the rest of the cell arguments \(q\in\{3,4,5\}\), \(0<r<1\), \(Q=q^2\). Use the notation of Section~\ref{positive},
\[
 u=\frac{qr}{1-r},\quad D=q+u,\quad C=g(1/q),\quad
 B=u-q\ln(1+u/q),\quad F(A)=DmJ(A).
\]
The target \(G\) is defined in~\eqref{G}. For \(q=5\) we will only use sizes up to \(25\). The letters denoting counts in a section of a cell are local to that calculation. In particular \(k\) in a row list is unrelated to the memory budget.

\subsection{Sections and the induction}
We induct on \(m\) after compression and deletion of constant axes as in Section~\ref{compress}. The first branch of~\eqref{G} follows from~\eqref{chain}, so take \(m>q\). Call a down-set a \emph{star} if every nonzero word has only one nonzero coordinate. Otherwise there are two unit vectors with their sum in the set. Call each axis in such a pair \emph{mixed}. Slice on a mixed axis. The nonempty sections satisfy
\[
 A_0\supseteq A_1\supseteq\cdots\supseteq A_k,\qquad
 \vv=(n_0,\ldots,n_k),\quad n_j=|A_j|,\quad s=n_0,\quad n_1\ge2.
\]
For the sliced symbol \(V\), its output \(Y_1\) and the other outputs \(Y'\), the chain rule gives
\begin{equation}\label{cut}
 F(A)=\underbrace{\sum_{j=0}^k n_j g(n_j/m)}_{\cut(\vv)}
       +\sum_{j=0}^k F(A_j)+\underbrace{Dm I(V;Y'\mid Y_1)}_{E}.
\end{equation}
The identity also holds for a cut on an unmixed axis, where \(n_1=1\). The sections will also be called rows. When \(s\le q\) a two-coordinate comparison suffices. For \(s>q\) we apply induction to the rows and retain part of \(E\). Stars receive separate proofs in Appendices~\ref{ternary} and~\ref{five}.

\subsection{Comparison on a square}\label{square}
Assume \(q<m\le Q\), with nested rows and \(s\le q\). The remaining input words all lie in \(A_0\). Map them injectively to a single letter of the alphabet, and pass this new symbol through a single channel. Given any first observation, inequality \eqref{chain} applied to the other axes shows that the new experiment costs at most the old one. It remains to consider an arbitrary \(m\)-point subset of a \(q\)-by-\(q\) square.

On the square with uniform expectation set \(\alpha=Q/m\le25/6,\ f=\alpha\1_A\), \(f_i=\E[f\mid X_i]\), \(c=f-f_1-f_2+1\). Write \(H=1-r+rf\). The noisy output density is \(Z=H-r(1-r)c\), by direct expansion. Since \(c\) has zero row and column sums, \(\E fc=\E c^2\). Consequently, with \(\ent(Z)=\E Z\ln Z\),
\[
 \ent(Z)-\ent(H)
 =-\frac{r(1-r)}{\alpha}\ln\left(1+\frac{\alpha r}{1-r}\right)\E c^2
     +\kl(Z\Vert H).
\]
Let \(\tau=\max(r,2/5)\). Off \(A\), \(c\le1\). On \(A\), \(c\le1+\alpha(1-2/q)\le1+3\alpha/5\). Thus \(Z/H\ge1-\tau\). Indeed the on-set ratio \(r(1-r)c/H\) is at most \(r\) for \(r\ge3/8\). For smaller \(r\) its stated bound increases with \(\alpha\) and is at most \((7/2)r(1-r)/(1+19r/6)\le2/5\).

The function \([(1+t)\ln(1+t)-t]/t^2=\int_0^1(1-v)/(1+tv)\,\dd v\) decreases. At \(t=-\tau\) it is at most \(1/(2-\tau)\), by \(-\ln(1-\tau)\ge2\tau/(2-\tau)\). Hence
\[
 \kl(Z\Vert H)\le\frac1{2-\tau}\E\frac{(Z-H)^2}{H}
        \le\frac{r^2(1-r)}{2-\tau}\E c^2 .
\]
We need \(\ln(1+\alpha r/(1-r))/\alpha\ge r/(2-\tau)\). The left side decreases with \(\alpha\). At \(\alpha=25/6\), for \(r\le2/5\), it is at least \(r/(1+13r/12)\), by \(\ln(1+x)\ge2x/(2+x)\). For \(r\ge2/5\) the derivative of the difference has sign \(22r^2-25r+6\). Its possible interior minimum is at \((25+\sqrt{97})/44\in[0.79,0.80]\), where the difference is at least \((6/25)\ln(1+25(0.79)/(6(0.21)))-2/3>0\).

Thus \(\ent(Z)\le\ent(H)\). The output entropy deficit from the uniform law is \(\ent(Z)\), so \(F(A)/m=2C-D\ent(Z)\) on the square. Since \(D\ent(H)=C-g(q/m)\), the cost on the square is at least \(m[C+g(q/m)]\).
\paragraph{Equality on the square.}
The scalar comparison above is strict for \(0<r<1\), so equality requires \(c=0\). The indicator of the square subset is then a sum of a row function and a column function. If two rows differ, their difference is constant and nonzero, so one is full and the other empty. All rows are consequently constant. Otherwise all rows are identical. The set must consist of full rows or full columns. Hence \(m=qb\). In the original cell the nonempty sections are identical, by injectivity. If there are \(a\) identical sections of size \(m/a\), the cell is their Cartesian product with \(a\) letters. The two sizes are \(q,b\) in some order. The equality condition for sets of at most \(q\) points in Section~\ref{compress} requires the common section to lie on a coordinate line. Conversely any such rectangle attains \(G(m)\) by independence.

\subsection{Information supplied by the other axes}\label{bonus}
For a split of the row labels into two blocks write \(\boldsymbol b\) for the upper row sizes and \(\boldsymbol d\) for the lower ones, in nonincreasing order, with each upper row at least as large as any lower row. Such a split can occur at the root or within the lower block of an earlier split. Use the notation
\[
 n=\sum_{i\in\boldsymbol b}i,\quad l=\sum_{j\in\boldsymbol d}j,\quad
 t=n+l,\quad c=\max\boldsymbol d,\quad B_0=2^{c-1}.
\]
In sums over a list, entries are repeated according to multiplicity. Pad \(\boldsymbol d\) with zeros to length \(q\) to form \(\boldsymbol d^+\). For \(e\ge0\) set
\begin{align}
 R(z)&=(1+z)\ln(1+z)-z,\qquad
 \Gamma_w(z)=R(z)-R(wz)/w,\notag\\
 P_e&=\sum_{j\in\boldsymbol d^+}n\Gamma_{n/(t+ju)}(eu/n),\label{Pdef}\\
 Q_e&=\frac{e^2u^2}{2n(c+u)}
 \left(\frac{ql}{t}+\sum_{j\in\boldsymbol d}\frac{n j u}{t(t+ju)}\right),\qquad H_e=P_e+Q_e.\notag
\end{align}
The parameters \(n,\boldsymbol d\) are implicit. We use \(R,\Gamma_w\) on arguments greater than \(-1\), with \(0<w<1\). The function \(H_e\) is increasing and convex in \(e\ge0\), with \(H_0=0\). This follows from \(\Gamma_w(0)=\Gamma_w^\prime(0)=0\) and the positive second derivative computed below.

\begin{lemma}[Counting repeated words]\label{extra}
Index the upper sizes by \(b_1,\ldots,b_h\), with \(b_{h+1}=0\), and write \((x)_+=\max(x,0)\). A contribution to a lower bound on \(DE\) in \eqref{cut} is
\begin{equation}\label{node}
 \mathcal H(\boldsymbol b\mid\boldsymbol d)
 =\sum_{e=1}^h(b_e-\max\{b_{e+1},B_0\})_+ H_e .
\end{equation}
Bounds from successive splits within the lower block add. In \eqref{node} one may replace \(\sum_e(b_e-\max\{b_{e+1},B_0\})_+ Q_e\) by \((\sum_i K_i^2)Q_1\) if the selected occurrences use axis \(i\) a total of \(K_i\) times, as described below.
\end{lemma}
\begin{proof}
At a remaining coordinate \(i\), merge the output letters occurring as inputs in the largest lower row. If their number is \(c_i\), then \(\sum_i(c_i-1)\le c-1\) by counting the origin and the single-axis words in that row. Its product box has size \(\prod_i c_i\le2^{c-1}\). Order the words in the largest upper row so that the successive nested rows are prefixes. Multiplicities decrease with rank. Deleting the at most \(B_0\) words in the box leaves multiplicities at least as large, rank by rank, as deleting the first \(B_0\) words. We may select the multiplicities in \eqref{node}, discarding any surplus occurrences. For each retained word select one coordinate and one letter outside the lower box, the same choice for every retained copy.

For fixed \(Y_1=y\), multiplying the path and observation probability by \(Dm\) gives the row weights in \(E\) as \(n_i(1+u\1_{\{i=y\}})\), with the probability of reaching this node already included. For fixed component laws \(P_i\), total weight times mutual information is nondecreasing in each weight, since it equals \(\inf_P\sum_i w_i\kl(P_i\Vert P)\). With the full row label still present, decrease upper weights to \(n_i\) and leave lower weights unchanged. The chain rule splits this information into the binary decision and the residual within each block. Keep the lower residual, which still has all its original weights, and discard the upper residual. This justifies addition down the lower branch. For the binary decision alone perform the output merging. Every lower input now gives the same product law \(P\), with probabilities \((c_i+u)/D\) on the merged outcome and \(1/D\) on every other letter. The total lower weight is \(l+ju\), where \(j\) is the size of the row indexed by \(y\) if it is lower and zero otherwise.

Write \(w=n/(t+ju)\). If the upper law has density \(1+S\) relative to \(P\), the weighted binary information is exactly \(n\E_P\Gamma_w(S)\). Temporarily replace every unselected entry by a lower letter. The new upper density is \(1+T\), where a selected letter \(a\) on axis \(i\), with multiplicity \(e\), contributes
\[
 \frac{eu}{n}\left(\1_{\{Y_i=a\}}-
                  \frac{\1_{\{Y_i\text{ merged}\}}}{c_i+u}\right).
\]
Then \(\E_P\Gamma_w(S)\ge\E_P\Gamma_w(T)\). Indeed the tangent inequality reduces this to \(\E_P[(S-T)\Gamma_w'(T)]\ge0\). For each word restore its original entries one at a time. Each restoration of an outside letter shifts mass from the merged outcome, where that axis contributes least to \(T\), to an unmerged outcome. The expectation of the increasing function \(\Gamma_w'(T)\) can only increase.

Terms on the same axis have a common weak sign at any outcome. Convexity and \(\Gamma_w(0)=0\) imply superadditivity there. For different axes the centered sums are independent and
\[
 \Gamma_w''(z)=\frac{1-w}{(1+z)(1+wz)}
\]
is convex for \(z>-1\). For two independent centered sums \(X_0,Y_0\), Taylor's formula and Jensen's inequality give
\begin{align*}
 \E[\Gamma_w(X_0+Y_0)-\Gamma_w(Y_0)]
 &=\E\left[X_0^2\int_0^1(1-a)\Gamma_w''(Y_0+aX_0)\,\dd a\right]\\
 &\ge\E\left[X_0^2\int_0^1(1-a)\Gamma_w''(aX_0)\,\dd a\right]=\E\Gamma_w(X_0).
\end{align*}
All partial sums exceed \(-1\) since each occurrence contributes more than \(-1/n\).

A positive outcome has probability \(1/D\), giving \(P_e\) after summing over \(y\) and multiplying by \(D\). At the merged outcome use \(\Gamma_w(-z)\ge (1-w)z^2/2\) for \(0\le z<1\), from the second derivative. Since \(c_i\le c\) and
\(1-w=l/t+n j u/[t(t+ju)]\),
this gives \(Q_e\). Grouping the negative terms on each axis before applying the quadratic bound gives the last assertion. On the positive side we may also collect all occurrences choosing the same outside letter on the same axis, even from different words. Their total multiplicity can be used as the argument of \(P_e\) before applying convexity.
\end{proof}

\subsection{A rational bound for the second derivative}
Both \(P_e,Q_e\) and their first derivatives vanish at \(u=0\). Put \(\mathcal P_e=DP_e''\). Each summand of \(P_e\) equals
\[
 (n+eu)\ln(1+eu/n)-(t+(j+e)u)\ln(1+eu/(t+ju)).
\]
Its second derivative is \(e^2[(n+eu)^{-1}-t^2/((t+ju)^2(t+(j+e)u))]\).
For \(0\le e\le 3\min\boldsymbol d\), splitting at \(1/(t+eu)\) gives
\begin{equation}\label{Z}
 \mathcal P_e\ge\mathcal Z_e(n\mid\boldsymbol d)
 :=\frac{De^2}{t+eu}\left[\frac{ql}{n+eu}+
             \sum_{j\in\boldsymbol d}\frac{3ju}{t+3ju}\right].
\end{equation}
Indeed, comparing the subtracted fractions in the second derivative uses only
\[
 (t+ju)^2(t+(j+e)u)-t(t+eu)(t+3ju)
 =j(3j-e)tu^2+j^2(j+e)u^3\ge0 .
\]
We will use convexity of \(P_e\) before differentiation, then \eqref{Z} with nonnegative multipliers.

\begin{corollary}[Separated words]\label{distinct}
Let \(n\) be the sum of the upper sizes, \(k\) the number of lower rows and \(l\) their total size. Put \(t=n+l\). Suppose \(K\) upper words, counted with row multiplicities, have a symbol outside the product box of the lower rows. Define
\begin{align}
 P_{n,k,l}(u)={}&q(n+u)\ln(1+u/n)-(q-k)(t+u)\ln(1+u/t)\notag\\
 &\hspace{5mm}-k(t+2u)\ln(1+u/(t+u)).\label{Pnk}
\end{align}
Then the node contributes at least \(K P_{n,k,l}/D\) to \(E\), and these bounds add down the lower branch. A permissible count is \(K=\sum_{\text{upper }i}(n_i-2^{c-1})_+\), where \(c\) is the largest lower size.
\end{corollary}
\begin{proof}
Select all \(K\) occurrences in the proof of Lemma~\ref{extra}. Drop \(Q_e\) and use \(P_e\ge eP_1\) for integer \(e\ge1\). In~\eqref{Pdef}, replace each positive \(j\) by one. This decreases the bound because \(R(wz)/w\) is increasing in \(w\) by convexity of \(R\). The result is~\eqref{Pnk}.
\end{proof}
The useful features of \eqref{Pnk} are \(P_{n,k,l}(0)=P'_{n,k,l}(0)=0\) and
\begin{align}
 P''_{n,k,l}
 &=\frac{ql}{(n+u)(t+u)}
 +\frac{ku(3t+2u)}{(t+2u)(t+u)^2}, \label{Psecond}\\
 &\ge \frac{ql+ku}{(n+u)(t+u)}\qquad(l\le 2n).\label{Psimple}
\end{align}
For the last step use \((3t+2u)(n+u)-(t+2u)(t+u)=(2n-l)t+2nu\).

\subsection{Comparing the section costs}\label{deficit}
For \(s>q,\ n_1\ge1\), put
\[
 \Delta=\cut(\vv)+\sum_i G(n_i)-G(m),\qquad
 L=m+qu .
\]
By induction and \eqref{cut}, \(F(A)-G(m)\ge\Delta+E\). For each row \emph{size} \(j\) in the list \(\vv\), with repetitions, let
\[
 (U_j,t_j)=
 \begin{cases}
 ((q-j)(qj-m),q),&j\le q,\\
 ((j-q)(m-j),1),&j>q,
 \end{cases}
 \quad U=\sum_j U_j,\quad V_*=\sum_{j>q}U_j .
\]
Here and below \(V_*\) denotes a number, distinct from the sliced random symbol \(V\).

\begin{lemma}[Derivative comparison]\label{derivative}
Set \(y_j=(1-Q/j)_+u/D\), \(H(j)=j[-\ln(1-y_j)-y_j]\). Then
\begin{align}
 \Delta'&=\sum_j -j\ln(1-z_j)+H(m)-\sum_j H(j),
 &z_j&=\frac{U_j u}{j(t_j+u)L},\label{exactDelta}\\
 \Delta'&\ge\frac{u}{DL}\left(U+\frac{(q-1)V_*}{1+u}\right)
       +H(m)-\sum_j H(j). \label{weakDelta}
\end{align}
Moreover
\begin{equation}\label{H2}
 H(m)-\sum_j H(j)\ \ge\
 \frac{u^2}{2D^2}\left[\frac{(m-Q)_+^2}{m}
          -\sum_j\frac{(j-Q)_+^2}{j}\right]\ge0 .
\end{equation}
\end{lemma}
\begin{proof}
Use \(\partial_u g(z)=\ln((1+u)/(1+uz))\). For \(j>Q\) the derivative of the extended middle branch \(j[C+g(q/j)]\) exceeds the derivative of the line in \(G\) by \(H(j)\). Before this correction, the ratio inside the negative logarithm for a row of size \(j\) is
\[
 1-z_j=
 \begin{cases}
 \dfrac{(1+ju/m)(1+u/j)}{(1+u/q)(1+qu/m)}, &j\le q,\\[5pt]
 \dfrac{(1+ju/m)(1+qu/j)}{(1+u)(1+qu/m)}, &j>q .
 \end{cases}
\]
This proves \eqref{exactDelta}, and \(-\ln(1-z)\ge z\) gives \eqref{weakDelta}. In the series \(H(j)=\sum_{\nu\ge2}j y_j^\nu/\nu\) every summand divided by \(j\) is nondecreasing in \(j\). Each is thus superadditive. Retaining only \(\nu=2\) gives \eqref{H2}.
\end{proof}
Since \(V_*>0\) from the row \(s>q\), a nonnegative value of \(U\) gives strictness for \(u>0\). At \(q=5\) the terms \(H(j)\) vanish for all sizes under consideration.

\subsubsection{Integrating a derivative comparison}
Choose \(\delta\) with \(\delta(0)=\delta'(0)=0\) and \(\delta'\le\Delta'\). Let \(H\) now denote a retained lower bound on \(DE\) with \(H(0)=H'(0)=0\). Write \(\mathcal W(f)=D(Df)''=(D^2 f')'\). If \(\theta\ge0\) has zero value and slope at the origin, it suffices to show
\begin{equation}\label{test}
 \mathcal W(\delta)+DH''-D\theta''>0 .
\end{equation}
Indeed this is \(D[D\delta+H-\theta]''\). The bracket and its derivative start at zero. Integrating twice gives \(D[F(A)-G(m)]\ge D\delta+H>\theta\ge0\). Only the chosen lower functions are differentiated. Non-strict inequalities give the corresponding non-strict conclusion.

\clearpage
\section{Three and four symbols}\label{ternary}
We prove Proposition~\ref{cell} for \(q=3,4\) and all \(m\). The direct square bound in Appendix~\ref{common} and a star bound below leave only cells with a mixed axis and \(s>q\). At three symbols one cut suffices. At four symbols it is useful to choose the axis before estimating the cost of the cut.

\subsection{Stars}\label{c:stars}
Write \(x=1/m\), and let \(s_i\) be the number of leaves on active axis \(i\). Then \(\sum s_i=m-1\) and \(1\le s_i\le q-1\). Use \(P_0\), the output law from the origin, as reference. The mixture likelihood ratio and its independent centered summands have the form
\[
 L=1+x\sum_i V_i,\qquad
 V_i=
 \begin{cases}
 -s_i u/(1+u)&\text{with probability }(1+u)/D,\\
 u&\text{with probability }s_i/D,\\
 0&\text{otherwise}.
 \end{cases}
\]
Each leaf has divergence \(u\ln(1+u)/D\) from \(P_0\), so the divergence chain rule gives
\[
 F(A)/m=(1-x)u\ln(1+u)-D\E_0[L\ln L].
\]
Set \(l=1-(1-x)u/(1+u)\). We have \(L\ge l\), and
\[
 v_*=1+\frac{\operatorname{Var}_0 L}{1-l}
 =1+\frac{ux}{D}\left(1+u+\frac{\sum s_i^2}{m-1}\right)\le1+ux .
\]
For \(\ph(t)=t\ln t\) the quadratic interpolating \(\ph(l),\ph(v_*),\ph'(v_*)\) majorizes \(\ph\) on \([l,\infty)\), since the sign of its interpolation remainder is the sign of \(\ph'''(\xi)(t-l)(t-v_*)^2\le0\). The mean-one law on \(\{l,v_*\}\) matches the first two moments. Consequently
\[
 \E_0\ph(L)\le
 \frac{(v_*-1)\ph(l)+(1-l)\ph(v_*)}{v_*-l}.
\]
The right-hand side increases with \(v_*\) by convexity. Substituting \(1+ux\) gives
\begin{equation}\label{c:starP}
 F(A)/m\ge P(x,u):=(u+qx)\ln(1+u)-D\ln(1+ux).
\end{equation}

\subsubsection[Stars of intermediate size]{The range \(q\le m\le Q\)}
Put \(d=1-qx\) and \(z=(q-1)du/[q(1+u)(1+xu)]\). Direct differentiation gives
\[
 \partial_u[P-C-g(qx)]=\ln(1-z)+z+\frac{dz}{q-1}.
\]
Here \(z\le (q-1)d/[q(1+\sqrt{x})^2]\le12d/25\le9/25\). For \(d>0\),
\[
 -\ln(1-z)-z\le z^2\left(\frac12+\frac{z}{3(1-z)}\right)
 \le \frac{33}{100}dz <\frac{dz}{q-1}.
\]
The gap starts at zero and is strictly positive for \(m>q\).

\subsubsection[Large stars]{The range \(m\ge Q\)}\label{c:starlarge}
We show that for \(0\le x\le1/Q\), \(u>0\), the derivative
\begin{align}
 f(x,u)&=\partial_u[P-2C-(1-Qx)B]\notag\\
 &=\ln\frac{(1+u/q)^2}{(1+u)(1+ux)}
 +(1-qx)\left(\frac1{1+ux}-\frac1{1+u}\right)
 -\frac{u}{D}(1-Qx) \label{c:starf}
\end{align}
is positive. The endpoint \(x=1/Q\) was just proved. In terms of \(y=1+ux\) this function is \(A-\ln y+R/y+Ty\), where
\[
 R=\frac D u,\qquad T=\frac{q}{u(1+u)}+\frac{Q}{D},\qquad
 A=\ln\frac{(1+u/q)^2}{1+u}-\frac qu-\frac{D}{u(1+u)}-\frac{u+Q}{D}.
\]
Thus \(f\) is strictly convex in \(x\). At \(x=1/Q\) its \(x\)-derivative has the sign of \(-(2u^2-3u+27)\) for \(q=3\) and of \(-(5u^2-92u+128)\) for \(q=4\). This settles \(q=3\). For \(q=4\), any nonpositive minimum must be inside the strip \(1<u<17\). The boundary \(x=0\) cannot minimize, since its \(x\)-derivative has the sign of \(-2u^2+2u-8\).

For completeness we isolate the only possible interior minimum by elementary rational tests. At a stationary point in \((u,y)\),
\[
 Ty^2-y-R=0,\qquad
 y=\frac{R'/R-A'}{T'+TR'/R}
 =\frac{u^5+24u^4+98u^3+256u^2+336u+128}
 {4(u+4)(4u^3+10u^2+17u+8)} .
\]
The denominator in the derivative ratio is negative. Substitution into the quadratic leaves the polynomial equation
\[
 u^8-25u^7-55u^6+158u^5+1090u^4+2116u^3+688u^2-1792u-1024=0 .
\]
Descartes' rule of signs permits at most three positive roots. Substitution at \(0\), \(1\), \(4.0279\), \(4.028\), \(17\) and \(30\) gives the signs \(-,+,+,-,-,+\), respectively. Hence the root in the strip lies in \((4.0279,4.028)\). All displayed terminating decimals are exact rationals. The quadratic gives \(1.2090<y<1.2091\), by bounding \(T,R\) at the two endpoints. For \(t=(1+u/4)^2/((1+u)y)\) we have \(0<(1-t)/(1+t)<0.203\). With \(w=0.203\) the odd-power series bounds \eqref{c:starf} below by
\begin{align*}
 &-2w-\frac{2w^3}{3(1-w^2)}
 +\left(1-\frac{4(0.2091)}{4.0279}\right)
   \left(\frac1{1.2091}-\frac1{5.0279}\right)\\
 &\hspace{35mm}
 -\frac{4.028}{8.028}\left(1-\frac{16(0.2090)}{4.028}\right)>0.0006 .
\end{align*}
A nonpositive value would force an interior minimum in the closed rectangle by compactness, contradicting this bound. Integration from \(u=0\) completes the strict star bound.

\subsection{Applying the derivative bounds}
By~\eqref{weakDelta} we need only consider \(U<0\). In this case it is convenient to put
\begin{equation}\label{c:AT}
 \lambda=-U/q,\qquad T=\frac{U(Q-m)+q(q-1)V_*}{q^2},\qquad h=m/q .
\end{equation}
In particular, \eqref{weakDelta} implies
\begin{equation}\label{c:ATineq}
 \frac{D^2}u\Delta'\ \ge\ -\lambda+\frac{T}{h+u}.
\end{equation}
Indeed \(D/(1+u)\ge1\). If \(T\ge0\), we can instead use the lower bound \(-\lambda+J/D\), \(J=T\min(1,Q/m)\).

We specialize the integration rule~\eqref{test} to \(\theta=0\). If \(\Delta'\ge u R(u)/D^2\), let \(\delta(0)=0,\ \delta'=u R/D^2\). Since \(\Delta(0)=0\), we have \(\Delta\ge\delta\). For a sum \(P_*\) of the lower bounds in Corollary~\ref{distinct}, including the factors \(K\) but before division by \(D\), it is sufficient that
\begin{equation}\label{c:criterion}
 D(D\delta+P_*)''=R+uR'+D P_*''\ge0 .
\end{equation}
Indeed \(D\delta+P_*\) and its first derivative start at zero. For \(R=-\lambda+J/D\), the first two terms on the right sum to \(-\lambda+qJ/D^2\). For \(R=-\lambda+T/(h+u)\) they sum to \(-\lambda+hT/(h+u)^2\).
\subsection{Three states}\label{c:three}
Take \(q=3\). We only need \(s\ge4,\ n_1\ge2\). If there are no singleton rows, \(U\ge0\). Indeed, all rows of size at least three have nonnegative contributions. For \((s,2)\), \((s,2,2)\) and \((s,t,2)\), \(t\ge3\), the sums are \(s-2\), \(2s-8\) and \(2st-2s-2t-8\), respectively.

The only remaining form is \((s,t,1)\). For \(t=2\) we have \(U=-6,\ V_*=3(s-3)\). For \(t\ge3\) we have \(U=2(s-2)(t-2)-10\). Thus \(U<0\) with \(t\ge3\) leaves only \(t=3,\ 4\le s\le6\) and \(t=s=4\). In all these cases \(T\ge0\) in \eqref{c:AT}. We use the following bounds.

\paragraph{Two points in the second row, \(4\le s\le7\).}
Separate the row of size \(s\) from both other rows, then separate the last two rows within their group. The two-point row uses a product box of size two. Corollary~\ref{distinct} allows
\[
 P_*=(s-2)P_{s,2,3}+P_{2,1,1}.
\]
By \eqref{Psimple}, \(D P''_{2,1,1}\ge D/(2+u)>1\). Also
\[
 (s-2)D P''_{s,2,3}\ge
 \frac{(s-2)(3+u)(9+2u)}{(s+u)(s+3+u)}>1 .
\]
The numerator minus denominator has coefficients \(24s-s^2-54,\ 13s-33,\ 2s-5\) in increasing powers. This proves \eqref{c:criterion} with \(R=-2\).

\paragraph{Two points in the second row, \(s\ge8\).}
Use \eqref{weakDelta} and \eqref{H2}. The function \((x-9)_+^2/x\) is convex for \(x>0\), so its increment over \(s\) to \(s+3\) is at least \(4/11\). The first term of~\eqref{weakDelta} is \(6u(s-4-u)/[(1+u)D(s+3+3u)]\), which is increasing in \(s\). Use \(s=8\) in this term. Consequently
\[
 \Delta'\ge
 \frac{6u(4-u)}{(11+3u)(3+u)(1+u)}+\frac{2u^2}{11(3+u)^2}
 =\frac{2u(3u^3-19u^2+44u+396)}
 {11(1+u)(3+u)^2(11+3u)}>0 .
\]
Indeed \(3u^2-19u+44\) has negative discriminant.

\paragraph{Three or four points in the second row.}
Only the decision within the last two rows is needed, giving \(P_*=(t-1)P_{t,1,1}\). For \(t=3,\ s\ge5\), \eqref{Psimple} gives \(D P_*''\ge2D/(4+u)\ge3/2>\lambda\). For \(s=t=4\) it gives \(D P_*''\ge3D^2/((4+u)(5+u))\ge27/20>\lambda=2/3\). Finally at \((4,3,1)\), \(\lambda=2,\ T=J=2\). Using \eqref{Psecond} in \eqref{c:criterion} gives
\[
 2D P''_{3,1,1}-2+\frac{6}{D^2}
 =\frac{2(2u^4+19u^3+64u^2+84u+24)}
 {(u+2)(u+3)^2(u+4)^2}>0.
\]
This completes the induction for three states.
\subsection{Four states and the choice of a slicing axis}\label{c:four}
Here \(q=4,\ D=4+u,\ Q=16\). A \emph{mixed axis} is one belonging to a pair \(i,j\) with \(e_i+e_j\in A\). We may assume every mixed axis has \(s\ge5\), by Section~\ref{square}. For the rest of this appendix, a string such as \(321\) abbreviates the suffix \((3,2,1)\) of the section sizes \((s,3,2,1)\).

If some mixed axis uses two symbols, take it. Then \(U\ge0\). If some mixed axis uses three symbols, take one such axis. There is one useful exception. For \((5,4,1)\), a line of size four in \(A_1\) gives another mixed axis with section sizes \((4,2,2,2)\), covered by Section~\ref{square}. If \(A_1\) varies on at least two axes, each has at least three symbols. Thus \(A_0\) consists of the origin and two leaves on each of two axes. The three leaves of \(A_1\) split as two and one. Slicing on the axis with two gives \((6,2,2)\), for which \(U=0\). This avoids \((5,4,1)\).

Suppose now that every mixed axis uses four symbols. Choose one with the smallest second section size \(a=n_1\), and write the suffix as \((a,b,c)\). Let \(h_0\) be the number of mixed axes. The first section contains at least \(1+3(h_0-1)\) points. With exactly two mixed axes, \(a\le4\), and the second section size on the other axis is \(1+\#\{j\ge1:n_j\ge2\}\), which must be at least \(a\). For example, on three sites let the \((i,j)\)-entry of the following array count the allowed values of the third symbol, starting at zero. The row and column sums give two cuts of the same cell.\par\[\begin{pmatrix}2&1&1&1\\1&1&1&1\\1&0&0&0\\1&0&0&0\end{pmatrix} \qquad \begin{array}{ll}\text{rows}&(5,4,1,1),\\\text{columns}&(5,2,2,2).\end{array}\] The second cut puts this cell in the simpler \(222\) case.

\subsubsection{Counting when the last row is a singleton}
Suppose \(c=1\). If \(b=1,\ a\ge3\), or if \(a\ge4\) for any \(b\), then \(h_0\ge3\) by the preceding two-axis observation. Thus \(s\ge7\). When \(s=7\) the first section consists only of the origin and three leaves on each of two axes. Neither other axis can then have more than three points with digit \(1\) across all sections. Hence \(a\ge4\) implies \(s\ge8\).

For stronger counts assume \(h_0=3\), as \(h_0\ge4\) already gives \(s\ge10\). Call the other mixed axes \(j,k\), and let \(r_j,r_k\) count the points of \(A_1\) with digit \(1\) on each. We have \(r_j+r_k\le a\), since the origin contributes nothing and only \(e_j+e_k\) can be counted twice. For \(a\ge5\) we even have \(r_j+r_k\le a-1\), since some digit is at least two and the corresponding single-axis word with digit two is present. The same bound holds when \(a=3\), since the square needs four points. Any additional active axes are unmixed, so they occur only in single-axis words.

If \(b=1\), the first section must supply at least \(a-r_j\) and \(a-r_k\) words with the respective digits equal to one. Beyond the seven mandatory points, these two sets of extra words overlap in at most one word. Consequently
\[
 s\ge 7+(a-r_j-1)+(a-r_k-1)-1=2a+4-r_j-r_k .
\]
This gives \(s\ge8\) for \(a=3\) and \(s\ge10\) for \(a\ge5\). If \(a=4\) and \(s\le9\), then \(A_1\) must be a two-by-two square. In fact any other four-point down-set on two axes has \(r_j+r_k\le2\). When \(b=2\), the size-two row contributes only one further digit equal to one, so the same bound for \(s\) is reduced by one. This gives \(s\ge9\) for \(a\ge5,\ b=2,\ c=1\).

\subsubsection{The possible negative sums}
Table~\ref{c:tails} collects precisely the tests needed after discarding \(U\ge0\). The stated ranges are necessary bounds. They need not all be realized by cells. For every listed suffix with first entry at most four, \(V_*=(s-4)(m-s)\). For \(51,511,521,611\) it is \(7s-23,8s-26,9s-29,10s-28\), respectively.
\begin{table}[ht]
\centering
\caption{Remaining section sizes for four states. All intervals are inclusive.}\label{c:tails}
\small
\begin{tabular}{@{}ccc@{\hspace{12mm}}ccc@{}}
\toprule
Suffix & \(U\)& \(s\) & Suffix & \(U\)& \(s\)\\
\midrule
\(21\)&\(1-2s\)&\(\ge5\)&\(41\)&\(2s-23\)&\(6\ldots11\)\\
\(211\)&\(-4s-8\)&\(\ge5\)&\(411\)&\(-36\)&\(\ge8\)\\
\(221\)&\(-2s-11\)&\(\ge5\)&\(421\)&\(2s-35\)&\(8\ldots17\)\\
\(222\)&\(-12\)&\(\ge5\)&\(422\)&\(4s-32\)&\(5\ldots7\)\\
\(31\)&\(-8\)&\(\ge5\)&\(431\)&\(4s-40\)&\(8\ldots9\)\\
\(311\)&\(-2s-19\)&\(\ge8\)&\(432\)&\(6s-35\)&\(5\)\\
\(321\)&\(-20\)&\(\ge5\)&\(441\)&\(6s-51\)&\(8\)\\
\(322\)&\(2s-19\)&\(5\ldots9\)&\(442\)&\(8s-44\)&\(5\)\\
\(331\)&\(2s-27\)&\(5\ldots13\)&\(51\)&\(4s-29\)&\(5\ldots7\)\\
\(332\)&\(4s-24\)&\(5\)&\(511\)&\(2s-44\)&\(10\ldots21\)\\
&&&\(521\)&\(4s-41\)&\(9\ldots10\)\\
&&&\(611\)&\(4s-52\)&\(10\ldots12\)\\
\bottomrule
\end{tabular}
\end{table}

Here are algebraic details to check completeness. For a suffix of length \(k\) and total \(l\) with entries \(j\le4\),
\[
 U=(2m+12)l-l^2-4\sum_{\rm suffix} j^2-4km.
\]
This gives the rows with first entry at most four by substitution. For \(a\ge5\) the two-row case is nonnegative. With three rows, \(2\le b\le4\) gives \(U=(2a+2b-8)s+(2b-8)a-3b^2+4b\ge0\) by concavity in \(b\) and evaluation at \(2,4\). For \(b>4\) all terms are nonnegative. For \(b=1\) the sum is \(2as-6a-6s+1\), leaving only \(51\). With four rows and \(a\ge5\), the first section has \(s\ge7\), since at least three axes are mixed. When \(b,c\le4\),
\[
 U=2as+2(a+s)(b+c-6)-3b^2+2bc-3c^2.
\]
For \(2\le c\le b\le4\) it is nonnegative, as seen at the three vertices \((2,2),(4,2),(4,4)\) by concavity in \((b,c)\), using \(a\ge5,\ s\ge7\). For \(c=1\), use \(s\ge10\) at \(b=1\), \(s\ge9\) at \(b=2\), and \(s\ge8\) at \(b=3,4\). Substitution leaves the last three rows in Table~\ref{c:tails}. If \(b\ge5,\ c\le4\), the expression
\[
 U=2as+2b(a+s)+(2c-12)(s+a+b)-3c^2
\]
is increasing in \(s,a,b\) on these ranges and nonnegative already at \(s=7,\ a=b=5,\ c=1,4\). Use concavity in \(c\). When \(c\ge5\) all terms are nonnegative.

For later use, at fixed suffix \(\Delta\) is nondecreasing in \(s\ge16\). The linear terms in \(G(s)-G(m)\) cancel in the derivative with respect to \(s\). The cut is nondecreasing in each row weight by the weighted divergence argument in Lemma~\ref{extra}. This observation permits comparisons at a single large size to cover the whole upper tail.
\subsection{Four suffixes from one comparison}\label{c:ref}
The four suffixes \(211,21,221,311\) have a deficit \(-U\) growing with \(s\). We prove the estimate for \(211\) at a fixed \emph{total} size \(m\) and use half of this estimate for each of the other three suffixes. This is the only part that needs the curvature of the logarithm in \eqref{exactDelta}.

\subsubsection{The reference suffix 211}
Write \(\eta(v)=(v-16)_+^2/v\), \(h_i=\eta(m)-\eta(m-i)\), and
\[
 z=-\frac{3(m-4)u}{DL},\quad e=-\ln(1-z)-z,\quad L=m+4u .
\]
Here \(z\) is the argument \(z_1\) of a singleton. At \((m-4,2,1,1)\) use \eqref{weakDelta} with both singleton remainders restored and \eqref{H2}. In other words \(\Delta\ge\delta_0\), with \(\delta_0(0)=0\) and
\begin{equation}\label{c:refdelta}
 \delta_0'=\frac{u}{DL}\left[-4(m-2)+\frac{12(m-8)}{1+u}\right]
       +2e+\frac{u^2 h_4}{2D^2}.
\end{equation}
For the retained information take
\[
 P_0^*=(m-6)P_{m-4,3,4}+P_{2,2,2}.
\]
Indeed the lower box has size two, and the second decision within the lower group separates the two-point row from the singletons.

\begin{lemma}[Reference comparison]\label{c:reflemma}
For \(9\le m\le28\) and \(u>0\), \(D\delta_0+P_0^*>0\).
\end{lemma}
\begin{proof}
We give the polynomial details to keep the sign check independent of any numerical procedure. For \(z\le0\) we have \(2e\ge z^2/(1-z)\), by integrating \(v/(1+v)\) from zero to \(-z\). Since \(e'=zz'/(1-z)\),
\[
 2e+D e'\ge\frac{z^2}{1-z}\left(1+\frac{Dz'}z\right)
 =\frac{9m(m-4)^2u}{4L^2(1+u)(m+u)}.
\]
The last identity uses \(1+Dz'/z=Dm/(uL)\). From \eqref{Psecond}, \(DP''_{2,2,2}=2+8/D\) and
\[
 P''_{m-4,3,4}\ \ge\
 \frac{16+3u+6(m-6)u/L}{(m-4+u)(m+u)} .
\]
For the last bound the surplus over \eqref{Psimple}, after multiplying by \((m-4+u)(m+u)\), is
\[
 \frac{3u[(2m-12)m+2(m-4)u]}{(m+2u)(m+u)}
 \ \ge\ \frac{6(m-6)u}{m+2u}\ \ge\ \frac{6(m-6)u}{L}.
\]
Applying \eqref{c:criterion} to \eqref{c:refdelta}, or just differentiating twice, bounds \(D(D\delta_0+P_0^*)''\) below by \(W+u h_4\), where
\begin{align}
 W={}&-(m-2)\left(1+\frac{m(16-m)}{L^2}\right)
 +\frac{12(m-8)[4m+2mu+(m-12)u^2]}{L^2(1+u)^2}\notag\\
 &+\frac{9(m-4)^2muD}{2L^2(1+u)(m+u)}
 +2+\frac8D
 +\frac{(m-6)D[16+3u+6(m-6)u/L]}{(m-4+u)(m+u)} .\label{c:W}
\end{align}

Multiply by \(M=2D(1+u)^2 L^2(m+u)(m-4+u)\). Write \(MW=\sum_{i=0}^7 c_i u^i\). The coefficients in powers of \(v=m-9\) are below, in increasing order. Each row follows by multiplying the five terms of \eqref{c:W} by \(M\).
\[
\begin{array}{c|rrrrr}
 i & 1&v&v^2&v^3&v^4\\ \hline
 0&33696&147456&54848&6912&288\\
 1&64548&169280&45480&4384&148\\
 2&193848&136824&16648&1032&64\\
 3&199659&87646&1944&-622&-19\\
 4&89386&34247&-615&-331&-7\\
 5&20515&8257&-71&-37&0\\
 6&2480&1152&16&0&0\\
 7&128&64&0&0&0
\end{array}
\]
Only \(c_3,c_4,c_5\) need attention. Each has one sign change, starts positive, and is still positive at \(m=17\), with values \(628955,125858,63083\). Thus all coefficients are positive for \(9\le m\le17\).

For \(17\le m\le28\) put \(w=m-17\). We have \(h_4\ge w/8\). Up to \(m=20\) this is \(8(m-16)^2\ge m(m-17)\), a quadratic of negative discriminant after subtraction. From \(20\) to \(28\), \(h_4=4-1024/[m(m-4)]\) is concave, and it suffices to check both endpoints. To verify the three remaining coefficients for this range, the entries below are the coefficients in powers of \(w\) of \(4c_i+(w/2)[u^{i-1}]M\), where \([u^j]\) denotes coefficient extraction.
\[
\begin{array}{c|rrrrrr}
 i&1&w&w^2&w^3&w^4&w^5\\ \hline
 3&2515820&605024&87102&8658&398&6\\
 4&503432&155910&25266&2451&96&1\\
 5&252332&91832&10126&524&10&0
\end{array}
\]
All entries are nonnegative. This proves \(W+u h_4>0\) throughout. Integration twice proves the lemma.
\end{proof}

\subsubsection{The other three suffixes}
First assume \(9\le m\le28\). Compare \(\Delta'\) to half of \eqref{c:refdelta}. Each suffix has a singleton, so \(e\) is available. By convexity \(h_3\ge3h_4/4\), and \(h_5\ge h_4\). Thus
\begin{equation}\label{c:diff}
 \frac{D^2}u\left(\Delta'-\tfrac12\delta_0'\right)
 \ge \frac{D}{L}\left(U_d+\frac{3V_d}{1+u}\right),
 \qquad
 \begin{array}{c|rr}
 \text{suffix}&U_d&V_d\\ \hline
 21 &3&m-5\\
 221&-5&3m-29\\
 311&-13&3m-29
 \end{array}
\end{equation}
The entries subtract half the reference values at the same total \(m\). We compare the available \(P_*\) with \(P_0^*/2\) in the same way. Put \(P_d=P_*-P_0^*/2\). If the right side of \eqref{c:diff} is bounded below by \(R_d\), it suffices to prove
\[
 R_d+uR_d'+D P_d''\ge0 .
\]
This is \eqref{c:criterion} applied to the difference. Lemma~\ref{c:reflemma} provides strictness.

\paragraph{The suffix \(21\).}
The right side of \eqref{c:diff} is positive. Use
\(P_*=(m-5)P_{m-3,2,3}+P_{2,1,1}\).
In \eqref{Psecond} the first term for \((m-3,2,3)\) is at least half that for \((m-4,3,4)\), since \(3/(m-3+u)\ge2/(m-4+u)\). The second term has ratio \(2/3\), and \(m-5\ge m-6\). For the inner comparison
\[
 DP''_{2,1,1}-\tfrac12 DP''_{2,2,2}
 =\frac{2u^4+36u^3+177u^2+306u+144}
 {(u+2)(u+3)^2(u+4)(2u+3)}>0.
\]
For the omitted size \(m=8\), \eqref{weakDelta} allows \(R=-9/2\), and \eqref{Psimple} gives \(D P_*''\ge 3D(12+2u)/((5+u)(8+u))+D/(2+u)\ge18/5+1\).

\paragraph{The suffix \(221\).}
Take \(P_*=(m-7)P_{m-5,3,5}+P_{2,1,1}\), using the last two rows for the inner decision. By \eqref{c:ATineq} with \(U_d,V_d\), \(R_d=-5/4\) suffices for \(m\ge11\), since \(41m-428>0\). At \(m=10\) take \(R_d=-2\) using \(D/L\le 2/5\). By \eqref{Psecond}, keeping the positive inner difference and using \((3m+2u)/(m+2u)\ge1\),
\[
 DP_d''\ge D\left[\frac{12m-92}{(m-5+u)(m+u)}
                 +\frac{3(m-8)u}{2(m+u)^2}\right].
\]
For the subtracted term we used \(1/(m-4+u)\le1/(m-5+u)\) before taking the difference. At \(m=10\) subtracting \(2\) on the right and clearing \((m-5+u)(m+u)^2\) gives \(u^3+5u^2+52u+120\). For \(11\le m\le28\) subtract \(5/4\) and clear four times the same denominator. The coefficients in ascending powers of \(u\) are
\[
 m(-5m^2+217m-1472),\quad
 57m^2-438m-512,\quad
 6m^2-21m-295,\quad 6m-53 .
\]
All are positive, by concavity of the first parenthesis and monotonicity of the last three.

\paragraph{The suffix \(311\).}
Here \(m\ge13\). Use \(P_*=(m-9)P_{m-5,3,5}+2P_{3,2,2}\).
In \eqref{c:ATineq} for the difference, \(T_d=(49m-556)/16\) and \(J_d=T_d\min(1,16/m)\ge5\). Hence take \(R_d=-13/4+5/D\). Directly from \eqref{Psecond},
\[
 DP_{3,2,2}''-2=\frac{2(6u^3+46u^2+95u+25)}
 {(u+3)(u+5)^2(2u+5)}>0 .
\]
Thus the inner decisions contribute at least \(3-4/D\) to \(DP_d''\). For the first decision the difference contributes at least
\[
 \frac{D[12(m-11)+3(m-12)u/2]}{(m+u)^2}>\frac12 .
\]
The latter inequality follows by comparing coefficients for \(13\le m\le28\), using \(48(m-11)>m^2/2\). In total the required expression is bounded below by \(1/4-4/D+20/D^2>0\).

\subsubsection{All four suffixes at larger sizes}
By monotonicity in \(s\) it suffices to show \(\Delta>0\) without any retained information at \(m=28\). Here \(s\ge23\) for all four suffixes. For the reference use \(e\ge z^2/[2(1-z)]\) directly in \eqref{c:refdelta}. At \(m=28\) this yields
\[
 \frac{D^2}u\delta_0'\ge
 \frac{8\,p(u)}{21L(1+u)(28+u)},\quad
 p(u)=13u^4+195u^3-1974u^2-2996u+39984 .
\]
Both \(p(6+v)\) and \((1+v)^4p(6/(1+v))\) have positive coefficients, respectively
\[
 (9912,5608,4344,507,13),\qquad
 (9912,6000,114912,141960,39984).
\]
They cover \(u\ge6\) and \(0<u\le6\). The suffix \(21\) now follows from \eqref{c:diff}. For \(221,311\) retain also the leftover \(u(h_5-h_4/2)/2\ge u/2\) in \eqref{c:diff}. The resulting lower bound is at least
\[
 \frac{D}{L}\left(-13+\frac{165}{1+u}\right)+\frac u2
 =\frac{2u^3+3u^2+114u+608}{L(1+u)}>0 .
\]
This completes the four comparisons.
\subsection{Four states, completion of the induction}\label{c:easy}
For brevity write \(B_{n,k,l}=DP_{n,k,l}''\) in this section. All the following uses have \(l\le2n\), so
\begin{equation}\label{c:lowB}
 B_{n,k,l}\ \ge\ \frac{D(4l+ku)}{(n+u)(n+l+u)} .
\end{equation}
We sum these quantities with the counts in Corollary~\ref{distinct}. If \(T\ge0\), it suffices by \eqref{c:criterion} to reach \(\lambda-4J/D^2\), or just \(\lambda\) when convenient. Substitution in Table~\ref{c:tails} shows that among the remaining suffixes \(T\ge0\) except for \(31,321\) at \(s=5\). Indeed for \(m\ge16\) this follows from \(U<0\), and for \(m<16\) the numerator of \(T\) is increasing in \(s\) for these suffixes.

Three suffixes \(222,321,411\) have \(m=s+6\) and \(U\ge-36\). For \(s\ge16\) evaluate at \(s=16\) by monotonicity. From \eqref{weakDelta} and \eqref{H2}, \(V_*=72\) gives
\[
 \frac{D^2}u\Delta'\ge\frac{D}{22+4u}
   \left(-36+\frac{216}{1+u}\right)+\frac{9u}{11}
 =\frac{18(2u^3-9u^2+33u+440)}{11(22+4u)(1+u)}>0 .
\]
The quadratic \(2u^2-9u+33\) is positive. In the three cases below we may thus take \(s\le16\).

\subsubsection{Suffixes starting with two or three}
\paragraph{The suffix \(222\).}
The first decision gives
\[
 (s-2) B_{s,3,6}\ge\frac{3(s-2)D(8+u)}{(s+u)(s+6+u)}>3=\lambda .
\]
After cancelling \(3\) and subtracting the denominator, the coefficients are \(-s^2+26s-64,\ 10s-30,\ s-3\), all positive for \(5\le s\le16\).

\paragraph{The suffix \(31\).}
The last decision gives \(2B_{3,1,1}\ge2D/(3+u)>2=\lambda\). For \(s=5\) use \(R=-20/9\) in \eqref{c:criterion}, valid by \eqref{c:ATineq} with \(T=-1/2\). The first decision supplies also \(B_{5,2,4}\ge(4/5)(16/9)>2/9\).

\paragraph{The suffix \(321\).}
Within the suffix, take the first row against the other two, then distinguish the last two. This gives
\[
 B_{3,2,3}+B_{2,1,1}\ge 3+\frac{2}{3+u}+\frac{2}{2+u}.
\]
The first decision, before entering the suffix, supplies at least
\(3(s-4)D(8+u)/((s+u)(s+6+u))\). For \(6\le s\le16\) this exceeds \(2\), by the coefficients
\(-2s^2+84s-384,\ 32s-156,\ 3s-14\) after subtraction. This gives \(\lambda=5\). When \(s=5\), take \(R=-5-7/(11+4u)\) in \eqref{c:ATineq}. We have \(R+uR'\ge R\), \(2/(2+u)\ge7/(11+4u)\), and
\[
 \frac2{3+u}+\frac{3D(8+u)}{(5+u)(11+u)}-2
 =\frac{u^3+9u^2+30u+68}{(3+u)(5+u)(11+u)}>0.
\]

\paragraph{The suffix \(322\).}
The first decision within the suffix gives \(B_{3,2,4}\ge2D(8+u)/((3+u)(7+u))>2\). The first decision on all rows supplies at least \((s-4)B_{s,3,7}\ge (4/9)(28/16)>1/4\), since \(5\le s\le9\). Here \(\lambda\le9/4\).

\paragraph{The suffix \(331\).}
The last decision gives \(2B_{3,1,1}\ge2+2/(3+u)\). Add the first decision \((s-4)B_{s,3,7}\). For \(6\le s\le13\), its lower bound \((s-4)D(28+3u)/((s+u)(s+7+u))\) exceeds \(9/4\), by comparing coefficients. At \(s=5\) use
\[
 \frac{2}{u+3}+\frac{D(28+3u)}{(5+u)(12+u)}-\frac94
 =\frac{3u^3+24u^2+65u+204}{4(u+3)(u+5)(u+12)}>0 .
\]
Thus the contribution exceeds \(17/4\ge \lambda\).

\paragraph{The suffixes \(332,432,442\).}
Use only the decision between the first two rows of the suffix and its last row. With \(n=6,7,8\) the sum of the first two sizes, there are at least \(n-4\) qualifying words. No other information inside this suffix is used. The bound
\[
 (n-4)B_{n,1,2}\ge\frac{(n-4)D(8+u)}{(n+u)(n+2+u)}
 \ge \frac{32(n-4)}{n(n+2)}\ge\frac43
\]
exceeds \(\lambda\le5/4\).

\subsubsection{The remaining suffixes}
\paragraph{The suffixes \(41,51\).}
For \(41\), \(\lambda\le11/4\) and \(J\ge4\). The last decision gives \(3B_{4,1,1}\ge3D/(D+1)\). This suffices since \(1/4+16/D^2\ge4/D>3/(D+1)\). For \(51\) we have \(\lambda\le9/4,\ J\ge6\). The last decision gives \(4B_{5,1,1}\ge4D^2/((D+1)(D+2))\), exceeding \(9/4\) for \(D\ge5\). For \(4\le D\le5\), adding \(4J/D^2\) gives at least \(64/30+24/25>9/4\).

\paragraph{The suffixes \(421,422,431,441\).}
For \(421\) take the first decision within the suffix and its final decision. These give
\[
 2B_{4,2,3}+B_{2,1,1}\ge5-\frac4{7+u}+\frac2{2+u}>\frac{19}4\ge \lambda ,
\]
since \(u^2+u+38>0\). For \(422\), \(2B_{4,2,4}\ge4>\lambda\). For \(431\) use \(2B_{3,1,1}\ge2D/(3+u)>2\ge \lambda\). For \(441\), \(3B_{4,1,1}\ge3D/(5+u)\ge12/5>\lambda\).

\paragraph{The suffixes \(511,521,611\).}
For \(511\), \(\lambda\le6\) and \(J\ge12V_*/m\ge32\), since \(m=s+7\ge17\). Thus
\[
 4B_{5,2,2}+\frac{4J}{D^2}
 \ge\frac{8D^2}{(D+1)(D+3)}+\frac{128}{D^2}
 >8-\frac{32}D+\frac{128}{D^2}\ge6 .
\]
Here \((D+1)(D+3)<(D+2)^2\) and \((1+2/D)^{-2}\ge1-4/D\).
For \(521\), \(3B_{5,2,3}\ge3(4/5)(12/8)>5/4\ge \lambda\). For \(611\), \(5B_{6,2,2}\ge10D^2/((D+2)(D+4))\ge10/3>3\ge \lambda\).

\paragraph{The suffix \(411\).}
Here \(\lambda=9\) and \(8\le s\le16\). The internal decision gives \(3B_{4,2,2}\ge6D/(D+2)\). For the first decision let \(K\) count the points of \(A_0\) outside the product box of \(A_1\). We always have \(K\ge s-8\). In fact \(K\ge4\) throughout this range. When \(s=8,9\), the square identified in Section~\ref{c:four} gives \(K\ge s-4\). When \(s=10,11\), if \(A_1\) uses at most two axes its box has size at most six. If it uses three, it consists of the origin and three unit vectors. Then \(h_0\ge4\). On any of these three axes the first section has at least three words with digit one, including the unit vector, so at least two words beyond the \(1+3(h_0-1)\ge10\) mandatory points are needed. This excludes the three-axis alternative.

For \(s=8,9\), \(J\ge27/2\), and the first decision gives
\[
 K B_{s,3,6}\ge \frac{12D(D+4)}{(D+5)(D+11)}
 \ge\frac{12D}{D+13}.
\]
For \(10\le s\le16\), \(J\ge27\), and
\[
 K B_{s,3,6}\ge\frac{12D(D+4)}{(D+8)(D+14)}
 \ge\frac{12D}{D+23}.
\]
Indeed for \(s\le12\) use \(K\ge4\), and for \(12\le s\le16\) the ratio \((s-8)/((s+u)(s+6+u))\) increases in \(s\). To finish, use \(6D/(D+2)>6-12/D\). The two sufficient bounds are
\[
 \frac{12D}{D+j}+\frac{b}{D^2}-3-\frac{12}{D}>0,
 \qquad (j,b)=(13,54),\ (23,108).
\]
Multiplying by \(D^2(D+j)/3\) gives \(3u^3+19u^2-26u+18\) and \(3u^3+9u^2-128u+364\), respectively. The first quadratic part has negative discriminant. In the second, the quadratic part is positive up to \(u=3\), and the cubic increases thereafter.

All the comparisons are strict for \(u>0\). Together with the square and star arguments and equality under compression, this proves Proposition~\ref{cell} for both alphabets.

\clearpage
\section{Five symbols and equal label probabilities}\label{five}
We prove the remaining case of Proposition~\ref{cell}. Here \(q=5\), \(Q=25\), \(D=5+u\), and \(6\le m\le25\). Write a section list as \((s,n_1,\ldots)\), as in~\eqref{cut}. The bound on the square in Appendix~\ref{common} applies for \(s\le5\). The proof for \(s\ge6\) has three stages. We obtain inequalities in the section sizes, show how to choose sections that obey one of those inequalities, and give the polynomial sign checks for the resulting short list of bounds. Stars require a more accurate estimate than the one used for \(q=3,4\).

The table gives a guide to the nine bounds used in Section~\ref{algebra}. For a cut, let \(a\) count nonempty rows, \(k\) singleton rows, and \(\ell\) two-point rows. A large row has size at least three. The first six bounds assume the cut has been chosen as in Section~\ref{geometry}, with largest size \(s\ge9\) and second size at least two. The final three use a different cut, on an unmixed axis. Section~\ref{binaryfamily} finishes the exceptional cases by inspecting a pair of coordinates.
\begin{center}\small
\begin{tabular}{@{}cll@{}}
\toprule
Bound&When it is used&Formula\\
\midrule
\(\mathsf T\)&\(\ell=0,\ k=2\), all large rows after the first have size three&\eqref{caseT}\\
\(\mathsf R\)&remaining \(\ell=0\) cases with \(1\le k\le2,\ a\le4\)&\eqref{caseR}\\
\(\mathsf L\)&remaining \(\ell=0\) cases with \(1\le k\le2,\ a=5\)&\eqref{caseL}\\
\(\mathsf D\)&\(k=1,\ \ell\ge1\), with an increment for additional twos&\eqref{caseD}, \eqref{caseE}\\
\(\mathsf H\)&\(k=2,\ \ell=1\), after the exceptional cut is removed&\eqref{caseH}\\
\(\mathsf W\)&\(k=2,\ \ell=2\)&\eqref{caseW}\\
\(\mathsf F_0,\mathsf F_1,\mathsf F_2\)&two mixed axes and one to three leaves on another axis&\eqref{caseF}\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Stars of every required size}\label{stars}
Consider a star with \(m\in[6,25]\) points. It consists of the origin and \(s_i\in\{1,2,3,4\}\) single-coordinate leaves along axis \(i\), with \(\sum_i s_i=m-1\). Under the origin's output law, the likelihood ratio of the mean output law and its lower bound are
\[
 L=1+\sum_i X_i,\quad
 X_i=\frac{u}{m}\begin{cases}
 -s_i/(1+u)&\text{with probability }(1+u)/D,\\
 1&\text{with probability }s_i/D,\\
 0&\text{otherwise},
 \end{cases}
 \qquad
 l=\frac{1+u/m}{1+u}.
\]
The \(X_i\) are independent and centered. Each leaf has divergence \(u\ln(1+u)/D\) from the origin's law. Thus
\begin{equation}\label{starcost}
 F(A)/m=(1-1/m)u\ln(1+u)-D\E_0[L\ln L].
\end{equation}

\subsubsection{Recovering a variance term}
The mean-one law supported at \(l\) and \(v=1+u/m\) gives a convenient upper estimate of the last expectation. We will subtract a positive correction. Let \(\E_*\) denote expectation after weighting the reference law by \((L-l)/(1-l)\). For \(\ph(x)=x\ln x\),
\begin{equation}\label{weighted}
 \E_0\ph(L)=\ph(l)+(1-l)\int_0^1\big[1+\E_*\ln(l+t(L-l))\big]\dd t .
\end{equation}
Writing \(X_i^{\min}=-s_i u/[m(1+u)]\) shows that this weighting is a mixture. Select \(i\) with probability \(\pi_i=s_i/(m-1)\), tilt only \(X_i\) by \((X_i-X_i^{\min})/(-X_i^{\min})\), and leave the others independent with their original laws. Given \(i\), replace that variable by its new mean, increasing the logarithmic expectation by concavity. The remaining argument of the log is
\[
 z_i+tS_i,\quad z_i=l+t(v_i-l),\quad
 v_i=1+\frac{u(1+u+s_i)}{mD}\le v,\quad S_i=\sum_{j\ne i}X_j .
\]
Write \(z=l+t(v-l)\), \(\sigma_i^2=\E_0 S_i^2\). Since the independent summands are centered and bounded above by \(u/m\), \(\E_0 S_i^3\le (u/m)\sigma_i^2\).

For \(x>-1\), \(x-\ln(1+x)=x^2\int_0^1 a/(1+ax)\,\dd a\ge x^2/[2(1+2x/3)]\). With \(x=tS_i/z_i\), apply Jensen under the weights \(S_i^2/\sigma_i^2\), then use \(z_i\le z\). We obtain
\[
 \E_0\ln(z_i+tS_i)\le
 \ln z-\frac{t(v-v_i)}z-\frac{t^2\sigma_i^2}{2z(z+2tu/(3m))}.
\]
Set \(\sigma_*^2=(m-5)u^2/[m^2(1+u)]\). The loss in variance from partially filled axes is covered by the middle term. Indeed put \(\delta=\sum_i\pi_i(4-s_i)\). Then
\begin{align*}
 \sum_i\pi_i(v-v_i)&=\frac{u\delta}{mD},\\
 \sum_i\pi_i(\sigma_*^2-\sigma_i^2)
 &\le\frac{u^2(m-1)\delta}{m^2D(1+u)}
 =(1-l)\sum_i\pi_i(v-v_i).
\end{align*}
For the inequality use \(\E_0 X_j^2=u^2s_j(1+u+s_j)/[m^2D(1+u)]\), replacing the omitted \(s_i\) by four in the full-axis term. As \(z\ge t\), the last logarithmic bound therefore holds on average with \(z_i\) replaced inside the expectation as above, the middle term dropped and \(\sigma_i^2\) replaced by \(\sigma_*^2\).

The function \(1/[z(z+2tu/(3m))]\) is convex in \(t\), since it is the reciprocal of a product of positive increasing affine functions. In \eqref{weighted}, integrate with density \(3t^2\) and use the mean \(3/4\). Formula \eqref{starcost} gives
\begin{align}
 F(A)/m&\ge P_m+E_m,\qquad
 P_m=(u+5/m)\ln(1+u)-D\ln(1+u/m),\label{starcor}\\
 E_m&=\frac{D(1-l)\sigma_*^2}{6w(w+u/(2m))}
 =\frac{8u^3(m-5)(m-1)(u+5)}
 {3m(m+u)(3u+4)(3mu+4m+5u^2+6u)},\quad w=(l+3v)/4.\notag
\end{align}
The term \(P_m\) follows by integrating \(\ln z\), equivalently by taking the secant of \(\ph\) on \([l,v]\). The correction is essential for this approach. At \(m=25,\ u=5\), we have \(-0.145<P_{25}-2C<-0.144\) whereas \(E_{25}=640/3591>0.178\).

\subsubsection{One comparison at size 25}
Set \(d_m=1-5/m\), \(\Delta_m=P_m-C-g(5/m)\), \(b_m=4mu/[5(1+u)(m+u)]\) and \(z_m=d_m b_m\). Differentiation gives
\begin{equation}\label{starder}
 \frac{\Delta_m'}{d_m^2}
 = b_m\left[\frac14-b_m\sum_{j\ge0}\frac{z_m^j}{j+2}\right].
\end{equation}
Both \(b_m,z_m\) increase with \(m\). For \(0\le u\le25\) also \(E_m/d_m^2\ge E_{25}/d_{25}^2\). Clearing the positive denominators and removing the factor \(25-m\) reduces this to
\[
 (30-5m)u^3+(34m+36)u^2+(90m^2-25m)u+120m^2-100m\ge0.
\]
There is at most one positive root, and the value at 25 is \(30(79m^2-1920m+16375)>0\). Each \(E_m\) increases for \(u>0\), by \eqref{starcor}. Indeed after removing positive factors its derivative has the numerator
\[
 m^2(18u^3+117u^2+304u+240)+m(24u^4+124u^3+430u^2+400u)
      -37u^4+48u^3+120u^2 .
\]

Suppose \(F_*=\Delta_{25}+E_{25}>0\) for \(u>0\). The ratio \(R=b_m/b_{25}=m(25+u)/[25(m+u)]\) is positive and nonincreasing with \(R(0)=1\). Integrating \eqref{starder} by parts gives
\[
 \frac{\Delta_m(u)}{d_m^2}\ge
 \frac{R(u)\Delta_{25}(u)+\int_0^u(-R'(v))\Delta_{25}(v)\,\dd v}{d_{25}^2}>
 -\frac{E_{25}(u)}{d_{25}^2} .
\]
This settles \(0<u\le25\). For \(u\ge25\) the bracket in \eqref{starder} is positive, since \(b_m\le5/13\), \(z_m\le4/13\), and
\((5/13)\sum_{j\ge0}(4/13)^j/(j+2)<1/4\). The last bound follows by keeping the terms \(j=0,1,2\) and bounding the rest by a geometric series with denominator 5. This extends the comparison by monotonicity.

It remains to prove the assertion for \(F_*\). It and its first derivative vanish at zero. Use
\[
 F_*=(u+1/5)\ln(1+u)-(u+5)\ln(1+u/25)-2C
       +\frac{256u^3(u+5)}{5(u+25)(3u+4)(5u^2+81u+100)} .
\]
Multiplying \(F_*''\) by the positive polynomial
\((5/16)(u+1)^2(u+5)(u+25)^3(3u+4)^3(5u^2+81u+100)^3\)
gives coefficients with signs, in increasing powers,
\[
 +\ +\ +\ \mid\ -\ -\ -\ -\ \mid\ +\ +\ +\ +\ \mid\ -\ -\ - .
\]
For direct multiplication, put \(R_1=u^3(u+5)\), \(R_2=(u+25)(3u+4)(5u^2+81u+100)\). Use
\[
 (R_1/R_2)''=\frac{R_1''R_2^2-2R_1'R_2R_2'-R_1R_2R_2''+2R_1(R_2')^2}{R_2^3}.
\]
The signs of \(F_*''\) at \(0,1,5,25\) are \(+,-,+,+\), and its leading sign at infinity is negative. Descartes' rule therefore puts one root in each of \((0,1),(1,5),(25,\infty)\) and no others. Also
\[
 F_*(5)>0.033,\qquad -0.001<F_*'(5)<0,\qquad F_*'(6)>0.002 .
\]
The derivative tends to zero at infinity. Its monotonicity intervals show that the only interior minimum is in \((5,6)\), where the tangent at 5 bounds \(F_*\) below by \(0.032\). This proves the assertion and the strict star comparison for every \(6\le m\le25\).

\subsection{Keeping the single-row remainders}
In \eqref{weakDelta} we may first replace \(U,V_*\) by any lower bounds \(U_0,V_0\) independent of \(u\). Both multipliers there are positive. It is important to do this \emph{before} differentiating. Let \(k,\ell,h\) count the rows of size one, two and at least three, respectively. Restore in \(\delta'\) the exact remainders \(j[-\ln(1-z_j)-z_j]\) for all singletons. For \(m>10\) we may also restore the remainders for any \(t_2\) of the \(\ell\) two-point rows. With \(\eta\in\{0,1\}\), define
\begin{align}
 b&=\frac{5m+2mu+5u^2}{L^2},\qquad
 c=\frac{4[5m+2mu+(m-20)u^2]}{L^2(1+u)^2},\notag\\
 \mathcal B_{\eta,t_2}(U_0,V_0)
 &=U_0 b+V_0 c+\frac{16km(m-5)^2uD}{5L^2(1+u)(m+u)}
 +\eta\frac{64k(m-5)^3u^3}{23L^2(1+u)(m+u)D}
 +t_2\mathcal B_2,\label{B}\\
 \mathcal B_2&=\frac{9m(m-10)^2uD}{5L^2(2+u)(m+2u)} .\label{R2}
\end{align}
Then \(\mathcal W(\delta)\ge\mathcal B_{\eta,t_2}(U_0,V_0)\). The switch \(\eta\) keeps a second positive term from the singleton estimate.
Here are details of the constants. The terms \(U_0 b+V_0 c\) come by differentiation of \(Du[U_0+4V_0 /(1+u)]/L\). Write \(z=z_j<0\) and \(e=-\ln(1-z)-z\). Then
\[
 2e=2z^2\int_0^1\frac{t}{1-zt}\,\dd t
 \ge\frac{z^2}{1-2z/3}\ge\frac{z^2}{1-z}.
\]
Using \(e'=zz'/(1-z)\), \(1+Dz'/z=Dm/(uL)\), and
\(1-z=5(m+ju)(j+u)/(jDL)\), we obtain
\begin{equation}\label{rowrem}
 jD(2e+De')\ge \frac{(5-j)^2(m-5j)^2muD}{5L^2(j+u)(m+ju)} .
\end{equation}
For a singleton, \(-z\le4(m-5)/(5+\sqrt m)^2\le4/5\). The difference between the two fractions in the preceding bound for \(2e\) is \((-z)^3/[(3-2z)(1-z)]\ge5(-z)^3/[23(1-z)]\). This gives the term with \(\eta\) in \eqref{B}.

\subsubsection{A direct proof when no row is a singleton}\label{threes}
Write \(a=k+\ell+h\) for the number of nonempty rows. Call a cut regular if
\[
 n_1\ge2,\qquad s\ge\max\{6,2a-1\}.
\]
In Section~\ref{geometry} we use this argument whenever a regular cut with \(k=0\) is available. Here assume both conditions. We use neither the two-point remainder nor \(\theta\).

If \(\ell=0\), let \(R=\sum_j(5-j)_+\), \(y=m-5a+R=\sum_j(j-5)_+\), and let \(c_4\) be the number of fours. The sum of the squared excesses is at most \(y^2\), so
\[
 V_*\ge y(m-5-y),\qquad
 U\ge(5a-5-2R)y-R(5a-15-R)+5c_4 .
\]
Here \(R\le2a-2\). For \(2\le a\le4\) put \(y\ge1\) in this increasing affine bound to obtain \(U>0\). For \(a=5\), \(y\ge4\) gives \(U\ge80-18R+R^2\ge0\). This suffices by \eqref{weakDelta}.

\paragraph{Pairing the larger rows.}
Suppose \(\ell\ge1\). Set \(z=2\ell,\ n=m-z,\ K=n-2h=m-2a\). Let \(U_H=U+3\ell(m-10)\) be the contribution of the \(h\) rows of size at least three. We claim
\begin{equation}\label{pairbound}
 U_H\ge z(m-13),\qquad V_*\ge z(m-13).
\end{equation}
To see this, sum over the large row sizes \(j\), counting repeated sizes separately. A sum over pairs is over distinct rows once each. Then
\[
 U_H=z(n-5h)+\sum_{\rm pairs\ (i,j)}[2ij-5(i+j)]
              +4\sum_j j(5-j)_+ .
\]
Each pair contributes at least \(-12\). A pair \((s,j)\) together with \(4j(5-j)_+\) contributes at least \(\min(s+9,5s-25)\), by considering \(3,4,\ge5\). Put \(Z=z(n-5-2(h-1))\). Thus
\begin{align*}
 U_H-Z&\ge(h-1)\big[\min(s+9,5s-25)-6(h-2)-3z\big],\\
 V_*-Z&\ge(h-1)\min(3s-15-z,5s-25-3z).
\end{align*}
For the second line, each large row \(j\) other than the first contributes
\((s-5-z)j+2z+(j-5)_+(m-j)\) to the difference. The minimum is bounded below by the smaller value at 3 and 5, since the expression increases for \(5\le j\le s\). Now \(Z-z(m-13)=2z(5-a)\). If \(a=5\), use \(s\ge9\), and if \(a=4\), \(s\ge7\) and \(2z\ge4\). For \(a\le3\) use \(s\ge6\) and \(h\le2\). These substitutions prove \eqref{pairbound}.

\paragraph{A rational lower bound.}
Write \(j^{[v]}\) for \(v\) copies of size \(j\). Separate the twos as the lower block. By Lemma~\ref{extra} and \(P_e\ge eP_1\) for integers \(e\ge1\), we can take \(H=K P_1\) at \((n\mid2^{[\ell]})\). Formula \eqref{Z} gives
\[
 DH''\ge K\ell p,\qquad
 p=\frac{D}{m+u}\left(\frac{10}{m-2+u}+\frac{6u}{m+6u}\right).
\]
If \(17\le m\le25\), then \(K\ge m-10\), \(U\ge-\ell(m-4)\), \(V_*\ge2\ell(m-13)\). Use these last two bounds in \eqref{weakDelta} before differentiation. For \(m\le16\) only a few tails can have \(U<0\),
\begin{center}\small
\begin{tabular}{@{}c c c c c c c@{}}
\toprule
\((n_1,\ldots)\)& \(22\)& \(222\)& \(322\)& \(422\)& \(522\)& \(52\)\\
\(s\)&\(9\)--\(12\)&\(7\)--\(10\)&\(7\)--\(9\)&\(7,8\)&\(7\)&\(6\)\\
\bottomrule
\end{tabular}
\end{center}
Here \(a\le4\). For \(h=1\) use \(U=\ell(20-4\ell-m)\). For \(h=2\), the second large size is \(3,4,5\) or larger. For a size larger than five, moving its excess to \(s\) can only lower \(U\), by concavity of \((j-5)(m-j)\) for \(j\ge5\). For \(h=3\) only the tails \(332,432\) fit and give \(U>0\). Substitution in the table gives \(m\ge13\), \(-5U\le6\ell K,\ 5V_*\ge4\ell K\). Consequently, in the two ranges it suffices to show respectively
\begin{equation}\label{noone}
 f=-(m-4)b+2(m-13)c+(m-10)p>0,\qquad
 g_*=-6b+4c+5p>0 .
\end{equation}

\paragraph{Checking the two signs by hand.}
Let \(A_i,B_i\) be the coefficients of \(u^i\) in \(Mf,Mg_*\), with
\[
 M=L^2(1+u)^2(m+u)(m-2+u)(m+6u).
\]
The table records signs in increasing powers of \(m-17\) on the left and \(m-13\) on the right, followed by the value at the other endpoint. It involves polynomials of degree at most five.
\begin{center}\small
\begin{tabular}{@{}lcr@{\qquad}lcr@{}}
\toprule
 & \(m-17\)&\(m=25\)& & \(m-13\)&\(m=16\)\\
\midrule
\(-A_2\)&\(++++++\)&14971875&\(B_0\)&\(+++++\)&3891200\\
\(-A_3\)&\(++++++\)&6552000&\(B_1\)&\(+++--\)&2979840\\
\(A_6\)&\(+++\)&72075&\(B_2\)&\(++---\)&1139488\\
\(A_7\)&\(++\)&1620&\(B_3\)&\(++---\)&1305520\\
\(4A_0+11A_2\)&\(++++++\)&421246875&\(B_4\)&\(++--\)&808254\\
\(11A_4+A_2\)&\(++----\)&184200&\(B_5\)&\(++-\)&200870\\
\(A_1+3A_3\)&\(+++++-\)&42125250&\(B_6\)&\(++\)&20658\\
\(12A_5+A_3\)&\(++----\)&1677240&\(B_7\)&\(+\)&570\\
\bottomrule
\end{tabular}
\end{center}
For example \(A_7=60(2m-23)\), and \(11A_4+A_2=-m^5-228m^4+8652m^3-39825m^2-378914m-1811700\). Every row is positive throughout by the single sign change rule or coefficient positivity. Thus \(Mg_*>0\), and
\[
 Mf>-\frac{A_2}{11}(u^2-11/2)^2-\frac{A_3u}{12}(u^2-6)^2\ge0.
\]
At \(m=25\) we also need \(f>1/5\). The coefficients of \(M(f-1/5)\) are
\[
 (144687500,56887500,-19712250,-8578650,953160,642360,70150,1590).
\]
In each of the even and odd triples of degrees \(0,2,4\) and \(1,3,5\), the middle coefficient squared is less than four times the product of its neighbors. This proves the stronger bound. Thus regular sections without singletons require no calculation from Section~\ref{algebra}.
\subsection{Reducing the degrees of the section inequalities}\label{regular}
We now treat cuts with \(s\ge9,\ n_1\ge2\) and \(1\le k\le2\). Here \(k,\ell,h\) count singleton rows, two-point rows and large rows (size at least three), and \(a=k+\ell+h\). We assume the isolated symbols have been redistributed according to Section~\ref{geometry}. The only extra restriction on which cut to use occurs in test \(\mathsf H\).

\subsubsection{Common lower bounds}
Put \(S=L^2(m+u)\). In \eqref{B} denote the right side by \(B_\eta(U_0,V_0;k,t_2)\) after replacing \(\mathcal B_2\) by
\[
 \widehat B_2=\frac{9m(m-10)^2u(10+u)}{10S(2+u)} .
\]
This is permissible since \(2D(m+u)-(10+u)(m+2u)=(m-10)u\ge0\) when \(m\ge10\). In all the tests below we use an auxiliary function with derivative \(\theta'=\lambda u/[(1+u)D]\), \(\lambda\ge0,\ \theta(0)=0\). It gives
\[
 -D\theta''=\lambda J,\qquad J=\frac{u^2-5}{(1+u)^2D}.
\]
As in Section~\ref{deficit}, first lower the linear parameters in \eqref{weakDelta} and choose \(H\) from the functions \(P_e,Q_e\) of Section~\ref{bonus}. Only then apply \eqref{test}. All the bounds below on \(\mathcal Z_e\) apply after this step.

\paragraph{Three bounds for repeated words.}
The elementary inequality
\begin{equation}\label{tangent}
 \frac{L^2}{x}\ge 2tL-t^2x\qquad(x>0)
\end{equation}
replaces several distinct denominators by a common one. Define
\begin{align}
 X_1&=\frac{D}{S}\left[\tfrac{15}4(m+3+17u)+\tfrac83mu+24u^2\right],\notag\\
 X_e&=\frac{D}{S}\left[5e^2(m+1)+125u+3e^2mu+25eu^2\right]+\frac{A_e}{S},
       \quad e=2,3,\label{Xe}\\
 A_2&=75u+110u^2,\qquad A_3=500u+300u^2.\notag
\end{align}
Then \(X_e\le\mathcal Z_e(m-1\mid1)\) for \(m\ge5e\). For \(e=1\), use \eqref{tangent} at \(x=m-1+u,m+3u\) with \(t=3/2,4/3\), respectively.

For \(e=2,3\) take \(b'\in\{e,3\}\) and write
\begin{align*}
 \frac{S}{(m+eu)(m+b'u)}
 &=m+\frac{25u}{eb'}+
 \frac{mu(\alpha m+\beta u)}{(m+eu)(m+b'u)},\\
 \alpha&=11-e-b'-\frac{25}{eb'},\qquad
 \beta=35-eb'-\frac{25}{e}-\frac{25}{b'}.
\end{align*}
For \((e,b')=(2,2),(2,3),(3,3)\), \(\alpha=3/4,11/6,20/9\), respectively, and \(\beta\ge b'\alpha\). Thus the last fraction is at least \(5\alpha u/D\), using \(m/(m+eu)\ge5/D\). For \(e=2,\ b'=2\), changing the second factor to \(m-z+2u,\ 0\le z<m\), gains at least \(z\) because \(S\ge(m+2u)^3\). For the shifted factor at \(e=3\) we use the separate identity
\begin{align*}
 &9DS-\big[9D(m+1)+25uD+100u\big](m+3u)(m-1+3u)\\
 &\quad=45m+(99m+135)u+(20m^2-182m+297)u^2+(84m-906)u^3\ge0
\end{align*}
for \(m\ge15\). Substituting in \eqref{Z} proves \eqref{Xe} as a lower bound.

\paragraph{Linear parameters.}
For \(U,V_*\) alone we may cap noninitial large sizes at five, moving any excess to the first row by concavity. To lower \(U\) further one can shrink a four or five to a three, again moving the rest to the first row. With current first size \(s\), the decreases are \(2s-14\) and \(4s-36\), respectively. If \(m-s\ge4\) then \(V_*\ge(s-5)(m-s)\ge4(m-9)\) by expanding \((s-9)(m-s-4)\ge0\). Rank counts always use the original rows.

\subsubsection{No two-point row}
Here \(h\ge2\). We first handle two singletons with every noninitial large size equal to three.

\paragraph{Test \(\mathsf T\).}
For \(h=2,3\) the minimum \(m\) is \(14,17\), respectively, and \(U=20-5m,-4m-4\), both at least \(-4m-5\). Split the first row from the rest, then split the threes from the ones. The box bounds are four and one. For \(h=2\) there are \(m-9\) outer ranks. For \(h=3\), there are \(m-12\) and
\[
 \mathcal Z_1(m-8\mid3,3,1,1)\ge\tfrac43\mathcal Z_1(m-5\mid3,1,1).
\]
In \eqref{Z} the first term in brackets grows by a factor at least \(8/5\), and the new summand for \(j=3\) is at least one third of the old sum. Now \(4(m-12)/3\ge m-31/3\) for \(m\ge17\). In the inner split, two ranks remain with multiplicity \(h-1\). Use \(\mathcal Z_2(6\mid1,1)\ge \mathcal Z_1(3\mid1,1)\) since \(8+2u\le2(5+u)\), \(8+3u\le2(5+3u)\), and \(6+2u=2(3+u)\).

In the outer term \(\mathcal Z_1(m-5\mid3,1,1)\) apply \eqref{tangent} with \(t=2,4/3,2/3\) for denominators \(m-5+u,m+3u,m+9u\). In the inner term use
\(\mathcal Z_1(3\mid1,1)=10/(3+u)+6u/(5+3u)\ge2+6/D\).
The resulting lower bound on the left side of \eqref{test} is
\begin{align}
 \mathsf T={}&B_0(-4m-5,4(m-9);2,0)+4+\frac{12}{D}\notag\\
 &+\left(m-\frac{31}3\right)\frac{D}{S}
   \left(500+400u+\frac{40}3mu+72u^2\right).\label{caseT}
\end{align}

\paragraph{Tests \(\mathsf R\) and \(\mathsf L\).}
For the remaining cases divide by \(k\). Take \(\mathsf R\) for \(a\le4\), \(\mathsf L\) for \(a=5\). Our lower bounds are
\begin{align}
 \mathsf R={}& B_1(-(3m+12)/2,m-3;1,0)+\tfrac52 X_2+(m-9)X_1
                   +\frac{60}{D^2}+4J,\label{caseR}\\
 \mathsf L={}& B_1(-m-21,2(m-9);1,0)+2X_3+X_2+(m-13)X_1
                   +\frac{50}{D^2}+7J.\label{caseL}
\end{align}
The minimum sizes are 13 and 18. For \(k=1\), reducing the other large sizes to three gives \(U\ge14-2m,-m-4,-40\) for \(h=2,3,4\), respectively. In the last case \(m\ge19\). For \(k=2\) the table gives \(U\) after capping at five. The suffix lists only the large sizes after the first.
\begin{center}\small
\begin{tabular}{@{}crrcrrrrr@{}}
\toprule
 &\multicolumn{2}{c}{\(\mathsf R\)}&&\multicolumn{5}{c}{\(\mathsf L\)}\\
\cmidrule{2-3}\cmidrule{5-9}
Suffix &4&5&&43&44&53&54&55\\
\(\min m\)&15&16&&18&19&19&20&21\\
\(U\)&\(-3m-6\)&\(-m-44\)&&\(-2m-36\)&\(-70\)&\(-80\)&\(2m-116\)&\(4m-164\)\\
\bottomrule
\end{tabular}
\end{center}
These bounds give the stated \(U/k\) in both tests. In particular \((9,5,1,1)\) attains \(U/k=-30\) at \(m=16\). For \(V_*/k\) use \(4(m-9)/k\), noting \(m\ge15\) when \(k=2\) in \(\mathsf R\).

Split the large rows from the ones. Deleting the first rank leaves \(m-a\) occurrences. At \((m-k\mid1^{[k]})\) we have
\[
 2P_1\le P_2\le4P_1.
\]
The lower bound is convexity. For the upper bound, \(\Gamma_w''\) decreases on the positive half-line, so \(\Gamma_w(z)/z^2=\int_0^1(1-v)\Gamma_w''(vz)\,\dd v\) decreases there.

In \(\mathsf R\), if \(k=1,h=2\), the second and third ranks have multiplicity two. This gives \(2P_2+(m-7)P_1\). Otherwise we have either two ranks of multiplicity three, or three ranks of multiplicity two. Since \(2P_3\ge3P_2\), we get \(3P_2+(m-10)P_1\). Both expressions dominate
\[
 \tfrac52P_2+(m-9)P_1 .
\]
In \(\mathsf L\) with \(k=2\) the next three ranks have multiplicities at least \(3,3,2\). For \(k=1\) use \(2P_4\ge2P_3+P_2\) from convexity on the two ranks of multiplicity four. Thus we may take \(2P_3+P_2+(m-13)P_1\). After differentiating, \(\mathcal Z_e(m-k\mid1^{[k]})/k\ge\mathcal Z_e(m-1\mid1)\ge X_e\) for \(e\le3\).

\paragraph{Keeping the quadratic contribution.}
Let \(\rho\) count all other active axes. There are \(m-a\) selected occurrences outside the origin. In Lemma~\ref{extra}, \(\sum_i K_i^2\ge(m-a)^2/\rho\). As \(n=m-k\le m-1\), the \(Q\) contribution to \(H/k\), divided by \(u^2\), is at least
\begin{align}
 &\frac{(m-a)^2}{2\rho(1+u)}
     \left[\frac{5}{m(m-1)}+\frac{u}{m(m+u)}\right]\notag\\
 &\quad=\frac{(m-a)^2}{2\rho(m-1)}
     \left[\frac{4}{m(1+u)}+\frac1{m+u}\right]
 \ge\frac{2}{\rho D}\left(\frac{m-a}{m-1}\right)^2
                   \left(1+\sqrt{\frac{m-5}{m}}\right)^2.\label{rankQ}
\end{align}
The last step is Cauchy--Schwarz with weights \(m-5,4\).

In \(\mathsf R\) the current axis has an isolated symbol and width \(a<5\). By the choice in Section~\ref{geometry}, every other active axis has width five. At least two words are mixed, and at least three when \(a=4\), by the row sizes. Hence \(4\rho\le m-5\), strengthened to \(m-7\) for \(a=4\). For \(\rho\le2,\rho=3,\rho=4\) the size lower bounds \(13,17,21\), respectively, with \(a\le4\) give a bound at least \(6/(5D)\) in \eqref{rankQ}. One may use \(7/4,7/4,11/6\), respectively, to lower bound the last parenthesis. For \(\rho=5\) we have \(m=25,\ a=3\), and \(1+\sqrt{4/5}>189/100\) suffices.

In \(\mathsf L\) there are at least five mixed words. All other active axes have width five except possibly one. Thus \(4\rho\le m-5-5+3=m-7\). For \(\rho\le3\) use \(m\ge18\), and for \(\rho=4\) use \(m\ge23\). In both cases \(1+\sqrt{(m-5)/m}>11/6\) gives at least \(1/D\). Retain the resulting bounds \(6u^2/(5D)\) and \(u^2/D\) before differentiation. As \(D(u^2/D)''=50/D^2\), they give the terms claimed in \eqref{caseR} and \eqref{caseL}.

\subsubsection{At least one two-point row}
Set \(z=k+2\ell,\ n=m-z,\ K=n-2h=m-2a+k\). Split the large rows from the small ones, then the twos from the ones. The box sizes are at most two and one. The sum of multiplicities outside the first box is \(K\) and the inner rank has multiplicity \(\ell\). Keeping the corresponding \(P\) terms gives a contribution at least
\begin{equation}\label{double}
 K\mathcal Z_1(n\mid2^{[\ell]},1^{[k]})+\mathcal Z_\ell(2\ell\mid1^{[k]})
\end{equation}
to \(DH''\). Here \(\ell\le3\). For the outer function with multiplicity one use
\begin{equation}\label{Y}
 Y(z,v)=\frac{D}{S}\left[\frac{5z}{16}(7m+49z+231u)+3u(zm+(10z-3v)u)\right],
 \quad v=k+4\ell.
\end{equation}
This lower bound follows from \eqref{tangent} with \(t=7/4\) for \(x=m-z+u\), and \(t=1\) for \(x=m+3ju\).

\paragraph{Test \(\mathsf D\) for one singleton.}
Take \(k=1,\ w=5-a\). Then \(m\ge12,\ K\ge m-9\). The cost of each additional two-point row appears in the bounds
\begin{align}
 U&\ge17-3m+(3-m)\ell+(4\ell-1)w,\notag\\
 V_*&\ge m-3+(2m-27)\ell+(4\ell-1)w.\label{linearD}
\end{align}
Indeed, in the pairing argument of Section~\ref{threes} use \(z=1+2\ell\) and \(Z=z(m-12+2w)\). Its two estimates for \(U_H-Z,V_*-Z\) only use the total small mass \(z\). For \(h=1\) both differences are zero. For \(h\ge2\), \(z\le5,\ h=4-\ell-w\). The two brackets multiplying \(h-1\) are at least \(3+6w\) and 5 respectively, using \(s\ge9\). Thus \(U_H,V_*\ge Z+3(h-1)\). Adding \(4(5-m)+3\ell(10-m)\) to the bound on \(U_H\) gives \eqref{linearD}.

Use the lower parameters in \eqref{linearD} with \(w=0\) and retain one two-point remainder. For \(\ell=1\) take
\begin{align}
 \mathsf D={}& B_1(20-4m,3m-30;1,1)+(m-9)Y(3,5)\notag\\
 &+1+\frac{6}{2+u}+\frac{15}{(2+u)D}+\frac74(m-12)J.\label{caseD}
\end{align}
Here \(\mathcal Z_1(2\mid1)\ge1+6/(2+u)\), since clearing the difference gives \(5u+1\) over \((u+1)(u+2)(u+3)\). The \(Q\) contribution to \(H\) for any \(\ell\ge1\) is at least \(3u^2/(4D)\). Indeed the outer part, using just the first term in \(Q_1\), gives at least
\[
 \frac{15(m-9)u^2}{2m(m-3)(2+u)}\ge\frac{u^2}{6D},\qquad 12\le m\le25 .
\]
In the inner part \(Q_\ell(2\ell\mid1)\) increases with \(\ell\), by the factors \(\ell/(2\ell+1)\) and \(\ell/(2\ell+1+u)\). At \(\ell=1\) it equals \(u^2(15+7u)/[12(1+u)(3+u)]\ge7u^2/(12D)\). The sum yields \(75/(2D^2)\ge15/[(2+u)D]\) after differentiation.

For \(\ell>1,\ m\ge15\), first bound the outer term in \eqref{double} relative to the exact \(\mathcal Z_1(m-3\mid2,1)\), before using \eqref{Y} on that baseline. We get the lower bound \(\mathsf D+(\ell-1)\mathsf E\), where
\begin{align}
 p_6&=\frac D{m+u}\left(\frac{10}{m-6+u}+\frac{6u}{m+6u}\right),\notag\\
 \mathsf E&=(3-m)b+(2m-27)c+(m-9)p_6+\tfrac12.\label{caseE}
\end{align}
For the outer term in \eqref{double}, set \(x=m+u\). Its gain per extra two-point row in \(\mathcal Z_1\) is at least \(p_6\), since
\[
 \frac{z/(x-z)-3/(x-3)}{\ell-1}=\frac{2x}{(x-z)(x-3)}\ge\frac{2}{x-6}
\]
for \(z\ge5,\ x\ge14\). For the inner term,
\[
 \mathcal Z_\ell(2\ell\mid1)-\mathcal Z_1(2\mid1)\ge(\ell-1)/2,\qquad \ell=2,3 .
\]
For verification multiply the difference minus \((\ell-1)/2\) by
\(2(u+2)(u+3)(3+3u)(2\ell+1+\ell u)(2\ell+1+3u)\).
The coefficient vectors in ascending order are
\[
 (300,735,1149,759,207,18),\qquad (336,594,1944,1824,576,54).
\]
The only smaller case with \(\ell>1\) is \((9,2,2,1)\), \(m=14\). Relative to \(\mathsf D\), use changes \((-6,4)\) in the two linear parameters before differentiation, permissible by \eqref{linearD} with \(w=1\). The resulting increment is at least \(-6b+4c+5p=g_*>0\) by \eqref{noone}, since \(p_6\ge p\).

\paragraph{Positivity of the increment.}
For \(m\ge17\) put \(\alpha=(2m-27)/(2m-26)\) and use \(f>0\) from \eqref{noone}. The terms containing \(c\) cancel. Since \(b\le5/m,\ p_6\ge p\ge50/[m(m-2)]\),
\begin{align*}
 \mathsf E-\alpha f
 &\ge\frac12-\frac{3(m-10)}{2(m-13)}b+\frac{3(m-12)}{2(m-13)}p\\
 &\ge\frac{x^3+21x^2+203x+195}{2m(m-13)(m-2)},\qquad x=m-17 .
\end{align*}
For the bound on \(p\) use \(D/(m+u)\ge5/m\) and \(6/(m+6u)\ge10/[(m-2)(m-2+u)]\). The bound on \(b\) follows from \(b=1/5+m(25-m)/(5L^2)\).

For \(15\le m\le16\), use \(b\le D/L\), which follows from \(DL-(5m+2mu+5u^2)=(25-m)u\). Then
\[
 \frac{\mathsf E}{(m-9)b}\ge
 -\frac74+\frac{16+5u}{16+u}\left(\frac{10}{10+u}+\frac{6u}{16+6u}\right)
 +\frac{2-u^2/2}{(1+u)^2}.
\]
Indeed \((3-m+m/10)/(m-9)\ge-7/4\). For \(c/b\) use \(2\le4(2m-27)/(m-9)\le20/7\) and \((25-m)/(5m+2mu+5u^2)\le2/15\). Multiplying the right side by \(4(16+u)(10+u)(8+3u)(1+u)^2\) gives
\[
 6400-1552u-3674u^2+891u^3+696u^4+33u^5 .
\]
On \([0,1]\) the first three terms already have positive sum. In powers of \(u-1\) the coefficients are \(2794,-3278,3505,4005,861,33\). The quadratic part has negative discriminant. This proves \(\mathsf E>0\).

\paragraph{Test \(\mathsf H\) for two singletons and one two-point row.}
Here \(m\ge13,\ h=1,2\). Section~\ref{geometry} will allow us to assume \(m\le18\) when \(h=1\). Reducing noninitial large sizes to three gives \(U\ge34-7m,16-6m\), respectively. Hence \(U\ge16-6m\) in both cases, and \(V_*\ge4(m-9)\).

Write \(Z_e=\mathcal Z_e(m-4\mid2,1,1)\). For \(h=2\) there are \(m-8\) outer occurrences and rank three occurs twice. For \(h=1\) there are \(m-6\) occurrences, and \(Z_2\le4Z_1\) by \eqref{Z}. Both give \((m-10)Z_1+Z_2\). The two-point comparison used in \eqref{Xe}, dropping the remainder, applies also to \((e,b')=(2,6)\) since \(\alpha=11/12,\ \beta=19/3\). With \(z=4\) for the shifted factor we obtain
\[
 Z_2\ge Y_*=\frac{D}{S}\left[80(m+4)+500u+48mu+150u^2\right].
\]
The inner term \(\mathcal Z_1(2\mid1,1)\) is at least \(2+8/(2+u)\), by clearing denominators. For the \(Q\) terms the sum of squares of outer multiplicities is at least \(m-6\), by the same rank counts. Hence a lower bound on their combined contribution to \(H\) is
\[
 \frac{10(m-6)u^2}{m(m-4)(2+u)}
 +u^2\left(\frac{13}{24(1+u)}+\frac{1}{3(4+u)}\right)
 \ge\left(\frac{13}{40}+\frac78\right)\frac{u^2}{D}.
\]
This gives
\begin{align}
 \mathsf H={}&B_1(16-6m,4(m-9);2,1)+(m-10)Y(4,6)+Y_*\notag\\
 &+2+\frac8{2+u}+\frac{60}{D^2}+\frac52(m-13)J.\label{caseH}
\end{align}

\paragraph{Test \(\mathsf W\) for two singletons and two two-point rows.}
Now \(h=1,\ m\ge15\). The linear parameters are exact. We have \(\mathcal Z_2(4\mid1,1)\ge4+8/(2+u)\) and \(Q_2(4\mid1,1)\ge5u^2/[6(1+u)]\ge3u^2/(4D)\). Thus take
\begin{align}
 \mathsf W={}&B_1(34-8m,6(m-11);2,2)+(m-8)Y(6,10)\notag\\
 &+4+\frac8{2+u}+\frac{15}{(2+u)D}+\frac74(m-15)J.\label{caseW}
\end{align}
\subsection{Choosing the slicing axis}\label{geometry}
A mixed word uses at least two nonzero symbols. A mixed axis occurs in a mixed word. Its width is the number of symbols present. Call a nonzero symbol \emph{isolated} on its axis if the only word containing it has all other coordinates zero. The corresponding word is a leaf. The isolated symbols are precisely the singleton rows. An axis is called partial here if it has both an isolated symbol and an unused symbol.

\begin{lemma}[Redistributing isolated symbols]\label{transfer}
If two axes are partial, moving some leaves between them strictly decreases \(F\), preserving the size, the down-set property and all mixed words. After finitely many moves at most one axis is partial.
\end{lemma}
\begin{proof}
Fix any values of the other output coordinates. The unnormalized input weights on the two axes are \(t_{ij}\), obtained by summing the likelihoods of these outputs over words with pair \(i,j\). All movable leaves have the same weight, normalized to one. Denote the sum by \(M_0\) and the row and column sums by \(r_i,c_j\). Both \(M_0\) and the law of the other outputs are unchanged by moving leaves. The conditional probabilities of the observed pair are
\[
 \frac{M_0+u(r_i+c_j)+u^2t_{ij}}{M_0D^2}.
\]
Thus minimizing conditional entropy means maximizing the sum of \(\ph(v)=v\ln v\) over these numerators.

Set aside the isolated and unused symbols, \(a_1,a_2\) slots on the two axes. Put \(x\) leaves on the first axis and \(y=\kappa-x\) on the second for fixed total \(\kappa\). The sum just described has a real extension to the interval \(0\le x\le a_1,\ 0\le\kappa-x\le a_2\). Outside the reserved slots, entries \(t_{ij}\) are fixed and only \(r_0,c_0\) vary, with slopes \(-1,+1\). Thus these terms are convex. A reserved slot paired with a nonzero, unreserved letter contributes an affine sum after counting occupied slots.

The reserved slots on the first axis paired with zero on the second contribute
\[
 x\ph(v+u(1+u))+(a_1-x)\ph(v),\qquad v=M_0+uc_0 .
\]
As \(v'=u\), the second derivative is at least \(2u\ln(1+u(1+u)/v)\ge2u\ln(1+u/M_0)\). The same holds with the roles reversed. The block where both slots are reserved is an affine expression plus
\[
 xy[\ph(M_0+2u)-2\ph(M_0+u)+\ph(M_0)] .
\]
The bracket is \(\int_0^u\ln(1+u/(M_0+t))\,\dd t\le u\ln(1+u/M_0)\). As \((xy)''=-2\), the total sum is strictly convex.

The weights of the conditioning events are fixed, so the averaged sum with its positive normalizing factors is strictly convex as well. The original allocation is interior. One of the two integer endpoints strictly improves the objective. This reduces \(F\) since output entropy given the input is constant. Fill slots in increasing order, after the symbols used in mixed words, to keep a down-set. At least one partial axis ceases to be partial and no new one is created.
\end{proof}

\subsubsection{Which cuts remain?}\label{binarycore}
Apply Lemma~\ref{transfer}. Let \(H_0\ge2\) count the mixed axes, and let \(T\) count all leaves on unmixed axes. Every mixed axis can be assumed to have \(s\ge6\), since otherwise Section~\ref{square} applies. If a regular cut with no singleton exists, use Section~\ref{threes}. Thus every mixed axis has width at least three, since width two on a mixed axis would give such a cut. Its zero row contains the origin and all single-axis words on the other axes.

\begin{itemize}
\item If \(H_0=2\) and \(T\le3\), then \(T\ge1\) because \(s\ge6\). An unmixed axis is partial. A nonfull mixed axis has no isolated symbol, so its width is at least four, since width three would give a regular cut. The mixed part has \(b_0=m-T\ge10\) words. Indeed two full axes give the origin, eight single-axis words and a mixed word. If one width is four, it supplies at least three distinct mixed words, besides at least six single-axis words and the origin. Use Section~\ref{arm}.

\item If \(H_0=2\) and \(T\ge4\), at most one mixed axis is nonfull. Otherwise one of the two has no isolated symbol and \(s\ge3+T\ge7\), giving a regular cut of width at most four. A minimum-width axis therefore has \(s\ge5+T\ge9\).

\item If \(H_0\ge3\) and at most one mixed axis is nonfull, a minimum-width mixed axis has \(s\ge1+4+4=9\). If instead at least two are nonfull, one has no isolated symbol. It must have width four and \(s=6\), or it gives a regular cut. The other mixed axes contribute at most five single-axis words. Hence there are exactly two others. They cannot both have width three, as one would have no isolated symbol. Thus their widths are three and four. The width-three axis is partial, so both width-four axes have no isolated symbol. Both must have \(s=6\). Their zero rows are exhausted by the origin and single-axis words, so every mixed word contains both width-four axes. This is impossible because the third mixed axis is in a mixed word supported on just two axes, by downward closure.
\end{itemize}

In the minimum-width cases use Section~\ref{regular} for one or two singleton rows, subject to the next paragraph. Its axis-count bound now follows. If the chosen mixed axis is partial, all other mixed axes are full by the cases above and all unmixed active axes are full by Lemma~\ref{transfer}. When the chosen width is five, at most one other active axis can be nonfull.

\paragraph{Avoiding a specific four-row cut.}
Suppose the chosen axis \(i\) has rows \((s,2,1,1)\) with \(m\ge19\). There is just one mixed word containing \(i\), supported on \(\{i,j\}\). All other active axes are full. If another mixed axis has first size at least nine and at most two singletons, use that axis instead. It has width five, so cannot be the same exceptional type. A cut with no singletons is already covered.

Otherwise every mixed axis except possibly \(i,j\) has three singleton rows, since its zero row contains the origin, three single-axis words on \(i\), four on \(j\), and the mixed word supported on \(\{i,j\}\). We claim \(j\) also has three singleton rows. This is immediate for \(H_0=2\). For \(H_0\ge3\) the claim follows unless its zero row has size below nine. Then \(H_0=3,\ T=0\), and besides the single mixed word on \(\{i,j\}\) at most four mixed words are possible, pairing \(j\) with the third axis. Hence \(m\le1+3+4+4+5=17\), a contradiction.

All mixed words are therefore binary in this exceptional case. Their number \(g_0\) is at most five. Indeed, \(m\ge4H_0+g_0,\ g_0\ge\lceil H_0/2\rceil\), so \(H_0\le5\) and \(g_0\le5\) when \(H_0=5\). For \(H_0\le4\), besides the unique word containing \(i\), at most four subsets of size at least two occur on the other three axes. Apply Lemma~\ref{corner} below with \(H=1,\ S=0\) on \(i,j\). We have \(c=1,\ p\le2+g_0-1\le6,\ o=5\), which satisfy \eqref{rare} for \(m\ge19\).

If a minimum-width cut instead has three singleton rows, all mixed axes have width five and \(s\ge9\). If none of the preceding cases applies, their rows all have the form \((s,j,1,1,1)\), \(j\ge2\). Thus the mixed words are binary. We finish this case in Section~\ref{binaryfamily}.

\subsubsection{Two mixed axes and a short additional axis}\label{arm}
Here \(1\le T\le3,\ b_0=m-T\ge10\). All \(T\) leaves on unmixed axes lie on one axis by Lemma~\ref{transfer}. Cut there and divide by \(T\). The rows are \(b_0,1^{[T]}\), so
\[
 U/T=b_0-5-4(m-5),\qquad V_*/T=b_0-5 .
\]
We may replace \(b_0\) by \(m-3\) in these linear parameters. For each of the \(w_0=b_0-1\) nonzero words in the large row select one nonzero symbol. There are at most eight choices of axis and symbol. Collect equal choices and pad with zeros to eight entries. Keep any \(w=\max(9,m-4)\le w_0\) occurrences on the positive side of Lemma~\ref{extra}. Among eight integer counts with sum \(w\), convexity minimizes the sum of the \(P_e\)'s when the counts differ by at most one, by successively balancing any two that differ by at least two. Thus the numbers of entries of each multiplicity are
\[
 (a_1,a_2,a_3)=
 \begin{cases}
 (7,1,0), & m=11,12,\\
 (20-m,m-12,0), &13\le m\le20,\\
 (0,28-m,m-20), &20\le m\le25 .
 \end{cases}
\]
Before differentiation keep \(\sum_e a_e P_e/T\), at \((b_0\mid1^{[T]})\). The result after differentiation is bounded below by \(\sum_e a_e X_e\), since \(\mathcal Z_e(b_0\mid1^{[T]})/T\ge\mathcal Z_e(m-1\mid1)\). When multiplicity three occurs \(m\ge20\), as required by \eqref{Xe}. On the negative side keep all \(w_0\) occurrences. The two possible axes give \(\sum K_i^2\ge w_0^2/2\).

For the \(Q\) term we work \emph{before} differentiation. We claim
\begin{equation}\label{QF}
 \frac{w_0^2Q_1}{2T}=\frac{w_0^2u^2}{4}
 \left[\frac{5}{mb_0(1+u)}+\frac{u}{m(1+u)(m+u)}\right]
 \ge\frac{(3m+59)u^2}{50D}.
\end{equation}
The middle expression increases with \(b_0\) and decreases with \(m\) at fixed \(b_0\). Replace \(m\) by \(v=\max(m,13)\) and \(b_0\) by \(v-3\le b_0\). The bracket becomes
\[
 \frac{\alpha}{1+u}+\frac{\beta}{v+u},\qquad
 \alpha=\frac{4v-2}{v(v-3)(v-1)},\quad \beta=\frac1{v-1}.
\]
Cauchy--Schwarz, with weights \(v-5,4\), gives a lower bound
\[
 \frac{(\sqrt{(v-5)\alpha}+2\sqrt{\beta})^2}{(v-1)D}
 \ge\frac{(7/4+2)^2}{(v-1)^2D},
\]
since \(16(4v-2)(v-5)\ge49v(v-3)\) for \(v\ge13\). Finally
\[
 \frac{225}{32}\left(\frac{v-4}{v-1}\right)^2\ge\frac{3v+59}{25}
 \ge\frac{3m+59}{25} .
\]
The left side is concave on \([13,25]\), so checking 13 and 25 suffices. This proves \eqref{QF}. Taking two derivatives of its lower function and multiplying by \(D\) gives \((3m+59)/D^2\).

\paragraph{Tests \(\mathsf F_0,\mathsf F_1,\mathsf F_2\).}
In the order of the three ranges just given, take \(\lambda=0\) for the first, and \(\lambda=2(m-13)/3\) for the other two. All three lower bounds have the same form
\begin{equation}\label{caseF}
 \mathsf F_i=B_1(12-3m,m-8;1,0)+\frac{3m+59}{D^2}+\sum_{e=1}^3a_e X_e+\lambda J.
\end{equation}

\subsubsection{Removing a rare pair}\label{peel}
When a mixed word occurs very rarely, it can be cheaper to estimate the cost of detecting that word directly. We will separate the joint occurrence of two specified letters. The following argument also applies without nesting. On each of two coordinates mark one letter by \(H\), another by \(S\), and the remaining three by \(O\). Count pairs of different kinds in either order.

\begin{lemma}\label{corner}
Assume the cell bound of Proposition~\ref{cell} for all smaller sizes. On the two coordinates suppose there are \(c\ge1\) words of type \(HH\), \(p\) of type \(HS\), \(o\) of type \(OS\) and all the others have type \(SS\). If
\begin{equation}\label{rare}
 8\le M=m/c\le25,\qquad 3p\le m-c,\qquad 3(p+o)\le2(m-c),
\end{equation}
then
\begin{equation}\label{peelgap}
 F(A)-G(m)\ge c r^2/10 .
\end{equation}
\end{lemma}
\begin{proof}
Let \(n=M-1\) and let \(B\) indicate \(HH\). The chain rule, using only the two selected outputs \(Z\) to detect \(B\), gives
\[
 F(A)\ge G(c)+G(m-c)+Dm I(B;Z).
\]
Extend \(G\) by its formulas to real sizes between 1 and 25. As \(c\le3\), we have
\begin{equation}\label{dilution}
 G(m)-G(m-c)-G(c)\le c[G(M)-G(n)].
\end{equation}
Indeed \(G(cx)/c-G(x)=x[g(5/(cx))-g(5/x)]\) for \(n\le x\le M\). The difference in brackets has integrand
\(
 \ln[(1+5v/x)/(1+5v/(cx))]
\)
in \eqref{g}. It decreases weakly with \(x\ge5\) and is at most \(\ln[(1+v)/(1+v/c)]\). Thus the derivative of the product is at most \(g(1/c)=G(c)/c\). Integrate over this interval of length one.

\paragraph{One comparison experiment.}
Combine the observations into five classes as in the table. Replace the conditional input given \(B=0\) by a law giving mass \(1/3\) each to \(HS,OS,SS\), uniform within each type. Given \(B=1\), leave the input at \(HH\). Let \(I_*\) denote the information about \(B\) in the five classes under this experiment. The conditional probabilities for each output class under \(B=1,0\), respectively, are \(kP/D^2,kQ/D^2\). Here \(k\) is the size of that class. The last row gives the total on its seven outputs, which need not have equal masses.
\begin{center}\small
\begin{tabular}{@{}lcccc@{}}
\toprule
 & \(k\)& \(P\)& \(Q\)& \(v\)\\
\midrule
\(HH\)&1& \((1+u)^2\)& \(1+u/3\)&\(v_1\)\\
\(HS\)&2& \(1+u\)& \((1+u/2)(1+u/3)\)&\(v_2\)\\
\(HO\)&6& \(1+u\)& \(1+2u/9\)&\(v_3\)\\
\(OO\)&9& \(1\)& \(1+u/9\)&\(v_4\)\\
\(SS,OS\)&7& \(1\)& \((1+2u/3)(1+u/7)\)&\(v_5\)\\
\bottomrule
\end{tabular}
\end{center}

We claim \(I(B;Z)\ge I_*\). First apply data processing to pass to the five classes. With the first conditional law fixed, the information is convex in the second. Its derivative with respect to a class probability of the second law, up to a common additive constant, is \(-n v/M\), where \(v=\ln(1+P/(nQ))\) at the comparison law. The tangent inequality therefore suffices if the actual expectation of \(v\) given \(B=0\) is at most the comparison expectation.

Assign this score to each of the 25 individual outputs. Direct comparison gives
\[
 v_1\ge v_3\ge\max(v_2,v_4)\ge\min(v_2,v_4)\ge v_5 .
\]
The row sums for rows \(H,O,S\) are \(v_1+v_2+3v_3,\ v_3+3v_4+v_5,\ v_2+4v_5\), in decreasing order. Given an input pair, the mean score multiplied by \(D^2\) equals the sum of the entire array, plus \(u\) times the two corresponding row sums, plus \(u^2\) times the score at that input. Consequently the mean scores at \(HS,OS,SS\) are in decreasing order. The last two conditions of \eqref{rare} prove the claim.

\paragraph{A scalar bound.}
Write \(L_0=M+5u\), \(x=2(25-M)u/(3DL_0)\) and \(\Phi=D^2 M I_*-D[G(M)-G(n)]\). Direct substitution, using \(\sum kP\ln P=2D(1+u)\ln(1+u)\), gives
\begin{align*}
 \Phi={}&D^2[M\ln M-n\ln n+\ln(D/5)]+E(M)-E(n)\\
 &+\sum k\,[nQ\ln(nQ)-(nQ+P)\ln(nQ+P)],\\
 E(t)={}&tD(t/5+u)\ln(1+5u/t).
\end{align*}
Here and below, sums are over the five rows of the table. For \(z=a+bu+du^2\), let \(J(z)=(b^2-4ad)/z\). Then \((z\ln z)''=2d\ln z+6d+J(z)\). Write \(Q=1+\alpha u+\beta u^2\) in each row. For \(HH\), \(nQ+P=DL_0(1-x)/5\), so \(0\le x<1\). Collecting logarithms yields
\begin{align}
 \Phi''={}&-1+\frac{25uD}{L_0(L_0-1)}+\sum k[nJ(Q)-J(nQ+P)]\notag\\
 &-2\ln(1-x)+2n\left[\ln\frac{L_0}{L_0-1}
                  -\sum k\beta\ln\left(1+\frac{P}{nQ}\right)\right].\label{peelcurv}
\end{align}
For example, the two \(E\) terms contribute the rational difference \(M(25-M)/L_0-n(25-n)/(L_0-1)\) on the first line. The second line is at least \(2x+2n/L_0-\sum 2k\beta P/Q\).

The next table gives a lower bound \(R_i\) on \(nJ(Q)-J(nQ+P)-2\beta P/Q\) in each row. Put \(T=nQ+P\).
\begin{center}\small
\begin{tabular}{@{}cll@{}}
\toprule
 \(i\)&\(nJ(Q)-J(T)\)& \(R_i\)\\
\midrule
1&\(\dfrac{nD^2}{3(u+3)T}\)&\(\dfrac{5nD(1+x)}{3(u+3)L_0}\)\\[2mm]
2&\(\dfrac{-M+nP/(36Q)}{T}\)&\(-\dfrac{1}{1+5u/6+7u^2/48}-\dfrac{P}{3Q}\)\\[2mm]
3&\(-\dfrac{\alpha}{Q}-\dfrac{(1-\alpha)(n\alpha+1)}{QT}\)&
\(-\dfrac{\alpha}{Q}-\dfrac{(1-\alpha)[\alpha+(1-\alpha)/M]}{Q^2}\)\\[2mm]
4&\(\dfrac{n\alpha^2}{QT}\)&\(\dfrac{n\alpha^2}{MQ^2}\)\\[2mm]
5&\(\dfrac{n[4\beta+(11/21)^2/Q]}{T}\)&
\(\dfrac{n[4\beta+(11/21)^2/Q]}{MQ}-\dfrac{2\beta}{Q}\)\\[1mm]
\bottomrule
\end{tabular}
\end{center}
For row 1 use \(1/(1-x)\ge1+x\). For row 2 use \(n/M\ge7/8\) in \(T/M\). In row 3 we have \(T\ge MQ\), and in rows 4 and 5 we have \(T\le MQ\).

It remains to prove \(R(M,u)>0\), where
\begin{align}
 R(M,u)={}&-1+\frac{25uD}{L_0(L_0-1)}+2x+\frac{2n}{L_0}
 +R_1+2R_2+6R_3+9R_4+7R_5-\frac1{5D}.\label{rem}
\end{align}
We first reduce the full range of \(M\) to the left endpoint. Write \(z=M+5u,\ Z=8+5u,\ C_0=(2u+3)(u+7)\). In \eqref{rem} the part depending on \(M\), up to an additive function of \(u\), is
\begin{align*}
 &\frac{25uD}{z(z-1)}-\frac{G_1}{z}-\frac{G_2}{z^2}-\frac{B_*}{M},\\
 &G_1=\frac{5u^2+238u+129}{9(u+3)},\qquad G_2=\frac{50uD(5u+1)}{9(u+3)},\\
 &B_*=\frac{294}{(2u+9)^2}+\frac9{(u+9)^2}+\frac{56}{C_0}+\frac{847}{C_0^2}
 \ge\frac{64}{(u+3)^2}.
\end{align*}
For the last inequality omit \(9/(u+9)^2\). After clearing with \((2u+9)^2C_0^2(u+3)^2\), the difference has coefficients
\[
 (355509,282366,210951,182244,69810,10952,600).
\]
For \(M>8\), subtract the value at eight. Using \(z/(z-1)\le Z/(Z-1)\) gives
\begin{align*}
 \frac{Mz^2 Z}{M-8}[R(M,u)-R(8,u)]\ge{}&
 MzG_1+MG_2(1+z/Z)+\frac{8z^2 Z}{(u+3)^2}\\
 &-25uDM\left(\frac{z}{Z-1}+\frac{Z^2}{(Z-1)^2}\right).
\end{align*}
Indeed the subtracted factor before the bound is \(z/(Z-1)+zZ/[(z-1)(Z-1)]\). Multiply the right side by \(9(u+3)^2 Z(Z-1)^2\). Its three rows in increasing powers of \(M-8\) have the following coefficients in increasing powers of \(u\).
\begin{center}\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}crrrrrrrr@{}}
\toprule
 &0&1&2&3&4&5&6&7\\
\midrule
0&24159744&30870144&1188664&\(-3958160\)&9355200&7925000&1775000&75000\\
1&6039936&9591096&4261511&395230&357375&341875&91250&9375\\
2&377496&716541&602316&347500&135450&24375&1250&0\\
\bottomrule
\end{tabular}
\end{center}
The only negative entry is absorbed by its neighbors since \(3958160^2<4\cdot1188664\cdot9355200\). Hence \(R(M,u)\ge R(8,u)\).

At \(M=8\), use \(48+40u+7u^2=(u+4)(7u+12)\). Multiplying \(R(8,u)\) by
\[
 360 Z^2(Z-1)(u+2)(u+3)(u+4)D
 (u+7)^2(u+9)^2(2u+3)^2(2u+9)^2(7u+12)
\]
gives the following positive coefficients in ascending order, read across the rows.
\begin{center}\footnotesize
\begin{tabular}{@{}rrrr@{}}
287330551990272&1435577001175296&3093617666147904&3764555925175440\\
2839816589490180&1374290895472074&435804584321862&103102773507558\\
29409672305270&11544468856770&3699061338894&779970383502\\
104167108458&8494843920&384970600&7392000
\end{tabular}
\end{center}
Thus \(\Phi''\ge1/(5D)\). Since \(\Phi(0)=\Phi'(0)=0\), integration twice gives \(\Phi\ge u^2/(10D)\), using \(5+v\le D\) for \(v\le u\). Combining with \eqref{dilution}, the excess in the cell cost is at least \(c\Phi/D\ge c r^2/10\).
\end{proof}

\subsubsection{Finding the pair in the remaining cells}\label{binaryfamily}
Let \(H_0\) still denote the number of mixed axes. Each mixed word corresponds to the set of its nonzero positions. Call sets of size two edges and sets of size three triples. This family of \(g_0\) sets contains all subsets of its members of size at least two. Every mixed axis lies on an edge, and
\[
 m\ge1+4H_0+g_0,\qquad g_0\ge\lceil H_0/2\rceil,\qquad 2\le H_0\le5 .
\]
For an edge \(\{i,j\}\) use \(H=1,\ S=0\) in Lemma~\ref{corner}. Let \(d_i\) be the number of mixed words containing \(i\). Then \(c\) counts the mixed words containing the edge, \(p=2+d_i+d_j-2c\) and \(o=6\). We verify \eqref{rare}.

\begin{itemize}
\item For two axes the edge is unique. We have \(c=1,p=2,m\ge14\), since \(s\ge9\).
\item For three axes there are two edges, three edges, or three edges and the triple. The respective values \((c,p)\) are \((1,3),(1,4),(2,4)\), and \(m\ge15,16,17\), respectively.
\item For four axes at most eight mixed words fit. A set of size four forces eleven words. Three triples force all six edges and thus at least nine words. With no triple choose any edge, giving \(c=1,p\le6,m\ge19\). With one triple choose an edge in it, giving \(c=2,p\le6,m\ge22\), since the fourth axis must be incident to an edge. With two triples choose an edge in exactly one of them. Its endpoints have \(d_i,d_j\) at most four and five in some order. Thus \(c=2,p\le7,m\ge24\).
\item For five axes at most four mixed words fit. One triple and its edges would leave two axes uncovered. Hence \(c=1\) and the sum of endpoint degrees on any edge is at most five, since only the selected edge is counted twice. Here \(m\ge24\).
\end{itemize}
This proves the claim and completes the choice of a cut or a pair.
\subsection{Sign checks of degree at most four in cell size}\label{algebra}
This section proves positivity of the bounds in Sections~\ref{regular} and~\ref{arm}. We give the full arithmetic, so a reader can check the proof by polynomial multiplication and short runs of Horner's rule. The number of variables and the degrees do not depend on the dimension of the source.

Let \(V\) denote one of \eqref{caseT}, \eqref{caseR}, \eqref{caseL}, \eqref{caseD}, \eqref{caseW}, \eqref{caseH} and the three cases of \eqref{caseF}. In this subsection only, \(Q\) denotes the positive denominator
\begin{equation}\label{denhand}
 Q=C_* S(1+u)^2 D^v(2+u)^y,\qquad S=(m+5u)^2(m+u).
\end{equation}
For \(m\in[A,B]\) set \(x=m-A,\ b_*=B-A\). The coefficient of \(u^j\) in \(QV\) is \(\sum_{i=0}^4 c_i x^i\), where the tables below give the row \(c_i\) for each \(j\). Blanks are zero. For \(\mathsf F_0\) only the two integers 11 and 12 occur. Its first and second entries are the values at those two integers, respectively.

\paragraph{Checking the entries.}
For instance the whole contribution of \(X_2\) before its multiplicity factor is
\[
 C_*(1+u)^2D^v(2+u)^y
 \left[D(20(m+1)+125u+12mu+50u^2)+75u+110u^2\right].
\]
The factors \(S\) in the denominators have canceled. For the other terms one may use
\[
 \frac{Q}{L^2}=C_*(m+u)(1+u)^2D^v(2+u)^y.
\]
Thus the entries can be obtained by multiplying successively by affine factors. For example multiplication by \(m+5u\) replaces a coefficient \(a_{ij}\) in \(x,u\) by \(Aa_{ij}+a_{i-1,j}+5a_{i,j-1}\), treating absent indices as zero.

\paragraph{Checking the signs.}
Starting from \(d_4=c_4\), put
\[
 d_i=c_i+b_*\min(0,d_{i+1}),\qquad i=3,2,1,0 .
\]
Each successive tail in Horner's rule is at least \(d_i\) on \([0,b_*]\), by induction. Thus \(d_0>0\) suffices. For \(\mathsf F_0\) use the smaller of the two entries. In the summary table \(d_*\) is the smallest such bound over the rows, and
\[
 E_*=\min_j \frac{[u^j](QV)(B,u)}{[u^j]Q(B,u)}.
\]
All denominator coefficients are positive. The ratio is used only for the stability bound at \(B=25\).
\begin{center}\small
\begin{tabular}{@{}crrrrrrr@{}}
\toprule
Type&\(A\)&\(B\)&\(C_*\)&\(v\)&\(y\)&\(d_*\)&\(\lfloor1000E_*\rfloor\)\\
\midrule
\(\mathsf T\)&14&25&135&1&0&7965&2687\\
\(\mathsf R\)&13&25&4140&2&0&387090&682\\
\(\mathsf L\)&18&25&4140&2&0&517500&1036\\
\(\mathsf D\)&12&25&1840&1&1&36800&643\\
\(\mathsf W\)&15&25&1840&1&1&552000&483\\
\(\mathsf H\)&13&25&1840&2&1&161920&408\\
\(\mathsf F_0\)&11&12&4140&2&0&405720&380\\
\(\mathsf F_1\)&13&20&4140&2&0&343620&69\\
\(\mathsf F_2\)&20&25&345&2&0&55200&469\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{A worked coefficient.}
Consider the fourth power of \(u\) in \(Q\mathsf T\), with \(x=m-14\) and \(Q=135S(1+u)^2D\). In~\eqref{caseT} the first term \(B_0\) is the sum of two linear contributions and the remainder from the two singletons. Call the last summand in~\eqref{caseT}, including its factor \(m-31/3\), \(V_{\rm out}\). The following table gives the coefficients of \(x^i\) in \([u^4](Q\cdot\text{summand})\). The fourth power of \(x\) does not occur.
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Summand&\(i=0\)&\(i=1\)&\(i=2\)&\(i=3\)\\
\midrule
\(-(4m+5)b\)&\(-9906705\)&\(-1555470\)&\(-75870\)&\(-1080\)\\
\(4(m-9)c\)&\(-64800\)&\(-2160\)&2160&0\\
Singleton remainder&979776&287712&27648&864\\
\(4+12/D\)&4039740&355320&5940&0\\
\(V_{\rm out}\)&5371740&1544220&21600&0\\
\midrule
Sum&419751&629622&\(-18522\)&\(-216\)\\
\bottomrule
\end{tabular}
\end{center}
For example the third line uses
\[
 [u^4]\big[864m(m-5)^2u(1+u)D^2\big]=864m(m-5)^2 .
\]
The bottom row is thus the \(j=4\) row for \(\mathsf T\) on the next page. With \(b_*=11\), the recursion gives \(d_3=-216,\ d_2=-20898,\ d_1=399744\), and \(d_0=419751\). This proves positivity of that coefficient on the full interval \(14\le m\le25\), despite the two negative entries. Applying the same recursion to all rows yields the displayed \(d_*\)'s.

At the right endpoint \(B=25\), the smallest \(E_*\) in the applicable tests is \(15703/38410>2/5\), in \(\mathsf H\) at \(j=6\). At any \(u\ge0\) the quotient \((QV)(25,u)/Q(25,u)\) is an average of the coefficient ratios with weights proportional to \(([u^j]Q(25,u))u^j\), so this lower bound is uniform in \(u\).

\newpage
\subsubsection*{Coefficients for the section bounds}
\begin{center}\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}ccrrrrr@{}}
\toprule
Type & \(j\) & \(c_0\)&\(c_1\)&\(c_2\)&\(c_3\)&\(c_4\)\\
\midrule
\(\mathsf T\)&0&30610080&13961160&1379565&44820&\\
&1&8844090&9766425&760905&28080&\\
&2&306720&5714190&338985&19980&\\
&3&2260401&2608572&7983&1944&\\
&4&419751&629622&-18522&-216&\\
&5&22425&91875&-1980&0&\\
&6&7965&7020&0&0&\\
\midrule
\(\mathsf R\)&0&1390760550&394469550&36623475&1128150&\\
&1&482665350&259869525&36223275&1552500&\\
&2&61092600&137208225&29173200&1635300&\\
&3&300726750&28342320&5140830&521280&\\
&4&182109246&3582336&-230133&117558&\\
&5&41929626&1685301&-206313&12348&\\
&6&5703540&588225&-32430&0&\\
&7&387090&68310&0&0&\\
\midrule
\(\mathsf L\)&0&3800390625&1392851250&121483125&3105000&\\
&1&969349950&1214170575&132116025&3788100&\\
&2&81004275&736369725&97265850&3208500&\\
&3&126584460&183961230&28021350&1047060&\\
&4&125421291&29967096&4414677&194148&\\
&5&31411386&4103151&279057&16488&\\
&6&4937985&579945&-17940&0&\\
&7&517500&78660&0&0&\\
\midrule
\(\mathsf D\)&0&181652850&106963800&7632550&-322000&-32200\\
&1&186784035&94926290&2308395&-256680&-16100\\
&2&106519785&34278395&-1749840&278300&6440\\
&3&71664126&26941624&-1639818&193872&3220\\
&4&28202148&18223462&-998974&10116&0\\
&5&3570607&5214318&-270761&-2056&0\\
&6&85905&640895&-34960&0&0\\
&7&36800&46000&0&0&0\\
\bottomrule
\end{tabular}
\end{center}
The first table covers the cases without two-point rows and the base case for one singleton with two-point rows. Positivity of the additional term \(\mathsf E\) was proved separately in Section~\ref{regular}.
\newpage
\subsubsection*{Coefficients for the remaining bounds}
\begin{center}\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}ccrrrrr@{}}
\toprule
Type & \(j\) & \(c_0\)&\(c_1\)&\(c_2\)&\(c_3\)&\(c_4\)\\
\midrule
\(\mathsf W\)&0&1278742500&445395000&32418500&197800&-32200\\
&1&1312500750&380995000&20123850&238740&-16100\\
&2&748239450&99133450&540040&572700&6440\\
&3&514393500&26033480&-4617180&255724&3220\\
&4&250724200&16636260&-3165500&-11508&0\\
&5&62023350&6194480&-672830&-4112&0\\
&6&7437050&866410&-69920&0&0\\
&7&552000&92000&0&0&0\\
\midrule
\(\mathsf H\)&0&2973996600&901719600&38074200&-3597200&-230000\\
&1&3439146300&867532400&9832500&-3022200&-161000\\
&2&1794784760&337074660&-971980&2317480&23000\\
&3&961178580&170261580&-3556440&2450240&32200\\
&4&455152616&106693816&-7044608&579248&4600\\
&5&112434820&39500520&-3195580&49720&0\\
&6&13834024&7775604&-654092&1592&0\\
&7&1652780&948060&-55200&0&0\\
&8&161920&66240&0&0&0\\
\midrule
\(\mathsf F_0\)&0&257775030&421778025&&&\\
&1&339961965&225837000&&&\\
&2&757229115&425110725&&&\\
&3&720552030&433404900&&&\\
&4&287662908&167522859&&&\\
&5&58563033&33712164&&&\\
&6&7648995&5378895&&&\\
&7&467820&405720&&&\\
\midrule
\(\mathsf F_1\)&0&641414340&212450655&5378895&-1283400&-56580\\
&1&106744035&119707410&-48645&-415380&11040\\
&2&44247975&121815705&9125250&680340&26220\\
&3&96819330&54148320&-2427090&-43140&2760\\
&4&30299586&16673361&-2217333&-32172&0\\
&5&6266631&3803946&-476793&-72&0\\
&6&2934915&579255&-48300&0&0\\
&7&343620&45540&0&0&0\\
\midrule
\(\mathsf F_2\)&0&151340000&10036625&-2806575&-238970&-4715\\
&1&68862000&32801450&764980&-8855&920\\
&2&136700500&64995700&4104235&117875&2185\\
&3&29063325&20771175&676805&2845&230\\
&4&2277400&4053370&17470&-2681&0\\
&5&792225&546685&-3605&-6&0\\
&6&385250&31625&-2070&0&0\\
&7&55200&3450&0&0&0\\
\bottomrule
\end{tabular}
\end{center}
The tables contain 313 entries, counting the displayed zeros. For \(\mathsf F_0\) the two columns are values at the two sizes, as specified above. Each lower bound is positive at every required size and every \(u\ge0\). The two-coordinate calculation is given separately in Lemma~\ref{corner}.

This proves strictness in Sections~\ref{regular} and~\ref{geometry} by \eqref{test} or \eqref{peelgap}. Together with Sections~\ref{square}, \ref{stars} and~\ref{threes}, this finishes the induction. Above size five only the square case can give equality. The equality criterion for compression preserves precisely the rectangles described there. This proves Proposition~\ref{cell} for \(q=5\).
\subsection{How much weight can be outside coordinate faces?}\label{stable}
Let \(b_f\) be the probability that the cell of a uniform input is not a coordinate \(d\)-face. In such a face \(d\) coordinates are free and the others are fixed. Different faces need not have the same free coordinates.

\begin{theorem}\label{stab}
Let \(1\le d\le2\), \(k=N-d\ge1\), and suppose the \(5^k\) labels are equiprobable. For a common parameter \(r\in[-1/4,1]\), the deficit in nats satisfies
\[
 k\ct_5(r)-I(f(X);Y)\ \ge\ \frac{b_f}{2500}\,r^2(1-r^2).
\]
For different site parameters, replace the left side by \(\sum_{i\le k} C_{(i)}-I(f(X);Y)\). The same bound holds for any \(r\in[0,1]\) satisfying \(C_{(k+1)}\le\ct_5(r)\le C_{(k)}\).
\end{theorem}
\begin{proof}
First take \(d=2\) and a common \(0<r<1\). Set \(W=r^2(1-r^2)\). For any 25-point cell \(A\) other than a coordinate plane we will prove
\begin{equation}\label{gap}
 J(A)-2\ct_5(r)=\frac{F(A)-G(25)}{25D}\ge\frac{W}{2500},\qquad
 J(A)=I(U_A;Y_A).
\end{equation}
For a down-set it suffices to show \(F(A)-G(25)\ge r^2/10\), since \(D=5/(1-r)\).

\paragraph{A section of maximum size five or less.}
All five rows are the same five-set by nesting. It must contain at least two active axes. Put them first in \eqref{chain} for that set. On the path through zero, which has mass \(1/5\), the first two conditional probabilities \(x,y\) are at most \(4/5\). By \eqref{g} and \(\ln(1+z)\ge z/(1+z)\),
\[
 g(x)+g(y)-g(xy)
 \ge \frac1{25}\int_0^u\frac{v}{(1+v)^2}\,\dd v
 \ge \frac1{25}\int_0^u\frac{v}{(5+v)^2}\,\dd v\ge\frac{r^2}{50}.
\]
Indeed the last integral is \(-\ln(1-r)-r\) before division by 25. The cell is the product of a full axis and that five-set, so its excess in \(F\) is at least \(25r^2/(5\cdot50)\).

\paragraph{The star.}
It suffices to show \(F_*=\Delta_{25}+E_{25}\ge r^2/250\) in Section~\ref{stars}. For \(0\le u\le1/4\), we have \(3u/5\le b_{25}\le1/5,\ z_{25}\le4/25\). The bracket in \eqref{starder} is at least \(1/4-1/[10(1-4/25)]>1/8\). Thus \(F_*\ge\Delta_{25}\ge3u^2/125\). For \(1/4\le u\le1\), the signs of \(F_*''\) already proved and \(F_*'(1)>0.021\) give \(F_*(u)\ge F_*(1/4)\ge3/2000\), and \(r\le1/6\). For \(u\ge1\) the same derivative analysis gives \(F_*(u)\ge\min\{F_*(1),0.032\}>0.020\). The logarithm bounds in Section~\ref{a:logs} justify both evaluations at one.

\paragraph{Mixed axes with \(s\ge6\).}
At \(m=25\), \(L=5D\), and \(V_*\ge(s-5)(25-s)\ge19\) because \(6\le s\le23\). If \(U\ge0\), \eqref{weakDelta} gives
\[
 F(A)-G(25)\ge\Delta\ge
 \frac{4V_*}5\int_0^u\frac{v}{(5+v)^3}\,\dd v=\frac{4V_*}{50}r^2.
\]
If we cannot use this case, take the cut from Section~\ref{geometry}. With no singleton on a regular cut, Section~\ref{threes} proves that the left side of \eqref{test} exceeds \(1/5\) at size 25. Whenever a pair is chosen, including the exceptional four-row case, use \eqref{peelgap}. For the other cases use the right-endpoint bound in Section~\ref{algebra}. The principal tests exceed \(2/5\) there. The increment \(\mathsf E\) is nonnegative and can be dropped. The tests \(\mathsf R,\mathsf L\) were divided by \(k\) singleton rows and \(\mathsf F_2\) by \(T\) leaves. Undoing either division can only increase the lower bound. The transfers preserve the size and lower the cost. A cell affected by a transfer still has an isolated symbol and thus cannot be a plane. Write \(S=D\delta+H-\theta\). Then \(S(0)=S'(0)=0\) and \(DS''\ge1/5\). Integrating,
\[
 F(A)-G(25)\ge\frac{S}{D}\ge
 \frac15\left(\ln\frac{D}{5}-\frac{u}{D}\right)
 =\frac15[-\ln(1-r)-r]\ge\frac{r^2}{10}.
\]
This uses the exact coefficient calculation in Section~\ref{algebra} without further sign tests.

\paragraph{Reversing compression.}
If a nonplane becomes a plane, consider the first step at which this happens. The compressed axis is fixed on the new plane, since fibers on a free axis would have been full already. Just before the move, the cell was the graph of a nonconstant letter \(g_0(T)\) over two independent uniform letters \(T\), with all other coordinates fixed. Let \(Z\) be the observations of \(T\), \(H_a=\1_{\{g_0(T)=a\}}\), and \(\pi_a=\E H_a\). The extra observation from the graph letter contributes at least
\[
 \frac{r^2}2\sum_{a=0}^4\E\operatorname{Var}(H_a\mid Z)
 \ \ge\ \frac{W}2\left(1-\sum_{a=0}^4\pi_a^2\right)
 \ \ge\ \frac{24W}{625}.
\]
The first bound is the conditional Jensen gap for entropy, whose negative Hessian is \(\operatorname{diag}(1/p_a)\succeq I\). For the second, expand each indicator in products of one-site orthonormal functions, the first function being constant. Conditional expectation given \(Z\) multiplies each product having \(j\) nonconstant factors by \(r^j\), since the reverse channel is the same. Thus \(\operatorname{Var}(\E[H_a\mid Z])\le r^2\operatorname{Var}(H_a)\). The most concentrated nonconstant counts are \(24,1\). Earlier compressions cannot increase cost. This proves \eqref{gap}.

Average \eqref{gap} over the labels and use the chain rule. Appending an ignored symbol covers \(d=1\), preserving both the deficit and \(b_f\). For a common negative parameter \(-t\), Section~\ref{rates} bounds the deficit below by that at the positive partner \(s\). We have \(t\le s\le1/2\) because \(\ct_5(1/2)=(3/5)\ln6-\ln2>\ct_5(-1/4)=\ln(5/4)\). The function \(s^2(1-s^2)\) increases on that interval. The cases \(r=0,1\) are immediate.

Finally the rate comparison of Section~\ref{rates}, with \(k\) retained sites, gives for the same partition
\[
 \sum_{i\le k} C_{(i)}-I(f(X);Y)\ge k\ct_5(r)-I(f(X);Y^{(r)})
\]
for every indicated common reference parameter. This proves the result.
\end{proof}
The constant is conservative. At fixed nondegenerate noise this estimate is uniform in the number of symbols.

\clearpage
\phantomsection
\addcontentsline{toc}{section}{Use of AI and verification}
\section*{Use of AI and verification}
OpenAI Codex was used extensively for mathematical exploration, proof development, exact arithmetic checks and the drafting of this manuscript. The finite comparisons used in the proofs are specified in the text, including the coefficient tables in Appendix~\ref{five}. No external computation files are required to state or reproduce those comparisons. This preprint has not been independently refereed or formally verified.

\phantomsection

\end{document}